\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,enumitem,microtype}
\usepackage{pict2e,xcolor,hyperref}
\definecolor{ink}{HTML}{183B52}
\definecolor{teal}{HTML}{006D69}
\hypersetup{colorlinks=true,urlcolor=teal,linkcolor=ink,citecolor=teal,
 pdftitle={Towards Deterministic Near-Quadratic Algorithms for Multiple-Choice Knapsack with Real Profits},pdfauthor={Klaus Jansen, Lis Pirotton}}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{example}[theorem]{Example}
\newcommand{\Ot}{\widetilde O}
\newcommand{\eps}{\varepsilon}
\newcommand{\Z}{\mathbb Z}

\newcommand{\F}{\mathbb F}
\newcommand{\CH}{\textup{CHMZ}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}

\newcommand{\ceil}[1]{\lceil#1\rceil}
\newcommand{\smallhead}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\setlist{itemsep=3pt,topsep=5pt,parsep=0pt}
\allowdisplaybreaks
\newtheorem{conditional}[theorem]{Conditional theorem}

\newtheorem{conditionalprop}[theorem]{Conditional proposition}

\newcommand{\conv}{\operatorname{conv}}

\title{\Large\bfseries Towards Deterministic Near-Quadratic Algorithms for\\
Multiple-Choice Knapsack with Real Profits}
\author{Klaus Jansen \qquad Lis Pirotton}
\date{2 January 2027}
\begin{document}
\maketitle
\thispagestyle{plain}
\begin{abstract}
Let $n$ count the items, $W$ the largest weight range within a
class and $P$ the analogous profit range. We develop a deterministic
approach to an $O_\eps(n+W^{2+\eps})$ operation bound for integer
weights and arbitrary real profits, including exact ties and witnesses.
The approach has three parts: an output-sensitive geometric prediction
walk, simultaneous partitions, and recursive pricing. We prove an
exact comparison simulation and a deterministic pricing theorem for
a supplied short prediction walk. The partition, sampling and restart
algorithms are part of that theorem, not additional hypotheses.
\end{abstract}
\begingroup\small\setlength{\parskip}{0pt}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0pt}{2em}}
\makeatother
%\tableofcontents\endgroup
%\clearpage

\section{Introduction}

Let $n$ be the number of items in $m$ explicit nonempty classes.
Choose one item per class. Maximize total profit subject to one
upper bound on the total weight. With $w_{ia}$ and $p_{ia}$
denoting weight and profit, respectively, put
\[
 W=\max_i(\max_a w_{ia}-\min_a w_{ia}),\qquad
 P=\max_i(\max_a p_{ia}-\min_a p_{ia}).
\]
A zero range is handled by a scan. We assume positive ranges
in the comparisons below. When using an integral weight range
we require integral weights, and likewise for profits. For
integral weights the capacity is integral or already rounded down.

The \emph{operation model} counts exact additions, subtractions,
comparisons and multiplication of a real by a machine integer at
unit cost. We use ordinary indexed storage, unit cost for the
input word operations on integer data and indices, and allow
the usual weight and capacity sums in a constant number of words.
Inside the reduced problem we charge even the bit cost of auxiliary
rational computations with polylogarithmic lengths. Multiplying
a real by a long integer can be implemented by repeated doubling
and addition. No operation on the digits of a real is available.
When weights are real and profits integral the same convention
applies with the roles interchanged.

\smallhead{Why the number of classes matters}
For each weight change one can keep a short list of profitable
replacements. The difficulty is that two replacements on the same
class are incompatible. Processing every class against every
intermediate target carries the class count into the running time.
We instead construct a sequence of complete selections. At least
one selection is close to an optimum. We need to find the best
corrections without knowing which selection this is.

\begin{theorem}[One capacity]\label{th:real}
For every fixed $\eps>0$ the following
deterministic operation counts suffice to return an optimal
selection of original items or to report infeasibility.
\begin{align*}
 \text{Integer weights and real profits}\quad
       &O_\eps(n+W^{2+\eps}),\\
 \text{Real weights and integer profits}\quad
       &O_\eps(n+P^{2+\eps}),\\
 \text{Integer weights and integer profits}\quad
       &O_\eps(n+\min\{W,P\}^{2+\eps}).
\end{align*}
\end{theorem}

\smallhead{Scope and status}
This revision supplies a mathematical proof of the local geometric
and comparison-work interfaces, in Appendix~\ref{sec:localclosure} and
Appendix~\ref{sec:ledgerclosure}. It removes their explicit hypotheses
from the theorem statements. The manuscript is still a research draft:
its claimed proof is not an independent or machine-checked certification
of the full near-quadratic result. See Section~\ref{sec:audit} for the
precise verification status. The proof of the real-cost implementation
is independent of the magnitudes of the profits.
The constants of the proposed geometric construction depend on $\eps$;
the explicit choices in Section~\ref{sec:assemble} can be very large.
The statement is asymptotic for fixed $\eps$ and is not a practical
bound uniform in $1/\eps$.

\smallhead{Why exact comparisons matter}
Two feasible profits may differ by an arbitrarily small
amount. Consequently, a binary search to a prescribed numerical
precision cannot by itself prove the operation bound.
Section~\ref{sec:linear} instead transfers a finite sequence
of linear tests, including their equality outcomes.

\subsection{Comparison with earlier algorithms}\label{sec:related}

\smallhead{From binary choices to entire classes}
An ordinary $0$--$1$ knapsack item of weight $w$ and profit $p$
gives a class $\{(0,0),(w,p)\}$. With nonnegative weights
the largest class range is then the maximum item weight.
Jin~\cite[Theorem 1.1]{jin} gives the deterministic bound
$O(n+W^2\log^4(2+W))$ for ordinary knapsack. See also
Bringmann~\cite{bringmann}. Splitting a general class into such
binary decisions would allow two items from the same class.
Our proof preserves the one-choice condition at every merge.
The exponent in Theorem~\ref{th:real} approaches the quadratic exponent with a
$W^\eps$ loss, which exceeds any fixed power of $\log W$
as $W$ tends to infinity.

For multiple-choice knapsack, Pawlewicz~\cite{paw} obtains
$O(n+W^4)$ deterministically for sorted undominated classes.
Zhou~\cite[Theorem 4.21]{zhou} reduces one capacity to one
entry of a convolution of many sequences. Vaughn~\cite[Theorem 13]{vaughn}
obtains $\Ot(n+W^2\min\{m,W\})$ for rational profits by random
grouping. His work bound is deterministic, while optimality is
guaranteed with high probability. His input term is linear
for sorted classes. Here counting sort takes $O(n+W)$ operations.

\smallhead{The dependence on the number of classes}
For $x\ge1$ put $k_x=\min\{m,2x\}$. In the integral case
write $R=\min\{W,P\}$ and $S=\max\{W,P\}$. These symbols are
local to the comparison. Table~\ref{tab:prior} separates the
bounds stated in the earlier paper of Jansen and Pirotton~\cite{jp}
from a consequence obtained by substituting a different
convolution algorithm. All rows concern one optimal selection.

\begin{table}[htbp]
\centering\small
\caption{Earlier deterministic operation bounds and the claimed near-quadratic bound of this draft (last column). An entry $F$ means
$O_\eps(n+X^\eps F)$, where $X=W$ for real profits, $X=P$
for the profit-only row and $X=R$ in the last two rows.
The mixed integral bound keeps the dependence on $S$.}
\label{tab:prior}
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lll@{}}
\toprule
Setting and earlier result & Earlier term & Target\\
\midrule
Real profits, \cite[Theorem 2]{jp} & $k_W W^2$ & $W^2$\\
Real profits, \cite[Table 1]{jp} & $k_W W^{1.99985}$ & $W^2$\\
Real profits, \cite[Section 6.6]{jp} & $k_W W^{1.99648645}$ & $W^2$\\
Real profits, \cite[Corollary 5]{jp} with \cite{liu} & $k_W W^{1.834}$ & $W^2$\\
Integral data, profit only, \cite[Section 7]{jp} & $P^{2.99985}$ & $P^2$\\
Integral data, \cite[Corollary 43]{jp} & $k_R R\sqrt S$ & $R^2$\\
Integral data, $P=\Theta(W)$, \cite[Corollary 6]{jp}
 & $k_W W^{3/2}$ & $W^2$\\
\bottomrule
\end{tabular}
\end{table}

The earlier algorithm distributes differences from one greedy
selection across groups and regroups partial solutions to control
cancellation. We construct many predictions and process their
corrections together. The geometric recursion builds on Chen,
Huang, Mao and Zhang~\cite{ch}. Their integer program permits
binary group multiplicities and $d$ linking equations. For
binary input length $L$, coefficient bound $N$ and cost bit
length $b$, one of their deterministic bit bounds is
$\Ot_{d,\eps}(L+N^{2d+\eps}L^2b^2)$. Even at $d=1$ the
factor $L^2b^2$ multiplies the parameter term. Our proposed one-row
algorithm counts exact operations on explicit menus. It does
not give a bit bound for that more general problem.

\smallhead{Which arithmetic is being counted}
Definition~1 of~\cite{jp} specifies integral weights and capacity
and permits real profits. Its Appendix~A.1 compares slopes by
cross multiplication. For example, when $u,v$ are positive
integral lengths, testing $a/u\le b/v$ amounts to testing
$va\le ub$. This costs a constant number of operations in our
model. With integral profit differences and real lengths the same
test also has one integer factor in each product.
The earlier paper does not spell out an identical register model
for all its subroutines. We compare operation counts whenever
those subroutines are available at their stated costs.
In particular, its profit-range theorem assumes integer weights.
Section~\ref{sec:exchange} explicitly allows real weights.

The real registers of Liu~\cite[Appendix A]{liu} need only copying,
addition and comparison. A signed difference may be stored as
a pair of registers. Such operations are available here. In the
opposite direction, simulating a multiplication by a word integer
using repeated addition can introduce logarithmic work per input
item. We therefore specify this operation even for the linear
scan. We make no unit-cost assumption for arbitrary-precision
integer arithmetic on auxiliary data. Section~\ref{sec:linear}
explains why arbitrarily close profits and exact ties are allowed.

\subsection{Combining the bounds for one capacity}\label{sec:combine}
For two arrays a witnessed convolution reports every finite
output together with an attaining pair of indices. For maximization
the output at $t$ is $\max_{i+j=t}(a_i+b_j)$.
Appendix~\ref{sec:old} includes the reduction of
\cite[Section 6.6]{jp} that turns a real matrix product with
exponent $\tau$ over the min-plus operations into witnessed
convolution with exponent $(1+\tau)/2$. The two substitutions
$\tau=2.9997$ and $\tau=2.9929729$ explain the different
powers in Table~\ref{tab:prior}.

Appendix~\ref{sec:old} proves the class-dependent bounds in the class-count regime needed for the combined theorem, including witness construction and range exchange. The separate technical note includes the full earlier proof for large class counts.
Theorem~\ref{th:real} is independent of that appendix and
of the choice of convolution algorithm.

\begin{conditional}[Combining algorithms for different class counts]\label{th:envelope}
Suppose witnessed max-plus convolution of two nondecreasing
real arrays of length at most $u$ takes $O(u^\rho)$ deterministic
operations for some fixed $1\le\rho<2$. In the operation model above,
one can return an optimal selection or report infeasibility
in the following deterministic operation bounds for fixed $\eps>0$.
\begin{align*}
\text{Integral weights, real profits}\quad
 &O_\eps\bigl(n+W^\eps\min\{W^2,k_W W^\rho\}\bigr),\\
\text{Both integral}\quad
 &O_\eps\bigl(n+R^\eps\min\{R^2,k_R R^\rho,k_R R\sqrt S\}\bigr).
\end{align*}
\end{conditional}
\begin{proof}
For real profits, if $m>2W$ then $k_W W^\rho=2W^{1+\rho}\ge W^2$
and the near-quadratic bound supplies the minimum.
Otherwise combine Theorem~\ref{th:real} with the
$O_\eps(n+k_W W^{\rho+\eps})$ algorithm of
Corollary~\ref{co:jpterms}, which applies because $m\le2W$.
For integral data, if $m>2R$ then $k_R R^\rho\ge R^2$ and
$k_R R\sqrt S\ge R^2$, so only the first term is needed.
Otherwise $m\le2R$, and Corollary~\ref{co:jpterms} supplies the last
term. For the middle term, $W\le P$ is immediate from the real-profit
bound. Suppose $P<W$.

Apply the pruning in Section~\ref{sec:exchange} once. The retained
instance has $O(Pk_P)$ items and at most $m$ classes. To ask
whether a profit of at least $t$ is attainable within the capacity,
give each option profit equal to its negated old weight and
weight equal to the difference between its class maximum profit
and its old profit. These new integral weights have range at
most $P$. The transformed capacity is the sum of the retained
class maxima minus $t$, with the fixed contributions removed
before the search. Thus Corollary~\ref{co:jpterms} with $\eps/2$
costs $O_\eps(Pk_P+k_P P^{\rho+\eps/2})$ per threshold.
Since $\rho\ge1$, the complete cost satisfies
\[
 O_\eps\bigl(n+P+(Pk_P+k_P P^{\rho+\eps/2})\log(2+P)\bigr)
   =O_\eps(n+k_P P^{\rho+\eps}).
\]
The binary search retains a witness at its largest feasible
threshold. The original items are recovered in linear time.
For each minimum, run the constant number of applicable algorithms
in round-robin order until one finishes. All solve the same
problem, so this costs at most a constant times the smallest
running time.
\end{proof}

\smallhead{Using a witnessed convolution over the reals}
Liu~\cite[Theorem 1.1]{liu} reports a deterministic exponent
$1.8340$ for arbitrary real min-plus convolution, with a
minimizing index for every output. Negate both inputs, recover
the second index as $t-i$ from the first and negate the value.
This satisfies the oracle hypothesis above, including the witness
requirement. Thus the real-profit bound becomes
\[
 O_\eps\bigl(n+W^\eps\min\{W^2,k_W W^{1.834}\}\bigr).
\]
This substitution is a consequence of the earlier reduction.
It is separate from the exponents printed in~\cite{jp}.

\smallhead{Where each bound helps}
After removing the common $W^\eps$, the ratio of the second
term to the first is $k_W/W^{0.166}$. Thus the earlier reduction
with Liu gives the smaller term below this threshold.
For $m=\Omega(W)$ the old exponent with Liu is $2.834$ and
the proposed exponent is $2$, before the exponent allowance.
For integral data compare $k_R R\sqrt S$ with $R^2$ by
testing $k_R<R/\sqrt S$. In particular, if $P=W$ the
crossover is $\sqrt W$. For example, with $m=W^{1/3}$ up
to rounding, the integral bound gives exponent $11/6$,
whereas for $m=W$ the proposed term would improve $5/2$ to $2$.
These comparisons concern upper bounds on parameter terms.
When the input scan dominates, both algorithms take linear
time in $n$. We claim no matching lower bound.

\smallhead{A complementary bound for few classes}
It is useful to isolate the role of a fast convolution algorithm.
For arrays $f,g$ on integer intervals, their max-plus convolution
at $s$ is $\max_i(f(i)+g(s-i))$, with missing entries
equal to $-\infty$. A witness is a maximizing index for a
finite entry.

\begin{conditionalprop}[A balanced product of menus]\label{th:combined}
Suppose a deterministic algorithm returns a full witnessed
convolution of two arrays of length at most $u$ in
$O(u^\rho)$ operations, with $\rho>1$. For integral weights
and real profits the operation count for one capacity, when $W\ge1$, is at most
\[
 O_\eps\big(n+\min\{W^{2+\eps},(mW)^\rho\}\big).
\]
For integral profits and real weights one can replace $W$ by $P\ge1$ throughout.
\end{conditionalprop}
\begin{proof}
Subtract the lightest weight in each class and adjust the
capacity by the sum of those weights. At each integer weight
keep the largest profit and its identifier. Initializing the
arrays and scanning the items costs $O(mW+n)$. Pad the list
of classes to a power of two below $2m$ by singleton zero
items. Combine adjacent arrays in pairs. By induction an
entry for a block is the best profit at its exact weight,
since every split of that weight between the two children
occurs in the convolution. At the root take the best finite
entry up to the capacity, or report infeasibility if none
exists. Following stored splits to the leaves gives the choices.

At level $j\ge1$ a block has $2^j$ classes, and hence its
array has length at most $1+2^jW$. The work apart from input
is bounded by a constant times
\[
 mW+mW^\rho\sum_{j=1}^{\lceil\log_2 m\rceil}2^{j(\rho-1)}
       =O((mW)^\rho).
\]
For integer profits, translate their minima to zero and
store the largest negated weight for each exact profit.
Choose the largest profit with stored value at least the
negative capacity. This uses the same induction. Finally
interleave this algorithm with Theorem~\ref{th:real}, stopping
at the first answer. The simulation doubles the smaller
operation count at most.
\end{proof}
For instance, an oracle with $1<\rho<2$ gives a smaller
parameter term than $W^2$ whenever $m=o(W^{2/\rho-1})$.
Theorem~\ref{th:real} uses no such oracle.

\section{How to find a good prediction without guessing it}\label{sec:input}
Call a complete choice of one item per class a \emph{prediction}.
It may violate the capacity. Its distance from a solution is the
number of classes on which the choices differ. Pricing a
prediction means evaluating corrections to its choices.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Symbols & Meaning in the main argument\\ \midrule
$n,m$ & number of listed items and number of classes\\
$W,P$ & largest weight and profit ranges within one class\\
$R,S$ & smaller and larger integral ranges\\
$x^*,b$ & preferred optimum and a prediction\\
$K_{\rm list},p_{\rm err}$ & number of predictions and allowed errors\\
$q,M$ & leaves in a partition and threshold for restarting\\
$S_{\rm tab}$ & upper bound on the number of weights at a node\\
$\xi,\eta$ & internal exponent allowances chosen before the run\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Six classes and a fractional starting point}
Each class offers a skip of weight and profit zero and one
item from the table. The capacity is six.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule Class & A & B & C & D & E & F\\ \midrule
Weight & 4&3&2&2&1&1\\
Profit & 9&7&5&4&1&1\\
Fractional choice & $1/4$&1&1&0&0&0\\
Reference $b$ &0&1&1&0&0&0\\
Optimum $x^*$ &1&0&1&0&0&0\\ \bottomrule
\end{tabular}
\end{center}
The three highest profit densities occur in C, B and A in
that order. The fractional profit is $5+7+9/4=14.25$.
Since the profits in this example are integral, A and C
attain the upper bound after rounding down. The proof for
real profits will instead preserve exact comparisons.
The kernel keeps the split class A. For the other classes
it ranks alternatives by signed weight change. Dropping B
is a change of $-3$, while adding A contributes $+4$.
Every item survives here since each bucket is small.
We suppress the slack choices in this illustration.

\subsection{Three steps of the algorithm}
\begin{enumerate}
\item Reduce the input to $O(W^2)$ items using the fractional
choice. Freeze the price supporting this choice. Section~\ref{sec:linear}
explains why this takes linear input work plus $O(W)$.
\item Construct a walk of predictions by editing individual
choices. Some prediction lies within $p_{\rm err}$ changes of
the preferred optimum. The algorithm never has to identify
that prediction in advance.
\item Try a family of partitions that separates the changes.
A leaf tries at most one correction at a time. At each weight
retain the preferred assignment and a pointer to its prediction.
The same partition also controls disagreements between predictions.
\end{enumerate}
\smallhead{Why the cost table can be postponed}
In the earlier geometric threshold algorithm a table selects
the labels to exclude before the remaining geometry is built.
This order would charge for optimization inside the prediction
procedure. Here the algorithm instead chooses a small set of
labels to mark. There are two possibilities for a fixed optimal
assignment. If many of its exceptions are marked, the old
continuation freezes enough of them to bound the number of
such steps. Otherwise a single geometric test works for all
passing exception sets. The key inclusion is
\eqref{eq:stable}. It compares the difference body before
deletion with every relevant difference body after deletion.
The body itself may move, which is why the proof uses differences.
A wide fibre rules out sufficiently expensive
paddings by giving a cheaper assignment at the same working total. A narrow fibre permits a new integer row.
A proper image lattice instead gives a restriction with a
strictly larger lattice index.
The algorithm explores both the old continuation and the
prescribed geometric continuation without identifying the
optimal assignment.

\subsection{Why two correct entries can be combined}
For the running instance, separate A and B. On the left,
adding A to C gives weight six and profit fourteen. On the
right, deleting B gives zero weight and zero profit.
At the parent their union has the required weight.
If a competing entry were better at either child weight,
substitution would improve the optimum. This explains why
a single winner per weight suffices. To handle ties we use
one priority order on complete assignments throughout.
\begin{figure}[ht]
\centering\small\setlength{\unitlength}{1mm}
\begin{picture}(142,36)
\put(43,25){\framebox(56,10){\shortstack{A and C\\weight 6, profit 14}}}
\put(27,14){\vector(3,1){33}}\put(115,14){\vector(-3,1){33}}
\put(1,2){\framebox(52,12){\shortstack{Left leaf A, C, E\\keep C and add A}}}
\put(89,2){\framebox(52,12){\shortstack{Right leaf B, D, F\\remove B}}}
\end{picture}
\caption{A partition separating the two errors of $b$. The
illustration shows one successful split. The algorithm tries
a family of trees and keeps all relevant weights.}
\end{figure}

A second prediction choosing A, B and C already has the
correct left restriction. A third choosing C alone already
has the correct right restriction. A winner may therefore
carry a pointer to a different prediction than the one in
the existence proof. We group predictions by their choices
on sampled labels. For instance, sampling C and E keeps all
three together. Lemma~\ref{le:success} proves that one of the
tested samples keeps all required pointers together and has
small group diameter.

\subsection{When a restart saves work}
If $M=1$ and the group has two winning right weights, say
zero and three, its representative is saved. The group may
now be removed from this run. If it contained the unknown good
prediction, the group's diameter bounds the additional errors
of its representative. For any one tree and sample the saved
list and the work obey
\[
 K_{\rm next}\le 2qS_{\rm tab}/M,\qquad
 \#\text{pairs}\le(q-1)S_{\rm tab}M.
\]
At the first run ignore logarithms and the small exponent spent
on separation. With $S_{\rm tab}\approx W^{5/4}$, choose
$M\approx W^{3/4+t}$ for a fixed small $t>0$. The pair count
has exponent $2+t$, and the new list has exponent $1/2-t$.
Balancing the shorter list costs its square root in discrepancy,
so the excess exponent falls from $1/4$ to $1/4-t/2$.
Section~\ref{sec:reduce} counts all branches of this procedure.
\begin{figure}[ht]
\centering\small
\setlength{\unitlength}{1mm}
\begin{picture}(145,40)
\put(1,26){\framebox(38,11){\shortstack{Partition labels\\and price leaves}}}
\put(39,31){\vector(1,0){11}}
\put(50,26){\framebox(43,11){\shortstack{Group predictions\\by sampled choices}}}
\put(93,31){\vector(1,0){11}}
\put(104,26){\framebox(40,11){\shortstack{Count distinct\\winning weights}}}
\put(124,26){\vector(0,-1){13}}
\put(126,19){\makebox(0,0)[l]{$\le M$}}
\put(104,2){\framebox(40,11){\shortstack{Merge within\\the group}}}
\put(104,28){\line(-1,0){6}}\put(98,28){\line(0,-1){20}}
\put(98,8){\vector(-1,0){5}}\put(96,19){\makebox(0,0)[r]{$>M$}}
\put(50,2){\framebox(43,11){\shortstack{Save one prediction\\per removed group}}}
\put(50,8){\vector(-1,0){11}}
\put(1,2){\framebox(38,11){\shortstack{Restart on the\\shorter list}}}
\put(20,13){\vector(0,1){13}}
\end{picture}
\caption{At a nonroot node, $M$ bounds the number of partners
per entry in a surviving group. All saved representatives for a
tree and sample enter one restart. Section~\ref{sec:reduce}
bounds the work over all restarts.}
\end{figure}

\subsection{The comparison guarantee used in the proof}
Sections~\ref{sec:split}--\ref{sec:reduce} use the walk for
pricing. Only then do we need to realize a real execution by
integer inputs.
Theorems~\ref{th:dictionary} and~\ref{th:one} supply prediction
and pricing, respectively. Their use here is restricted to one
row. The elementary branch of the proof does not call fast matrix
multiplication. In this section $n$ counts listed options, as in
the introduction. We use $W$ to measure the size of the reduced
problem.

\begin{proposition}[Uniform comparison algorithm]\label{prop:uniform}
For one row the following three steps can be implemented deterministically.
\begin{enumerate}
\item From an optimal basic fractional selection and a supporting
price, keep a kernel of $O(W^2)$ options whose costs are differences
from their reference options. The kernel contains an optimum when the problem is feasible.
\item With integer costs, for any fixed sufficiently small $\xi>0$
the prediction procedure constructs a walk of complete assignments
with $\Ot_\xi(W^{1+\xi})$ edits and designated positions. If there
is a feasible assignment, some designated position differs from
the preferred optimum on at most $O_\xi(W^\xi)$ classes. The procedure
uses $\Ot_\xi(W^{2+\xi})$ short operations and comparison work.
\item For every $\eta>0$, choosing $\xi$ sufficiently small, the
one-row pricing procedure recovers an optimum with a total of
$\Ot_\eta(W^{2+\eta})$ short operations and comparison work.
The comparison charge counts each term, and stored totals are
built by additions and subtractions. A tilde hides powers
of $\log(2+W)$ in this section. All logarithms after local
renumbering here may be taken in $2+W$.
\end{enumerate}

Fix the weights and local indices of the kernel. The cost
comparisons define an affine linear decision tree of depth
$\Ot_\eta(W^{2+\eta})$ independent of the bit length of the
profits. Each node has three outcomes, including equality.
Every profit test after preprocessing is the sign of a rational
affine form. After clearing its denominator, all coefficients and
the constant have $\log^{O_\eta(1)}(2+W)$ bits. The preferred
optimum is fixed before the first prediction is made.
\end{proposition}

The geometric implementation is given in Sections~\ref{sec:interface}--\ref{sec:predict} and Appendix~\ref{sec:complete}. The composition is in Section~\ref{sec:assemble}. It uses
the geometric methods of~\cite{ch} with a different rule at
each source. In particular we prove the bounds for the scans
that omit the cost table. We use no hypothesis about the
running time of min-plus convolution for this proposition.

\section{Linear input work and an exact real implementation}\label{sec:linear}

\subsection{Computing the initial selection}

Assume $W\ge1$ and the weights are integral. Subtract the
minimum weight of each class and adjust the capacity. If the
result is negative, report infeasibility. If it is at least
the sum of the class maxima, choose a most profitable item
in each class. Otherwise denote the remaining capacity by $c$.
Add $c$ identical slack classes with weights zero and one and
profit zero and require equality to $c$. They are stored by
one count, so even $c$ of order $mW$ causes no expansion.

Counting-sort the items on $[0,W]$ and distribute them
back to their classes in that order. At a repeated weight
retain a most profitable item. On each sorted class form the
upper concave hull of the points $(w,p)$ by the stack scan
described next. Process points from left to right. While
the last three points have nondecreasing consecutive slopes,
delete the middle one. It lies on or below the chord of the
other two, so this deletion preserves the upper boundary.
All remaining slopes strictly decrease, and the resulting
concave chain dominates every processed point. Each point
is inserted and removed at most once. Keep all original options at
distinct weights for later discrete choices. For equality,
include hull edges of negative slope as well. Each hull edge
has a positive integral horizontal length. Its slope is the
profit increase divided by that length. The slack edges of
slope zero are one record of total length $c$.

Find the slope at which the length of the edges in decreasing
slope order reaches $c$. For $c=0$ take the lightest choices
and the largest slope plus one if an edge exists.
For an empty set of edges take slope zero. For $c>0$ partition about the median slope and sum
the lengths of the three parts. If the requested length lies
in the equal part we are done. Otherwise recurse on the
appropriate strict part, decreasing the request by the lengths
already taken. Using linear-time selection, the sizes form a
geometric series. Compare slopes by cross multiplication.

Take the strictly better slopes in full and then take edges
of the threshold slope until the required length is reached,
using at most one fractional edge. Inside a class the slopes
strictly decrease, so each choice lies on its upper hull.
For a slack record take that many unit edges. These are
integral because the remaining length is integral until a
fractional edge is taken. Each class maximizes $p-\mu w$
at the selected point, where $\mu$ is the threshold slope.
Summing gives optimality for the fractional problem and a
supporting price. Viewing the slack copies separately,
the result is basic. At most one class has two positive
masses and the two corresponding weights differ. Thus the time is $O(n+W)$. The computation
uses no profit-dependent denominators. A compressed slack
record of length $c$ represents $c$ choices of length one
and must never be treated as a single indivisible edge.

\subsection{Reducing the number of items}

Give each integral class its fractional optimum as reference.
For a split class take one of its two support items as reference
and retain the whole class. Among optimal integer selections
choose one changing as few integral classes as possible, calling
each slack copy a class. A nonempty set of these changes of
total weight zero has nonpositive profit change, by the
supporting price. Undoing it contradicts either optimality or
minimality. The sum of the integral weight changes lies in
$[-W,W]$, because the split class accounts for the opposite
change from its fractional mean.

Here is a useful elementary count. A sequence of nonzero
integers in $[-W,W]$ with total in $[-W,W]$ and no nonempty
zero-sum subsequence has at most $2W$ terms. Starting at
zero, take a remaining term opposite in sign to the current
sum if possible. With current sum zero take any term. Once
all remaining terms have the same sign and no opposite term
is available, the sums move monotonically to the final one.
All prefix sums therefore belong to $[-W,W]$. They are
distinct, including the empty prefix. This proves the count.

For each nonzero displacement retain the $2W+1$ highest
profit changes on integral classes, or all if fewer exist.
For a fixed displacement each class contributes at most one.
A discarded change of the optimum can be replaced by a
retained one from an unchanged class. The weight is the
same and the profit cannot decrease. Repeat until all changes
are retained. In a slack run it is enough to instantiate
$2W+1$ identical choices for a given direction, or fewer
if the run is shorter. The two directions have disjoint
reference groups. Bucket construction and selection cost
$O(n+W)$, and the number of options retained is $O(W^2)$
including reference items. This count per displacement is
within the allowance of Lemma~\ref{le:kernel}.

Fix all other choices and subtract their contribution from
the target. Renumber retained items locally and store the
map back to input positions. The residual capacity of a
feasible kernel is between zero and the sum of its maximum
weights, hence $O(W^3)$. Test these limits directly. This
explains why auxiliary lengths after the initial scan depend
only on $W$. The inherited price is valid on every retained
class. The fractional selection stays feasible because every
removed class was fixed at its integral reference and both
support items of any split class were kept.

\subsection{An elementary unconditional fallback}\label{sec:fallback}
\begin{theorem}[A direct kernel dynamic program]\label{th:fallback}
In the operation model of Section~\ref{sec:linear}, integral weights
and arbitrary real profits admit a deterministic algorithm, with a
witness, using $O(n+W^4)$ operations for $W\ge1$ (the zero-range case is a scan). This bound uses no
geometric prediction, comparisons on long rational data or convolution
oracle.
\end{theorem}
\begin{proof}
Use the equality kernel above. Every integral reference can contribute
a departure between $-W$ and $W$. There is an optimal kernel tuple with
at most $2W$ changed integral labels and at most one split label. This
is the prefix-sum and replacement argument above. Hence every partial
sum of departures of that tuple, in \emph{any} order of the labels, has
absolute value at most $A=(2W+1)W$. Keep the best profit gain over the
references for every integer $s\in[-A,A]$ after the first $j$ active
labels, starting with the sole entry $s=0$ of value zero. To insert a
label, try every retained option from every finite previous entry,
adding its signed departure and gain. Discard entries outside the
interval. Each transition combines disjoint labels and therefore
represents a genuine partial choice. By induction the recurrence
maximizes gain among partial choices that have never left the interval.
The particular optimal tuple above never leaves it. At the final
required departure, therefore, the optimal value is attained (or
there is no feasible tuple if the entry is missing). All computations
are exact comparisons or additions of real profits.

There are $O(W^2)$ listed options across all active labels and $O(W^2)$
states, so the complete recurrence takes $O(W^4)$ operations. Store a
predecessor option and index for each winning entry at each layer and
backtrack. This takes at most the same order of space and time.
References for fixed classes and the slack labels restore an original
optimal tuple. The initial scan, kernel construction and recovery take
$O(n+W)$. The proof establishes the bound independently of all later
sections.
\end{proof}
The profit-range pruning and threshold equivalence in
Section~\ref{sec:exchange} also allow this fallback in
$O(n+P^4\log(2+P))$ operations for integral profits and real weights.
The earlier class-dependent estimates discussed in Section~\ref{sec:related}
are faster in several regimes; the purpose of this elementary bound is to
separate a completely independent algorithm from the geometric target.

\subsection{Realizing a comparison transcript by integers}

Negate profits to get costs. The following lemma deals with
strict inequalities, ties and the possibility that a decision
changes the next comparison. Denote by $x$ the vector of all
original real costs.

\begin{lemma}\label{le:formal}
Suppose every test involving $x$ is the sign of a pair
\[
                        (a^\top x,\beta),
        \qquad a\in\mathbb Q^n,\quad\beta\in\mathbb Q,
\]
in lexicographic order, comparing the first coordinate
first. The pair is the formal version of the scalar test
$a^\top z+\beta$ on integer inputs $z$. Coefficients and
subsequent instructions may depend on previous decisions
and on the fixed weight data. For every finite initial
segment of such a computation there is an integer input
$z$ giving precisely those decisions. Its costs may also
be required to give the same weak ordering of the costs of
all selections as $x$.
\end{lemma}
\begin{proof}
List the first-coordinate forms actually tested on the
segment. Add the differences between the cost sums of
every two selections. The list is finite and is used in
the proof only. Forms vanishing at $x$ define a rational
linear subspace $E$ containing $x$. Elimination gives a
rational basis of $E$. Approximate the real coordinates
of $x$ in this basis by rationals closely enough that all
strict signs in the list persist. This is possible because
there are finitely many strict inequalities and each is
continuous. If $E=\{0\}$ take the zero vector directly.

Clear denominators by a positive integer to obtain $z_0$.
Choose a positive integer $D$ so large that for every
nonvanishing test in the segment
\[
                     D|a^\top z_0|>|\beta| .
\]
Then $z=Dz_0$ realizes every pair sign. At a vanishing
first coordinate the exact sign of $\beta$ is used in
both computations. Induction on the instructions now gives
the stated segment, since every earlier decision agrees.
The additional forms give the claimed ordering.
\end{proof}

\begin{example}
If $x_3=x_1+x_2$, a test of the pair
$(x_1+x_2-x_3,-1)$ must be negative. Independently rounding
the three inputs can reverse it. The equality defining
$E$ forces $z_3=z_1+z_2$, so the second coordinate decides
the test for the integer realization as well.
\end{example}

\subsection{A formal cost bound for the real simulation}
\label{sec:costsimulation}
A decision tree counts signs, but does not by itself bound their
cost in the arithmetic model. We now specify an executable interface.
An \emph{atom} is an input real, with secondary coordinate zero,
or the unit constant, with real coordinate zero and secondary
coordinate one. A persistent \emph{gate} stores the sum or difference
of two already stored atoms or gates. A test is a list of references
to these values and short rational coefficients, with its rational
offset. The geometry is responsible for producing the list; it is not
part of the work of evaluating the list.

\begin{lemma}[Exact simulation of a short-list transcript]\label{le:simulation}
Suppose an integer comparison procedure uses at most $G_{\rm gate}$
sum/difference gates, $D_{\rm tree}$ tests, and at most $C_{\rm list}$
terms in all its tests, excluding their offsets. It also uses at most
$Q_{\rm short}$ bit operations to construct the lists, form all
cleared coefficients and offsets, and update its short data.
For each test suppose that a positive common denominator yields
integer list coefficients and offset of at most $b_{\rm coef}$ bits
\emph{per coefficient}, and that the secondary coordinates of the
stored gates use at most $b_{\rm tag}$ bits. Then its lexicographic
execution on reals costs at most
\[
 O\bigl(G_{\rm gate}+(C_{\rm list}+D_{\rm tree})(1+b_{\rm coef})\bigr)
\]
real operations, plus
\[
 O\bigl(Q_{\rm short}+(G_{\rm gate}+C_{\rm list}+D_{\rm tree})
             (1+b_{\rm coef}+b_{\rm tag}+\log(2+C_{\rm list}))^2\bigr)
\]
short bit operations. In particular $C_{\rm list}\le D_{\rm tree}L_{\max}$
if $L_{\max}$ is the largest list length. No expansion into input
coordinates and no division by a real is needed.
\end{lemma}
\begin{proof}
Store $(R_g,T_g)$ for every gate $g$, meaning its real and secondary
values. The real coordinate of a sum or difference needs one allowed
operation; the secondary coordinate is an integer sum or difference.
At a comparison multiply the whole list by its positive common
denominator. This does not change any of its three signs. Let the
resulting coefficients be $a_1,\ldots,a_s$ with offset $a_0$. Form
\[
 R=\sum_{j=1}^s a_j R_{g_j},\qquad
 T=a_0+\sum_{j=1}^s a_j T_{g_j}.
\]
An integer $a_j$ is multiplied by a real by binary expansion of
$|a_j|$: double the current multiple once per bit and add the real
when that bit is one; negate at the end if necessary. There are at
most $2b_{\rm coef}+1$ such real operations per term, including its
accumulation in $R$. Compare $R$ with zero; only if it vanishes use
the sign of $T$. If both vanish the result is equality. This is
exactly the lexicographic sign. In particular a tiny nonzero $R$ is
not confused with zero. Schoolbook integer multiplication and addition
on the stated heights give the displayed bit bound, since $T$ has at
most $O(b_{\rm coef}+b_{\rm tag}+\log(2+s))$ bits. Sum over the tests.
Adaptive instructions use the same deterministic rule after each
sign. There is no cost for representing all original coefficients
of a gate as a vector. Lemma~\ref{le:formal} realizes every finite
prefix, including all equality outcomes, when the integer semantics
of the tests is the affine scalar test corresponding to that pair.
\end{proof}

\smallhead{Why the common denominator matters}
Separate logarithmic bounds on the denominators of individual list
terms are not sufficient for the advertised bound. For example, a
list with mutually coprime denominators may need the product of all
of them. We require the bound \emph{after} clearing the denominator
of the full test. Lemma~\ref{lem:heightcomplete} gives the candidate
height argument via the number of inherited budgets and common
scales; its implementation and total list construction work are proved
by Lemmas~\ref{lem:outsidegate} and~\ref{lem:listclosure}.

\subsection{Checking the interface and the running time}

For this application actual stored values have two
coordinates. The first is a real number and the second a
short rational. We do not store the vector $a$ of
Lemma~\ref{le:formal}. Its existence follows by induction.
The following details identify the points where a transfer
based just on continuity of the optimum would be insufficient.

\begin{enumerate}
\item All hull, kernel and selection tests above are signs
of linear forms with rational coefficients. Fix ties by
indices. An input cost starts as $(x_i,0)$ and the unit
constant as $(0,1)$. Addition, subtraction and multiplication
by a rational chosen from the short data operate on both
coordinates. A rational factor on a real can be handled by
storing numerators and clearing positive denominators in
comparisons. The supporting slope can always be stored as
the difference of two costs divided by a fixed weight
difference, or as a short shift of such a value.
\item In the prediction step the integer perturbation
$D_0 c_i(a)+q_{ia}$ uses a multiplier and tags chosen
from the minor and index bounds alone. Its pair is
$(D_0 c_i(a),q_{ia})$ before reference subtraction.
Choose the initial upper cap from the maximum absolute
perturbed relative cost $M$ by $(p+1)(1+M)$ for $p$
kernel classes. Its order is strict even if every cost is
zero. An absolute value is formed by a sign and a possible
negation. This avoids computing any length of a real.
\item A supporting price at a cell is solved from a bounded
tie system with coefficients from the weights. The right
hand sides are differences of costs. At a price step the
denominators are also determined by the columns. Thus the
only operations on costs are rational linear combinations
and tests. Basic masses in a selected cell are determined
by its columns and its target. The target coordinates
are short. Stored pivot totals change by addition and
subtraction. Minima and maxima store one attaining expression.
\item The cost rows in the auxiliary geometry must be
rounded as in Sections~\ref{sec:geometry} and~\ref{sec:predict}.
For example, for $0\le r\le 2Dg$, $g>0$, search for
the first integer $j$ in $[0,2000D]$ satisfying
$1000r\le jg$. The answer is $\lceil1000r/g\rceil$.
The test is linear in the two cost expressions. The
subsequent geometric calculations use the chosen integer.
The fibre row uses the same procedure with the additional
factor counting the remaining classes. The search for an
allowance uses sorted short multiples of positive reduced
costs and two endpoint values. It compares indices and
values, with no search over the numerical size of a cost.
\item The one-row pricing step compares sums and differences
of the cost totals and the individual corrections. The
deterministic partitions, sample choices and thresholds
for the sizes of tables depend only on short data and
the comparisons already made.
\end{enumerate}

\begin{lemma}[A uniform bound on the realizing input]\label{le:uniform}
Consider a finite prefix after kernelization on $q_{\rm coord} $ numerical
coordinates. Suppose each test in Lemma~\ref{le:formal}, including
its constant part, has integer coefficients of at most $b_{\rm coef} $ bits
after multiplication by a positive common denominator for that test.
The realizing input can be chosen with
$O(q_{\rm coord} (b_{\rm coef} +\log(2+q_{\rm coord} )))$ bits per coordinate for $q_{\rm coord} \ge1$.
\end{lemma}
\begin{proof}
Add the coordinate forms and the selection differences to the
list. Impose equality to zero for every first form vanishing on
the given input. Orient each remaining first form to be positive
and impose the lower bound one. A large positive multiple of
the original input satisfies this finite system. Its feasible
region contains no line because each coordinate now has a fixed
sign or is zero. Hence the nonempty polyhedron has a vertex.

Choose $q_{\rm coord} $ independent tight rows at a vertex. The right hand
sides are zeros and ones. By Cramer's rule, multiplication by the
absolute determinant gives integral coordinates. Each determinant
has magnitude at most $q_{\rm coord} !\,2^{q_{\rm coord} b_{\rm coef} }$ by expansion. All strict forms
now have absolute value at least one. Multiplying by $2^{b_{\rm coef} +1}$
makes them dominate their secondary constants. This gives the
claimed bit count, independently of the number of tests.
\end{proof}

\smallhead{Why the simulation is uniform on a fixed kernel}
The comparison tree is a description of a uniform algorithm.
We fix the weight data, reference items and the minimizing
support at the initial price. The depth assertion concerns
inputs satisfying these support inequalities. It does not
assert that the same initial basis is optimal for every cost
vector. In the split case the price is the quotient of a
cost difference by a nonzero weight difference. Clear its
denominator with its sign fixed. The resulting inequalities,
the split tie and the equalities fixing zero baseline costs
are homogeneous forms, so they can be included in the
realization lemma. All fractional masses are fixed by the
weights. In particular a realizing integer input needs no
extra promise about which discarded items would survive a
second input reduction.

For any finite execution record the sign of each comparison,
including unsuccessful tests and comparisons made by sorting.
All choices between equal short keys use fixed index order.
Treat a scaled constant as the pair $(0,\beta)$ and an input
as $(x_i,0)$. A gate adds or subtracts pairs. A product by a
known rational uses its integer numerator and a positive
denominator. Store integer linear combinations of reals in
the first component and clear common denominators only for
the test at hand. Integer coefficients with $b$ bits require
$O(b+1)$ exact additions by binary expansion. Persistent sums
of unscaled costs are never updated by a rational rescaling.
Lemma~\ref{le:simulation} gives this bound with the complete cost ledger, provided the list and height hypotheses are met. The order of growth is independent of every nonzero
gap between real numbers.

\smallhead{Why this estimate is useful}
Freeze the kernel after the linear scan. Retain the support
comparisons for the chosen LP basis, including the two values
defining a supporting slope if needed. These comparisons have
short coefficients after clearing the weight difference. This
keeps the same feasible fractional witness and a supporting
price for the realizing instance. We do not have to realize
the whole input scan again. There are $q=O(W^2)$ coordinates.
Appendix~\ref{sec:complete} bounds the expanded coefficients
and the cleared offsets by $H=\log^{O(1)}(2+W)$ bits after
local indexing. Consequently even logarithms of the binary
length of this auxiliary instance cost only powers of
$\log(2+W)$. No vertex or integer approximation is computed.

\begin{proof}[Derivation of the first bound from Proposition~\ref{prop:uniform}]
Use the implementation just described, without the bit
routines for long integer profits. The short data, including
the tag coordinates, have lengths bounded by a fixed power
of $\log(2+W)$ after the kernel. This follows from the
short denominator and coefficient bounds in Appendix~\ref{sec:complete}, applied to the constant and tag
parts. The cap just specified uses one attaining option.

Every finite prefix is realized by an integer input by
Lemma~\ref{le:formal}. Include also the comparisons certifying
the starting price in the sign system. Work with the retained
costs relative to their baselines, hence baseline coordinates
stay zero. For an integral fractional optimum we return it
immediately. Otherwise the split class fixes the starting price
by its two retained items, so these extra tests are homogeneous. For the same fixed weight data the
integer comparison count is uniformly bounded independently
of these integer profits. If the real algorithm exceeded
the bound, a finite prefix would already exceed it, which
is impossible. Apply the lemma to the completed run and
the ordering of selections. The outcome on the realizing
input is correct for that input. Feasibility is independent
of profits, and optimality transfers by the common ordering.
This argument works even for an execution containing exact
equalities. No approximation to a real input is computed.

Use a fixed $0<\eta<\eps/2$ in Proposition~\ref{prop:uniform}.
The total list lengths, test counts, gate counts and list construction
costs are each $\Ot_\eta(W^{2+\eta})$ by Proposition~\ref{prop:uniform}.
Lemma~\ref{le:simulation} bounds the cost of the real execution by
$\Ot_\eta(W^{2+\eta})$ since $b_{\rm coef},b_{\rm tag}$ are polylogarithmic
in $2+W$. A fixed power of $\log(2+W)$ is
$O_{\eps,\eta}(W^{\eps-\eta})$ for $W\ge1$. Reading the classes,
constructing the initial selection, forming the kernel and
recovering the original identifiers cost $O(n+W)$ operations.
This proves the first assertion.
\end{proof}

\section{Integer comparison bounds used in the reduction}\label{sec:integer}
We give the construction in fixed dimension because the geometric
steps can introduce extra directions even when the input has one
row. The application in the main text uses $d=1$. The notation
is local to the appendices. Here $N_{\rm bit}=2+L+W$ is a bound for bit computations, distinct from the original item count $n$. When simulating a reduced one-row
instance in the real model we use the bound of
Lemma~\ref{le:uniform}.
Let $L$ be the binary input length. Write
\[
 W_j=\max\{1,\max_i(\max_a w_{ij}(a)-\min_a w_{ij}(a))\},
 \qquad V=\prod_{j=1}^d W_j,\qquad W=\max_j W_j .
\]

For the one-row application $V=W$. In the appendices a short
number uses $\log^{O(1)}(2+W)$ bits after kernelization.
The main parameters are collected here; quantities used only in one
auxiliary proof (such as a block or a temporary matrix) are defined there.
\begin{center}\small
\begin{tabular}{@{}llp{7.2cm}@{}}
\toprule Part & Symbols & Meaning\\ \midrule
Input & $n,m,W,P$ & Items, classes, weight and profit ranges\\
 & $V,d$ & Product of row ranges, original number of rows\\
Geometry & $\mathcal P,\mathcal S$ & Regular product, phase body\\
 & $\mathsf B,\mathsf K$ & Source budget, exception limit\\
 & $E,G,H_R$ & Frozen labels, exceptions, designated reserve marks\\
 & $h,T,\nu,R$ & Sum scale, transfer limit, diameter scale, rank bound\\
 & $M_F,U$ & Array size of a phase, total array charge\\
Pricing & $\mathsf L,\mathsf k,\mathsf p$ & Walk bound, retained prediction count, error radius\\
 & $\mathsf s,D,\mathsf H$ & Table size, drift, Hamming-distance bound\\
 & $q,r_i,M_i$ & Leaves per tree, samples in run $i$, group threshold\\
Simulation & $b_{\rm coef},b_{\rm tag}$ & Cleared coefficient and secondary-coordinate bit lengths\\
 & $G_{\rm gate},C_{\rm list}$ & Number of gates, total comparison-list length\\
\bottomrule
\end{tabular}
\end{center}
We use two measures of work. After preprocessing, a \emph{gate}
saves a sum or difference of two original integers or earlier
gates. A comparison asks for the sign of a linear combination of
these values with short integer coefficients. One may clear a
positive common denominator first. Count the length of its
list plus one. We call the original integers \emph{atoms}.
Their list includes the constant one. The total comparison
work is the sum of these charges and the short bit operations.
We keep track of the number of gates and the largest list
separately. This makes the conversion to bit time explicit.

Grage, Jansen and Schumacher~\cite{gjs} study convolution for
several rows. In our problem
each additional class imposes its own equation. We use the
multiple-choice recursion of Chen, Huang, Mao and Zhang~\cite{ch}
and refer to version 2 as \CH. Chen, Mao and Zhang~\cite{cm}
use sampling and pruning for scheduling. Here we must distinguish
the task of separating the wrong choices from that of recognizing
agreement with the best entries in restricted tables.

The construction of predictions ends in Section~\ref{sec:predict}.

For a supplied prediction walk one may start directly with
Section~\ref{sec:split}. The geometric recursion follows
the strategy of Chen, Huang, Mao and Zhang. The proofs of
the adapted geometric estimates appear in Appendix~\ref{sec:complete}.
\section{The geometric algorithm used in the reduction}\label{sec:interface}

This section describes the geometric recursion and the implementation
details that matter for bit complexity. We cite the version of the
preprint of Chen, Huang, Mao and Zhang specified in the bibliography
for attribution; the relevant formulas and hypotheses are stated locally.

\begin{lemma}[One-row kernel]\label{le:kernel}
There are $O(W^2)$ retained items and at most $O(W)$ labels
per nonzero displacement from an original baseline.
\end{lemma}
\begin{proof}
Section~\ref{sec:linear} keeps at most $2W+1$ integral
labels and one split label per displacement. There are at
most $2W$ nonzero displacements. The references add at most
one item per label with a retained change.
\end{proof}
\subsection{Records, prices and array sizes}

For the description of the recursion, take a strict
threshold $\Theta$ larger than every integral kernel cost.
The prediction construction will use this initial bound
without any search for a smaller threshold.
The working columns $v_i(a)$ may change as the algorithm proceeds.
They have bounded rank $r<R=O_{d,\sigma}(1)$ and short integer
coordinates. For a current product $\mathcal P $ of option sets put
\[
 f_\mathcal P (y)=\min\left\{\sum_{i,a}c_i(a)x_i(a)\ \middle|\
 \sum_{i,a}v_i(a)x_i(a)=y,\quad
 x_i\ge0,\quad\sum_a x_i(a)=1\right\},
\]
with value $+\infty$ when infeasible. A price $\pi$ gives the
lower bound $\pi y+m_\mathcal P (\pi)$ with
$m_\mathcal P (\pi)=\sum_i m_i(\pi)$ and
$m_i(\pi)=\min_a(c_i(a)-\pi v_i(a))$.
It supports $y$ when the bound is tight. Write
$\bar c_i(a)=c_i(a)-\pi v_i(a)-m_i(\pi)\ge0$.
A record $(y,A_y)$ is positive if $g_y=A_y-f_\mathcal P (y)>0$.
Before using a record, choose any reference tuple $b$ in
the product. Test
\[
 y-\sum_i v_i(b_i)\in
 \operatorname{lat}\{v_i(a)-v_i(b_i):i,\ a\in \mathcal P _i\}.
\]
Here $\operatorname{lat}$ denotes the integer span, computed
by integer elimination in fixed rank. The affine lattice is
independent of $b$. Every integral tuple passes this necessary
test, which need not certify feasibility. Compute the lattice
once per product and reuse it for all candidate totals.
A symmetric clip $T\widehat D$ is specified by a convex hull
of short vectors and possibly section equations. Initially
and after every lift take $\widehat D$ to be twice the convex
hull of the signed departures from fixed pivots, including
zero. Between lifts intersect with the current difference
span. This contains all current within-label differences,
since each is a difference of two departures. Define
\begin{equation}\label{eq:body}
 \mathcal S _y=\{u\in T\widehat D:
 f_\mathcal P (y+u)+f_\mathcal P (y-u)\le 2A_y\}.
\end{equation}
The algorithm packs positive records about selected records called
anchors, trims their menus, then works in the span of the retained
differences with the corresponding section of the anchor body.

During a phase some labels $E$ have been removed from the
geometric calculation. They still require one genuine choice
each. At other labels the calculation can use a reference $b_i$
and later replace it by a genuine choice on an exceptional set
$G$ with $|G|\le \mathsf K $. A marked set $H$ can impose a second bound
on $|G\cap H|$. A correction table minimizes
\begin{equation}\label{eq:table}
   \sum_{i\in E} c_i(a_i)
    +\sum_{i\in G}\big(c_i(a_i)-c_i(b_i)\big)
\end{equation}
at each specified original vector, using the same expression with
$w_i$ in place of $c_i$. To match a target, subtract from it the sum of
the reference columns on labels outside $E$. Use the resulting
difference as the index. Indeed, adding this reference sum
back to the index restores the genuine choices on $E\cup G$
and leaves all other labels unchanged. The identical identity
for costs gives the total cost.
We denote the required entry by $d_{\rm act}(y)$. It is enough
to keep an attaining tuple. An empty entry cannot pass the test.

\smallhead{Parameters and geometric facts}
Write $N=\max\{2,W\}$, $\ell=\lceil\log_2N\rceil$,
$h=\lceil N^\sigma\rceil$, with fixed rational $0<\sigma\le1$,
and $R=d+1+\lceil d/\sigma\rceil$. Use throughout the enlarged
scales of \eqref{eq:newscales}. In particular $h$ grows faster
than every fixed power of $\ell$. All sufficiently small kernels
can be solved by enumeration, with the cutoff depending only on
$d,\sigma$. The threshold algorithm of~\cite{ch} motivates the
construction. Its correctness with exact correction tables would
be insufficient here.

Lemmas~\ref{lem:model}--\ref{lem:oursdense} give direct
short-sum and reserve estimates, while Lemma~\ref{lem:shortlp}
handles the short product LPs. We use the standard lattice
basis algorithm of~\cite{lll}. The remaining arguments
below verify the geometric and counting properties used by the
prediction procedure. Write $M_F$ for a phase array size and
$U=Vh^d+\sum_F M_F$. In bounding $U$ we use the child estimates
proved in Lemma~\ref{lem:charge} below. They depend on the
individual array, never on a bound for $U$.

\smallhead{Dependence on the row ranges}
For completeness, in the proof of these estimates the initial
$h$-fold sum count of the starting difference set is at most
$\prod_j(4hW_j+1)=O_d(h^dV)$. The largest determinant can still
be bounded using $N$. The root clip is contained in
$\prod_j[-4W_j,4W_j]$. Use the open root box of radii
$(4T+2d+1)W_j$. The initial array and the count of
cell barycentres are $\Ot(h^dV)$, since the denominator there
is at most $d+1$. If the rank is smaller, count in the original
coordinates by injection. Later counts are made in the current
lattice. By Lemma~\ref{lem:rankties} the original projection is
injective on working differences, so every switch dictionary
has $O_d(V)$ displacement keys.

Let $\mathsf B _{\rm lift}\ge1$ be the polylogarithmic factor bounding
the sum of lifted child sizes divided by the parent size. The
ordinary children have sum of $(1+\sigma)$-powers at most
$M_F^{1+\sigma}/4$ by Lemma~\ref{lem:charge}. Assign weight
$M_F^{1+\sigma}/(4\mathsf B _{\rm lift}^{1+\sigma})^j$ after $j$ lifts.
The total weight of the children is at most half the parent
weight. There are at most $\lceil d/\sigma\rceil$ lifts along
a path. It follows that
\begin{equation}\label{eq:U}
 U=\Ot_{d,\sigma}\big((Vh^d)^{1+\sigma}\big)
   =\Ot_{d,\sigma}(Vh^{3d}),
\end{equation}
using $V^\sigma\le h^d$ and $\sigma\le1$. On an ordinary edge $M_{\rm child}\le
4^{-1/(1+\sigma)}M_F\le M_F/2$. Thus depth is polylogarithmic.

For the one-row application the following count uses
Lemma~\ref{le:kernel}. In statements for $d$ rows the
preprocessing hypotheses are $O_d(V^2)$ listed options,
$O_d(V)$ labels per nonzero baseline displacement and a
supporting price for a basic fractional solution with at most
$d$ split labels. The initial price must be determined by a
bounded tie system, extended by zero on complementary rows.
These hypotheses concern the starting kernel only.

On unedited baselines each displacement has $O_d(V)$ labels.
Each edited label adds at most one switch for that displacement.
There are at most $\Ot(U)$ edited labels. The post-trim working
differences are lattice vectors in $\nu \mathcal S $, so translating
them by $y_0$ puts them in the phase array.
There are at most $M_F$ such differences. With the initial
$O_d(V^2)$ entries this gives $\Ot(U^2)$ in all.

\subsection{What a long cost looks like in the traversal}\label{sec:cells}

A seed consists of one minimizing pivot on every copy and a
supporting price. Measure ties on each copy from that pivot.
Use the global integer perturbation of Section~\ref{sec:predict}.
By its independence property, the resulting cells are already
products of simplices in independent directions. The traversal
uses these costs for both pivot selection and LP values.
At a full cell solve the independent ties afresh. From a seed
at most $r$ price steps are needed, with denominators depending
only on the columns, as detailed in Lemma~\ref{lem:walkproof}.
A seed price is inherited, restricted to a subspace or extended
by zero in a lift.

Keep a pointer to a gate for the total relative cost of a
\emph{complete} pivot assignment, including temporarily frozen
copies. A pivot change adds the difference of two input costs.
A return to an earlier version restores its pointer. Keep the genuine choice at every snapshot and the frozen-set version.
To obtain the outside cost for a snapshot, subtract its own choices
on $E$, not choices in a later pivot tuple. Replacing
the at most $r$ varying factors of a cell by their simplex means
costs only a constant number of further terms. Thus each cell
vertex and each LP value at a short target uses one gate pointer,
$\Ot(h)$ atoms and short coefficients. Also
$m_\mathcal P (\pi)=c(b)-\pi v(b)$ whenever the current references minimize.
Deleting copies from an old descriptor only changes its outside
sum by terms on $E$. There is no need to store a separate long
sum for each nonsingleton list.

The traversal starts with the LP baselines. At anchors and
sources a support choice differs from a cell corner on fewer
than $R$ labels. A lift attaches to the source version, an
ordinary scan to the entry version. The replay and extraction
bounds thus give $\Ot(U)$ gates, including the temporary
corners. Computing each requested LP value by scanning its
visited cells involves only short simplex tests followed by
one cost expression. At a source $y_s$ the extra points
$y_s\pm 8R\gamma_c z_j$ of~\cite[Lemma 5.1]{ch} lie within
the same ordinary traversal window. Indeed the centre is in
$y_0+3\mathcal S _0$, the displacement belongs to $\mathcal S _0$, and the window
contains $y_0+4\mathcal S _0$ in the affine hull. Here $y_0$ is the anchor,
$\mathcal S _0$ its section and $z_j$ its phase spanner vectors.
Consequently these basic solutions also use stored cells.
To read their individual options one may replay a traversal
and scan the active lists once for each of the polylogarithmically
many sources per phase.

\section{How to keep the auxiliary geometry short}\label{sec:geometry}

A cell description gives exact objective comparisons, but a
support program for \eqref{eq:body} contains these objective
values as a row. Its optimal coordinates can depend on all
digits of the profits. We first construct a short inner body.
The distinction between an arbitrary section and the section
after trimming is important.

\subsection{An inner body for prescribed rational points}

At a positive record put $y=y_q$, $g=A_y-f_\mathcal P (y)>0$.
Let $\pi$ support $y$. Take the list $(v_j,c_j)$ of aggregate
vertices and globally perturbed costs of all cells in the traversal for
the record. Its length is $O_R(1)$ times the number of cells.
Let $r_j=c_j-f_\mathcal P (y)-\pi(v_j-y)\ge0$. At the centre $y$ a
convex combination of the entries has reduced cost zero.
Here is why the list suffices for both endpoints. By
Lemma~\ref{lem:walkproof}, proved in Appendix~\ref{sec:complete},
the traversal visits the cells covering each admissible
clipped endpoint $z=y\pm u$. In a cell supported at price
$\lambda$, all its vertices satisfy $c_j-\lambda v_j=\beta$
for one constant $\beta$. Express $z$ in the cell as
$\sum_j\alpha_jv_j$ with nonnegative coefficients of sum one.
The corresponding mixture costs $\lambda z+\beta$. Every
fractional choice of aggregate $z$ costs at least that much
by the supporting inequality. This proves optimality of
the mixture, even on a face shared by several cells. Apply
the argument separately at the two endpoints. This is the
cell representation used in~\cite[Lemma 9.3(b) and Proposition 9.4]{ch}.
Conversely all such combinations are genuine fractional
solutions. In particular every retained node of this list
has a representation by the gate construction of
Section~\ref{sec:cells}.

\begin{lemma}[Inner approximation at rational points]\label{le:inner}
Given a short positive integer $Q$, one can construct a symmetric
convex body $\mathcal S ^-$, possibly of lower dimension, with
\[
  \mathcal S ^-\subseteq \mathcal S _y,\qquad
  u\in \mathcal S _y,\quad qu\in\Z^r\text{ for some }1\le q\le Q
         \quad\Longrightarrow\quad (99/100)u\in \mathcal S ^- .
\]
This needs polylogarithmically many parallel rounds of comparisons
$r_j\le\alpha g$ with short rational $\alpha$, and nearly linear
work in the list and clip sizes apart from evaluating the
comparisons. Its support queries are product LPs with short data.
\end{lemma}
\begin{proof}
Use integral working coordinates, including the affine offset.
Anchor centres are integral by the affine test. If a fixed short
rational coordinate embedding is used, clear its common
denominator first. Bound the minors of the matrix with columns
$(1,v_j)$ by $\Delta$, for example by
$(R+1)!\max(1,\max_j\|v_j\|_\infty)^{R+1}$. Write $D=Q\Delta$.
At either prescribed endpoint $y\pm u$ an optimal basic convex
combination has its positive coefficients at least $1/D$ by
Cramer's rule, also in a proper affine subspace. The sum of
the two reduced costs is at most $2g$. Nonnegativity shows
that no entry used has $r_j>2Dg$.

Delete entries above this threshold. On the other entries
use
\[
              r'_j=\frac{\lceil1000r_j/g\rceil}{1000}.
\]
This is computed by binary search with the indicated comparisons.
Define $\mathcal S ^-$ using the original clip and two such convex
combinations at $y\pm u$ with combined rounded cost at most two.
The comparison $r'_j\ge r_j/g$ proves the first inclusion.
For the prescribed endpoints the rounded total is at most
$2+2/1000$. Mix each combination with mass $1/100$ of the
zero-cost centre. The new total is at most
$(99/100)(2+2/1000)<2$. This gives the second inclusion.
All nongeometric matrix entries now use $O(\log(2D))$ bits,
and all coefficients in this extra row have a common
denominator. Use Lemma~\ref{lem:shortlp} for
support, with two simplices and the clip.
\end{proof}

A $b_0$-barycentric spanner of a symmetric body is a basis in
the body for its span in whose coordinates every point of the
body has absolute coordinates at most $b_0$. We use
$3/2$-spanners for $\mathcal S ^-$. To obtain one, start with the
$2$-spanner of Section~\ref{sec:shortlp}. Maximize the absolute
value of each coordinate by support queries. If it exceeds
$3/2$, substitute a maximizing point for the corresponding
basis vector. The absolute determinant grows by a factor
greater than $3/2$ per substitution. In the initial coordinates
the final determinant is at most $r!2^r$ by the determinant
expansion. This is a bounded number of substitutions. Rank
zero uses the empty basis.

\subsection{The section in which the algorithm continues}

We give the denominator choices in reverse order of use. This
avoids any dependence of a precision bound on its own output.

\begin{lemma}[Section after trimming]\label{le:post}
Suppose a subspace $F$ has a basis of short integral vectors
$u_1,\ldots,u_k$ in $\mathcal S _y$, drawn from the working differences.
One can compute a true $2$-barycentric spanner of $\mathcal S _y\cap F$
with short entries. An upper bound for their lengths can be
chosen using only the working column bounds, the clip bounds
and the rank.
\end{lemma}
\begin{proof}
The zero subspace is immediate. In the coordinates of the
displayed basis the section contains the unit $\ell_1$ ball
by symmetry and convexity. For $x$ in this section put
$x'=(49/50)x$. The grid cube of step $1/(100k)$ containing
$x'$ has every corner within $\ell_1$ distance $1/100$ of
$x'$. Every corner therefore lies in the section, since it is
a sum of a point in $(49/50)(\mathcal S _y\cap F)$ and one in
$(1/50)(\mathcal S _y\cap F)$. The corners in working coordinates
have denominator at most $100k$. Lemma~\ref{le:inner} with
$Q=100k$ and convexity imply
\[
    \tfrac{19}{20}(\mathcal S _y\cap F)\subseteq \mathcal S ^-\cap F
                   \subseteq \mathcal S _y\cap F ,
\]
since $(99/100)(49/50)>19/20$. A $3/2$-spanner of the middle
body has coordinates at most $(3/2)(20/19)<2$ on the first
unscaled section. The vectors themselves are in $\mathcal S _y\cap F$.
All the bounded-rank LPs use short numbers with bounds
independent of how $F$ was selected. Indeed one can write its
equations using the integral working differences. The LP vertices
and the bounded number of subsequent coordinate solves have
short entries by determinants. This proves the claimed uniformity.
\end{proof}

In the application $F$ is the span of the post-trim differences.
We prove below that every such difference lies in
$(2/T_{\rm norm})\mathcal S _y$. Hence the hypothesis of
Lemma~\ref{le:post} holds for sufficiently large $N$.
This construction is repeated using the original list, independently
of the approximation used for trimming.

\subsection{Packing and trimming before the section is known}

For the entry body choose $Q$ in Lemma~\ref{le:inner} large
enough for the following points whenever they lie in $\mathcal S _y$.
\begin{enumerate}
\item Include $t(y_q-y_e)$ for two centres, with
$\gamma=1/50$, $\alpha=\gamma/(8R)$ and
$t=(1-\alpha)/(2\alpha)$.
\item Include the sums
\[
       D_0^{-1}\sum_{i\in Y}\epsilon_i
                 (v_i(x_i)-v_i(x_i^0)),\qquad
       |Y|\le T,\quad \epsilon_i\in\{-1,1\},
       \quad D_0\in\{9/4,12\}.
\]
Here $v_i(x_i)$ is the mean of a distribution and $x^0$ is
a basic optimum at the entry centre. The choices $x$ needed
are integral paddings and the basic source solutions of
\CH\ Lemma 5.1, with the frozen factors of $x^0$ restored,
or their integral reference choices.
\end{enumerate}
One uniform short integer $Q$ suffices. The first targets
are integral, and $t$ is fixed. For the second list there
are fewer than $R$ fractional factors of the entry optimum
and fewer than $R$ additional fractional factors of a basic
source solution. The remaining contributions are integral.
By Lemma~\ref{le:post}, the targets of the source LPs have
a denominator bound independent of this entry approximation.
For example one may take a common upper bound $\mathsf B _0$ on each
fractional mean denominator obtained by the target denominator
times the minor bound on the within-menu differences.
Then $12\mathsf B _0^{2R}$ suffices for the second list, increased
for any fixed coordinate embedding. Such bounds can be
computed with worst-case column bounds before the trim.
No point of the second list needs to be enumerated.

For an entry let $z_1,\ldots,z_k$ be a $3/2$-spanner of the
resulting $\mathcal S ^-$ and put
$\mathsf B _e=\{\sum_j\lambda_j z_j:|\lambda_j|\le 2\}$.
For every point $u$ on the preceding lists lying in $\mathcal S _e$,
its coordinates have magnitude at most $(3/2)(100/99)<2$.
In particular $u\in \mathsf B _e$. Always $\mathsf B _e\subseteq 2R \mathcal S _e$.
We need no inclusion of the full untrimmed $\mathcal S _e$ in $\mathsf B _e$.

\begin{lemma}[Entry guarantees]\label{le:entry}
Process positive records in decreasing slack, assigning $q$
to an earlier anchor $e$ if $y_q-y_e\in(\gamma/(2R))\mathsf B _e$.
Then $y_q-y_e\in\gamma \mathcal S _e$, and the sets
$y_e+\alpha \mathcal S _e$ for distinct anchors are disjoint.
The trim below loses at most $(9R/2+3/2)T_{\rm norm}$
used options of an incoming padding, in addition to the
fewer than $R$ fractional entry factors moved to $E$.
Every remaining within-label difference belongs to
$(2/T_{\rm norm})\mathcal S _e$. On any set of at most $T$ labels
the sum of the marking scores defined in Lemma~\ref{lem:resets}
is at most $48R^2$.
\end{lemma}
\begin{proof}
An accepted difference lies in $\gamma \mathcal S _e$ and $g_q\le g_e$.
If two private bodies $y_e+\alpha \mathcal S _e$ and $y_q+\alpha \mathcal S _q$
intersect, write $u=y_q-y_e=\alpha(w_e-w_q)$ with
$w_i\in \mathcal S _i$. Put $\phi(b)=f_\mathcal P (y_e+bu)$. The two midpoints
of the opposed endpoint pairs give
$\phi(-t)+\phi(1+t)\le A_e+A_q$. Convexity yields
$\phi(t)-\phi(0)\le\phi(1+t)-\phi(1)$, whence
\[
 \phi(-t)+\phi(t)\le 2\phi(0)+g_e+g_q\le2A_e .
\]
Also $tu=(1-\alpha)(w_e-w_q)/2$ is in the common clip.
Thus $tu\in \mathcal S _e$ and the first list gives $tu\in \mathsf B _e$.
Since $1/t\le\gamma/(2R)$ the later centre would have
been assigned. This proves disjointness.

Put $Z_i=v_i(x_i)-v_i(x_i^0)$ and let $\rho_i(x_i)$ be
its sum of absolute coordinates, with infinity outside
the entry span. The reflection calculation in Lemma~\ref{lem:resets}
below, applied before trimming, and the clip imply
$\sum_{i\in Y}\epsilon_i Z_i\in D_0 \mathcal S _e$ in the two applications
above. For incoming paddings the distance and cost parameters
are $\gamma,3/2$, since interpolation from the anchor
towards the point at displacement $(y_q-y_e)/\gamma$
costs at most $2\gamma g_e$ above the anchor plane, and
$g_q\le g_e$. Thus $\max(2+\gamma,3/2+2\gamma)\le9/4$.
For the extended reference and source solutions the parameters
are $4,4$ as shown below, giving $D_0=12$. Taking singletons
first gives membership in the entry span. For each coordinate
choose the signs that make the contributions nonnegative.
The second list then gives
\[
                 \sum_{i\in Y}\rho_i(x_i)\le 2kD_0 .
\]
The trimming rule keeps options with $\rho_i\le1/T_{\rm norm}$
and root reduced cost at most $g_e/T_{\rm norm}$, moving
fractional factors to $E$. Since $T>6RT_{\rm norm}$, at
most $(9R/2)T_{\rm norm}$ used choices fail the first test
and fewer than $(3/2)T_{\rm norm}$ fail the second. Indeed
any first subset violating the count bound would already
have size at most $T$. Two retained options on a label
differ by a vector in $(2/T_{\rm norm})\mathcal S _e$, since their
coordinate sums are small and each basis vector lies in
$\mathcal S _e$. This proves the hypothesis used for the phase section.

For the last assertion work after the section has been
computed. At any large source $y_s$ the mean of the two
LP values in each pair defining $M(y_s)$ is below the
affine root ceiling. Subtract the root supporting plane.
The two resulting numbers are nonnegative, so each is less
than $4g_e$. The convex hull of these endpoints contains
$y_s+2\delta \mathcal S $ by Lemma~\ref{lem:charge}, using only the
direction construction there. Thus all $2r$ witness targets
$y_s\pm 8R\gamma_c z_j$ are feasible and their optimal root
reduced costs are at most $4g_e$ by convexity. Their root
displacements belong to $(3+8R\gamma_c)\mathcal S \subseteq4\mathcal S $.
This argument needs no later success of the count test.
For the source references round a basic solution at $y_s$ to
support choices. Its initial root reduced cost is below $2g_e$.
The fewer than $R$ changes add at most $R\nu \mathcal S $ in displacement
and $Rg_e/T_{\rm norm}$ in reduced cost, giving the same
parameters $4,4$ for large $N$. Restore all deleted factors
by their entry distributions in these estimates.

For marking, sum the coordinate bounds for the $2r$ witnesses
and the reference assignment and add the normalized root cost
of the references. The sum of the pointwise maxima is at most
$24R(2r+1)+4\le48R^2$ since $r<R$. This proves the final
assertion. There is no dependence on the marking argument
in the construction of the section. The estimate for the
incoming padding alone justifies the trim, and the witness
estimate applies only afterwards.
\end{proof}

\smallhead{Exact window tests}
Use the true section in every subsequent geometric argument.
For the actual root or source window test at an offset $u$,
test its clip and look up both original values at $y\pm u$
in the stored traversal. If an endpoint is missing, reject.
Every true clipped pair was visited. If both are found the
test is exactly \eqref{eq:body}. The phase array and the
classification directions use the true $2$-spanner from
Lemma~\ref{le:post}. No threshold has been rounded in a
test of positivity or in a comparison of LP values.

\subsection{Rounding in a fibre}

An auxiliary label $u_i(a)\in\Z^e$ represents an option's
departure from its reference $b_i$, with $u_i(b_i)=0$.
A linear decoder $\Phi$ gives the working departure.
Let $C$ be a symmetric coordinate box containing all these
labels and write $z(x)=\sum_{i,a}x_i(a)u_i(a)$.
Lemma~\ref{lem:oursbox} provides this representation below.
For a trial budget $\mathsf B _*>0$ retain only options with reduced
cost at most $2\mathsf B _*/\tau$ and keep the minimizing references.
If $p'$ is the number of copies, raised to at least one, use
\[
 r'_i(a)=\frac{\lceil 1000p'\bar c_i(a)/\mathsf B _*\rceil}{1000p'}.
\]
Use the same mesh even if further copies are removed. Summing
the individual rounding errors with unit mass on each surviving
copy gives
\begin{equation}\label{eq:fib}
 \bar c(x)/\mathsf B _*\le r'(x)\le\bar c(x)/\mathsf B _*+1/1000 .
\end{equation}

\begin{lemma}[Rounded fibre]\label{le:fib}
Let $J'=\{z(x)+\zeta:r'(x)\le1/8,\ \zeta\in hC\}$,
$\mathsf K '=J'\cap\Phi^{-1}(t)$, and $h\ge e$.
\begin{enumerate}
\item For $u\in \mathsf K '\cap\Z^e$ there is an integral choice
of true reduced cost at most $\mathsf B _*/8$ and sum $z_f$ with
$u-z_f\in 2hC\cap\Z^e$.
\item Suppose $z_0=z(x_0)$ has $\Phi z_0=t$ and
$r'(x_0)\le1/8$. If the width of $\psi$ on $\mathsf K '$ is at
most $W_*$, a price $\beta$ exists such that
$l=\psi-\beta\Phi$ satisfies $l(u)-l(v)\le W_*$
for every $u\in \mathsf K '$ and $v\in J'$, and
$h_C(l)\le W_*/h$.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first part minimize $r'(x)$ subject to
$z(x)+\zeta=u$ and $\zeta\in hC$. The bound $1/8$ is
already guaranteed by feasibility of the given point, so
omit that inequality. Writing each interval as a simplex
leaves only $e$ linking equations. In a basic optimum at
most $e$ copies are fractional. Replace those by references.
Cost cannot increase and the displacement error belongs
to $eC$. Including the offset gives $(h+e)C\subseteq2hC$.
The error is integral as the difference of two integral points.

For the second part take a dual price for minimizing $\psi$
on the slice $\Phi z=t$ of $J'$. By LP duality
$\min_{J'} l=\min_{\mathsf K '} l$, and on $\mathsf K '$ subtracting the
price preserves width. This gives the asserted two-point
inequality. Use $u=z_0$ and $v=z_0-\zeta$ for every
$\zeta\in hC$ to obtain the support bound. These LPs
contain only short data by Lemma~\ref{lem:shortlp}.
\end{proof}

\section{Producing predictions without any correction table}
\label{sec:predict}

We now turn to the main structural question. Is the expensive
table at a positive-rank source necessary in order to find
a list containing a prediction close to an optimum?
The threshold algorithm of \CH\ prices the exceptions first and
builds the reserve after learning exactly which labels to
avoid. Here we reverse this order. A reserve is needed only
in a proof by contradiction. This makes it possible to
prepare for all exceptional sets at once.

\begin{theorem}[A list for arbitrary costs and menus]\label{th:dictionary}
Assume the starting kernel conditions from Section~\ref{sec:interface}
and integral costs of arbitrary magnitude. For fixed positive integer
$d$ and $\xi>0$, there is a
deterministic construction with $\Ot_{d,\xi}(V^{2+\xi})$
comparison work after preprocessing. It outputs a walk
of complete kernel assignments with at most
$\Ot_{d,\xi}(V^{1+\xi})$ single-label changes and marked
positions. If the instance is feasible, one marked assignment
differs from the preferred optimum on at most $O_{d,\xi}(V^\xi)$ labels.
At most $\Ot_{d,\xi}(V^{1+\xi})$ gates and lists of length
$\Ot_{d,\xi}(V^\xi)$ suffice.
The construction uses no numerical correction tables. A
marked assignment itself need not meet the capacity.
\end{theorem}

Fix the common perturbation below before choosing the optimum.
We take the lexicographically first optimum of that perturbed
kernel. The prediction assertion concerns this specific choice.

Theorem~\ref{th:dictionary} concerns prediction alone.
In particular, testing each prediction by a separate
quadratic-time computation would lose a power of $V$.
We first prove two ingredients that isolate the exceptional
labels from the geometry. Appendix~\ref{sec:complete},
Subsection~\ref{sec:effective}, gives explicit constants
for the reserve and verifies the order of their choices.

\subsection{Small sets of labels preserving many sums}

For a symmetric finite set $A$ of integral working vectors
containing zero write $hA$ for the sums of $h$ elements
with repetition. We use Lemmas~\ref{lem:model} and~\ref{lem:oursbox}
at scale $h$ and at fixed multiples $H$ of $h$. Indeed
$|hA|\le O_d(h^d V)$ by the short-sum invariant, so
$|hA|\le h^b$ for a fixed $b=b(d,\sigma)$.
Doubling gives $|HA|=O_{d,\sigma,H/h}(|hA|)$ for $H\ge h$.
The same reasoning applies to every symmetric subset
containing zero. Write $C_d'$ for a common doubling constant,
which may also depend on $\sigma$.

\begin{lemma}[Few generators suffice]\label{le:few}
There is a symmetric subset $\mathsf B \subseteq A$ containing zero
with $|\mathsf B |=O(\log(2+|hA|))$ and
\[
                        |h\mathsf B |\ge c\, |hA|
\]
for a constant $c>0$ depending only on $d,\sigma$.
It can be found with $\Ot_{d,\sigma}(h|hA|^2)$
short operations.
\end{lemma}
\begin{proof}
Start with zero. As long as adjoining some $\pm v$ at
least doubles $|h\mathsf B |$, do so. This gives the size bound.
For the work, keep a dictionary of the shortest length
of every element of $h\mathsf B $. For a candidate $v$ and a key
$x$ of length $l$ generate $x+jv$ for $|j|\le h-l$.
Keep the shortest length at each resulting key. This
tests one candidate in $\Ot(h|h\mathsf B |)$ work. The sum of
the successive sizes $|h\mathsf B |$ is at most $2|hA|$.

Put $\mathcal S =h\mathsf B $ at termination. For any $v\in A$,
\[
       |\mathcal S +\{0,v,\ldots,hv\}|
         \le |2h(\mathsf B \cup\{\pm v\})|
         \le C |\mathcal S |,\qquad C=\lceil 2C_d'\rceil .
\]
For sufficiently large $N$ we have $h\ge 2C$.
For the finitely many smaller values of $N$, one can
take $\mathsf B =A$ by enlarging the fixed constants since the
working vectors are bounded in terms of $N,d,\sigma$.
Among the first $C+1$ translates two intersect. Thus
$m v\in 2\mathcal S $ for some $1\le m\le C$. Consider in order
the translates $\mathcal S +jmv$, $0\le j\le\lfloor h/m\rfloor$.
Select the first one and each subsequent translate disjoint
from all those already selected. There are at most $C$
selected translates. The centre of any skipped translate
differs from a previously selected centre by an element
of $2\mathcal S $. A newly selected centre is one step $mv\in 2\mathcal S $
after the preceding visited centre. Inductively all
visited centres are in $(4C+2)\mathcal S $. This uses the symmetry
of $\mathcal S $ and $0\in \mathcal S $.

Use labels for $\mathsf B $ at scale $H=(8C+4)h$. Represent each
$jmv$ just obtained by at most $H/2$ terms of $\mathsf B $.
Their label sum is well defined. Comparing the representation
of $(j+1)mv$ with the two for $jmv$ and $mv$ proves
that its label is $(j+1)$ times the label $z$ of $mv$.
At $j=\lfloor h/m\rfloor\ge h/(2C)$ this implies
$z\in (8C+4)C\, C_\mathsf B $. Let $D$ be the least common
multiple of $1,\ldots,C$. Assign to $v$ the integral
vector $(D/m)z$, which decodes to $Dv$. Thus each
element of $hA$ can be assigned a point in a fixed
dilate of $hC_\mathsf B $ and distinct sums must have distinct
points by decoding. The box count bounds their number
by $O(|h\mathsf B |)$, as required. The case $A=\{0\}$ is immediate.
\end{proof}

We apply this lemma to the signed departures from the
source references on a pool $I$ of labels. Write $A_I$
for these departures with zero included. Each selected
nonzero generator can be supplied by one label. The sum
count $m_I=|hA_I|$ is at most the phase size $M_F$.
Indeed each signed departure lies in the phase lattice
and in $\nu \mathcal S $. Since $h\nu<1$, their sums, translated
by $y_0$, belong to the phase array. Let $u_i$ be the labels and $\Phi$ the
decoder of Lemma~\ref{lem:oursbox} at scale $h$, with
$\Lambda=\Z^e$ and box $C$. Thus $u_i(b_i)=0$,
all labelled within-copy differences lie in $C$ and
$\Phi u_i(a)=v_i(a)-v_i(b_i)$. Also
$C\subseteq C_1\conv u(A_I)$ for a constant $C_1$.
We distinguish the labels of copies from the integer
vectors $u_i(a)$ by including an option argument for
the latter.

\begin{lemma}[A reserve after deletions]\label{le:robust}
From the pool one can remove a set $X$ of $O(h\ell^2)$
copies. On the final pool $I'=I\setminus X$ there is
either rank zero or the following guarantee, with the
auxiliary coordinates built on $I'$. There is a designated
set $H_R$ of $O(h\ell)$ labels so that, for every $G$
with $|G\cap H_R|\le h/4$, there exists a reserve
$R_G\subseteq I'\setminus G$ of size at most $C_Rh$
realizing all sums in
\[
                     a_{R_G}+(2hC\cap\Lambda).
\]
Here $C_R$ is a fixed constant and $a_{R_G}$ itself is
attainable on the reserve. The choice of the reserve may
depend on $G$. On a pool with $p_{\rm act}$ active options,
the preparation costs
$\Ot_{d,\sigma}(h^{O(1)}(p_{\rm act}+M_F^2))$ short
operations with an absolute exponent on $h$.
\end{lemma}
\begin{proof}
On the current pool build disjoint sets of labels, one
at a time. Each set supplies the generators in
Lemma~\ref{le:few} for the then remaining pool and also
generates the entire remaining auxiliary lattice. For
the latter property start with a basis of the real span
from the labelled generators, then insert generators
outside their integer span. Every such insertion cuts the
index by a factor at least two. The initial minor is
polynomial in $N$ by the box bound and the rank bound.
Hence $O(\ell)$ labels suffice. Use the auxiliary
coordinates of the beginning of this attempt throughout.

After each set is put aside, check whether the remaining
$h$-fold sum count has dropped below $(1-\eta_b)$ times
the count at the start of this attempt, where $\eta_b$
is fixed below. On a drop remove all sets
put aside in this attempt permanently and restart.
Until a drop the remaining lattice in these coordinates
is the full one by the following coset argument.
If one original label vector were outside the remaining lattice,
the remaining $h$-fold sums and that generator plus the
remaining $(h-1)$-fold sums would be disjoint by preservation
of equalities. For $h\ge2$ sufficiently large, $hY\subseteq 2(h-1)Y$
for the remaining symmetric generator set $Y$. Doubling at scale
$h-1$ gives $|(h-1)Y|\ge |hY|/C_d'$. Both the remaining $h$-fold
sums and the removed generator plus $(h-1)Y$ belong to the initial
$h$-fold sums. Their cosets in the initial auxiliary lattice are
distinct, so their combined size would be at least
$(1+1/C_d')$ times the remaining $h$-fold count.
Taking $\eta_b=1/(2(C_d'+1))$ excludes this possibility.
Each set therefore supplies the full lattice and an
$h$-fold sum count at least $c(1-\eta_b)m_{I'}$
when the attempt succeeds. Stop successfully after
$\lceil(C_R+2)h\rceil$ sets. Their union is $H_R$.
For emphasis, let $m_0\ge1$ be the initial sum count and let
$m_j$ be the sum count after the $j$th failed attempt. Each failure
removes all sets put aside and gives $m_{j+1}<(1-\eta_b)m_j$.
Thus $1\le m_j<(1-\eta_b)^j m_0$ bounds the number of failures by
$O_{\eta_b}(\log(2+m_0))=O(\ell)$. Each removes $O(h\ell)$ labels.
The removal bound follows, including the final interrupted attempt.
If rank becomes zero, all remaining options have the same decoded
vector as their reference and the rank-zero alternative applies.
There is no circular dependence on $C_R$ as the
following argument shows.

On a successful attempt, even after deleting $G$ and any
$C_Rh$ additional copies, one entire designated set is
untouched. In particular the remaining signed generators
still span the lattice and their $h$-fold sum count is at
least $c(1-\eta_b)m_{I'}$. We give the block construction
of~\cite[Theorem 3.5]{ch} explicitly. For each of a proposed
constant number of disjoint blocks start with the attainable
set $\mathcal S =\{0\}$. In each of $C_2 h$ steps select a still
unused copy and one option whose label $u$ maximizes
$|(\mathcal S +u)\setminus \mathcal S |$. Use up the copy and replace $\mathcal S $
by $\mathcal S \cup(\mathcal S +u)$. The two cases use its reference and its
selected option. Negating the shift preserves the increment,
so comparison with signed generators is valid.

Let $Y$ be the signed generators, including zero, remaining
after all blocks. For now suppose the total block length
does not exceed $C_Rh$. The intact designated set ensures that the construction never runs
out of nonzero choices in positive rank: it spans the full lattice
and none of its copies has been used. More explicitly, among the
$\lceil(C_R+2)h\rceil$ pairwise disjoint sets, at most
$\lfloor h/4\rfloor+C_Rh$ are hit by $G$ or by the already used
copies. This is strictly fewer than their number, uniformly for
all passing $G$. No choice of set or block enters the marking rule.
We choose the constant $C_R$ as in Appendix~\ref{sec:effective}
before forming these sets. All generators of $Y$ were available throughout.
When $|jY|\ge2|\mathcal S |$, some generator gives increment at least
$|\mathcal S |/(2j)$. Otherwise by subadditivity of the increment,
every $v\in jY$ would give $|\mathcal S \cap(\mathcal S +v)|>|\mathcal S |/2$, contrary
to the sum of these intersections being at most $|\mathcal S |^2$.
Thus the set grows by a factor at least $1+1/(2j)$
until half the size of $jY$ is reached. Starting at
$\lceil\sqrt h\rceil$ and doubling up to $h$, the first
scale needs $O(\sqrt h\log N)$ steps and subsequent
scales need $O(j)$ by doubling. Thus a fixed $C_2$
suffices independently of the number of blocks.
Every block has density bounded below by a positive
constant in $C_2hC\cap\Lambda$. It generates $\Lambda$,
since the polynomial box size prevents doubling at
every step, and at a nondoubling step all of $Y$ are
differences of attainable sums by greediness. The
box filling argument of Lemma~\ref{lem:oursdense}, applied
to the block box with $a=2$, now
gives a fixed number of blocks filling the required
translate. Choose $C_R$ to bound their total length
divided by $h$. This choice depends only on the fixed
constants just obtained. No reserve is actually computed
for an unknown $G$.

For the work, use Lemma~\ref{le:few} and fixed-rank
lattice operations $O(h\ell)$ times, with the full
active lists available at every call. The $h$-fold
sum counts can also be formed from successive sums
with all generators using $\Ot(h M_F^2)$ work per call.
This proves the claimed bound.
\end{proof}

\subsection{How to follow a solution through a phase}

We summarize the state of the recursion so that one can
see which parts of~\cite{ch} need changes. Start the recursion with the single kernel target, its strict
initial cap and the empty frozen and exceptional sets. For
each packing, process the positive records in decreasing
slack order. Assign each to the first previously selected
anchor that passes the entry test of Lemma~\ref{le:entry}.
If none passes, make this record an anchor. A phase starts
at an anchor of slack $g_0$ with centre $y_0$, price
$\pi_0$ and a basic fractional optimum. After the entry
trim of Lemma~\ref{le:entry}, each surviving menu contains
a fixed option $r_i^0$ chosen there. A label transferred
to $E$ leaves the current product altogether. To compare
subsequent sums in the original coordinates of this
phase, put its fixed root contribution back. Thus a sum
$y$ on the untransferred labels is represented by
$\bar y=y+w_0(E)$, where $w_0(E)$ includes exactly the
frozen contributions of this phase, using the original
fractional means for the labels fractional at entry.
Use the affine lattice of this translated product to
index the array. For clarity all tests below take place
in the relevant span, with this offset removed whenever
the formula uses $y$.

The following objects have different roles.
\begin{enumerate}
\item The regular product $\mathcal P $ consists of the retained
menus outside $E$. Its linear relaxation has value
$f_\mathcal P $. An integral assignment $x$ in the proof keeps
its actual options throughout. On exceptional labels
$G$ outside $E$, its actual options need not be regular.
The \emph{padding} replaces just those options by the
currently stored regular references. At entry, an actual
choice lost by trimming is made exceptional. An old
exception remains exceptional until its label enters $E$.
\item The phase body $\mathcal S $ is the section of the entry
body by the span of the post-trim differences. It remains
fixed through the passes. Every regular difference lies
in $\nu \mathcal S $, $\nu=2/T_{\rm norm}$. The root test requires
$\bar y\in y_0+3\mathcal S $ and strictly less than $2g_0$ total
root reduced cost after restoration of the frozen factors.
The resulting cap on the outside cost is called
$A_{\rm root}(y)$. It is affine since the frozen factors
are fixed. Let $\mathcal S ^{\rm ent}$ denote the body before taking
this section whenever the distinction matters.
\item A descriptor consists of a price $\pi_a$, an
allowance $\mathsf B _a$, references minimizing at $\pi_a$ and
a counter $j$. For a target in the array its cap is
$\min(A_{\rm root}(y),\pi_a y+m_\mathcal P (\pi_a)+\mathsf B _a)$.
Initially use the root price and allowance $2g_0$,
the entry references and counter zero. At a later
counter $j$ the ordinary choices on a tracked path
have individual reduced cost at most $3\mathsf B _a/(2\tau)$
after the new exceptions have been made. An old
continuation keeps its descriptor on the surviving
labels. Deleting labels removes nonnegative reduced
costs and cannot break a strict cap at the descriptor
price.
\item A fixed family of lattice directions $v_l$ has
$2\delta \mathcal S \subseteq\conv\{\pm v_l\}\subseteq \mathcal S $
for a small rational constant $\delta>0$. Lemma~\ref{lem:charge}
specifies $\delta$ and constructs the directions from the
phase spanner before any pass. For a cap $A$ the test is
\[
  M(y)=\max_l\frac{f_\mathcal P (y+v_l)+f_\mathcal P (y-v_l)}{2}<A .
\]
When it passes the record is called large. The
complement includes equality. If the padding costs
less than $M(y)$, deleting further labels until the
last pass preserves a strict terminal record. Indeed
putting back the deleted padding on both endpoints
shows that $M$ can decrease by at most the cost of
these deleted choices. The root window and cap follow
from the reference bounds recalled below. At the end
the terminal scan uses $\min(A_{\rm root},M)$.
\item Group large records of the same counter into
the grid cells defined in Lemma~\ref{lem:resets}. Pick one
member per cell as a \emph{source} $y_s$. Its price
$\pi$ supports a basic optimum there. Take minimizing
references $b_i$ from that optimum. At this price the
largest incoming allowance is
\[
 \mathsf B _0=\max_{q\text{ in the group}}
         (A_q-\pi y_q-m_\mathcal P (\pi)).
\]
Write $\mathsf B _b$ for the largest descriptor allowance of
members in the group. With $\theta_j(\mathsf B )$ defined below,
$\Gamma$ is generated by within-label differences of
options with reduced cost at most
$(\theta_j(\mathsf B _b)+\theta_{j+1}(\mathsf B _b))/2$ at $\pi$.
The reason for distinguishing $\mathsf B _b$ and $\mathsf B _0$ is
the price variation estimate in Lemma~\ref{lem:resets}.
\end{enumerate}

In the analysis a source reset passes if at most
$\lfloor h/4\rfloor$ of the actual exceptions are
marked. The original source marks of Lemma~\ref{lem:resets} identify
large individual contributions of the new references
and the basic source solutions. When the test passes,
update the padding on $G$ to the new references.
The tested points move within $y_s+\gamma_c \mathcal S $.
The cap at the new price is valid because the reset
only removes nonnegative reduced costs at that price.
Lemma~\ref{lem:resets} keeps the root test
valid, including after subsequent transfers to $E$.
The algorithm need not see the outcome of this count
test. It always keeps the old continuation of an active
descriptor and transfers the marks to $E$ at the end
of the pass. On a failure this consumes more than
$h/4$ of the tracked exceptions. On a success there
is a separate proposal or exit, as proved below.
At a lift the new product goes to a child phase with
its own copy of $E$. It does not participate in later
transfers in the parent.

The geometric problem that remains at a source is to
choose \emph{one} new allowance for all successful
paddings that might still be optimal. Removing an
unknown $G$ may shrink a fibre or destroy the supply
of switches. Lemmas~\ref{le:few} and~\ref{le:robust} protect the supply.
We next protect the fibre and find the allowance.

\smallhead{Order of operations in a phase}
The following description makes the two uses of a frozen set explicit.
Only the list of frozen labels is needed. The algorithm never knows
the exceptional labels of the optimum.
\begin{enumerate}
\item Trim at the anchor. In rank zero output the current
complete references as one prediction and return. Otherwise
initialize the entry descriptor. Fix the phase directions once.
\item In a pass, hold the frozen set fixed. Compute the LP
values at the array centres and the endpoints used for $M$.
Scan each descriptor with its own cap. Keep one old continuation
for each descriptor that has at least one large record.
Group these records by grid cell and counter.
\item At each source compute the common witnesses and original
marks. Rescan the entire array with the source cap, the root
cap, both windows and the congruence. If there are large
candidates, run the trial search below. Collect the additional
marks from every tested allowance, including discarded trials.
Commit at most one result at that source.
\item For a lift, start a separate child packing immediately
from the current frozen set enlarged only by that trial's $X$.
For a restriction, save its new descriptor and request transfer
of $X$ in the parent. Do not retain intermediate trial products.
\item For the next pass of the parent freeze the union of
all marks and requested transfers. Restrict the old continuations
and the proposed new descriptors to the remaining labels.
The regular menus in the parent are the full surviving post-trim
menus. In particular a cheap threshold used to certify a
restriction does not permanently trim these menus.
\item Repeat until the list is empty or the pass bound of
Lemma~\ref{lem:charge} is reached. In both cases perform one
terminal scan with the final frozen set. Pack its positive
records and recurse at every selected anchor.
\end{enumerate}
An exit is an event in the proof. Running the final scan on
all targets is what makes a test for this event unnecessary.

\subsection{Which allowances have to be tested}

Work in a positive-rank phase. We give all kernel options
distinct indices, with the original baseline first in each
menu. Apply an integer perturbation of the form in
\CH\ Lemma A.4 once to the whole kernel, using rank
bound $R$ in place of $d$. Use a common multiplier large
enough also to preserve every strict comparison of
integral kernel assignment costs. Explicitly, if $Q_0$
is the number of options, $J_0$ bounds the minors of all
tie systems and $p$ bounds the number of labels, take
\[
 b_0>4(R+1)(J_0+1)(Q_0+1)^{2R+2},\qquad
 q_j=\sum_{l=0}^{2R+1} j^l b_0^l,\quad
 D_0>4(p+R+1)(J_0+1)\max_j q_j .
\]
Use $D_0 c_i(a)+q_{j(i,a)}$ and subtract the perturbed
baseline at that label. The base $b_0$ and multiplier $D_0$ can be chosen short.
Use the uniform column and minor
bounds of Lemma~\ref{lem:rankties}. We verify simultaneous validity for every working
restriction in Lemma~\ref{lem:rankties}. A minimal dependence uses at most
$R+1$ ties, its integer coefficients are bounded by
$J_0$, and cancellation first forces the perturbation
sum to vanish, then every power sum to vanish. The
Vandermonde matrix on at most $2R+2$ distinct indices
is nonsingular. Thus fewer than $R$ labels can have ties
at any one working price. The scaled original price
still supports the original baselines as a seed. Use
the initial traversal to obtain the perturbed basic
optimum at the target, allowing pivot changes on this
traversal. All switches, costs and optima in this section
refer to this perturbed objective. Gate totals are formed
with the same common multiplier and short additive terms.
One can store those terms as separate short offsets.

\smallhead{One perturbation throughout}
The actual costs for every local cell computation are the same
globally perturbed costs $c^g$. A seed may have several minimizing
choices. Choose the inherited one on each label. For the
initial seed use the unperturbed supporting price multiplied
by the common multiplier. For an option $a$ the new adjusted
difference from the baseline is
\[
 D_0\big(c_i(a)-c_i(b_i)-\pi(v_i(a)-v_i(b_i))\big)
        +q_{j(i,a)}-q_{j(i,b_i)} .
\]
Here $\pi$ denotes the initial unscaled price. The bracket
is nonnegative and the last difference is strictly positive
for every nonbaseline option. The initial pivot sum is
therefore exposed, even when the fractional target itself
is no longer supported at this price. At any later seed the ties have independent differences
by the preceding argument, with all ties at one label
measured from its chosen pivot. We
prove the traversal property directly below. Only the support
LPs with wholly short data may use their own internal tie
rules. Those computations do not change the costs $c^g$.

Start with a root cap strictly above every integral cost.
Fix an optimum for the proof. Follow it as in \CH\ Section 6,
always retaining its actual choices. At a source of counter
$j$ use the basic solution, price $\pi$, references $b_i$,
incoming maximum $\mathsf B _0$ and lattice $\Gamma$ defined in the preceding descriptor construction.
Write $y_s$ for the source total, $y_b=\sum_i v_i(b_i)$
and $m=m_\mathcal P (\pi)$. Put $M(y)=\max_l(f_\mathcal P (y+v_l)+
f_\mathcal P (y-v_l))/2$ with the classification directions
$v_l$ constructed in Lemma~\ref{lem:charge}. Here $\mathcal P $ is the product outside
$E$ at the start of this pass. For the reset scan take
\[
     A^-(y)=\min\{A_{\rm root}(y),\ \pi y+m+\mathsf B _0\}.
\]
Require the two closed windows
\[
 \bar y-y_0\in 3\mathcal S ,\qquad y-y_s\in\gamma_c \mathcal S ,
 \qquad \gamma_c=\delta/(4096R),
\]
and the congruence $y-y_b\in\Gamma$. In the first window
$\bar y$ adds the entry contributions of the frozen factors
of this phase. In the second the same offset cancels. Let $\mathcal Y$ be the set passing
these tests and $M(y)<A^-(y)$. There is no test of
the original correction cost in this scan.

For a passing exceptional set, reset its padding to
the new references on $G$. Its cost $c_{\rm pad}$
is strictly below $A^-(y)$ by Lemma~\ref{lem:resets}.
Explicitly, at the incoming target $y_q$ the old padding
has cost strictly below $A_q$, hence its reduced cost at
$\pi$ is below $A_q-\pi y_q-m\le \mathsf B _0$. Replacing its
exceptional choices by minimizers can only decrease this
reduced cost. At the changed target $y$ use the root
ceiling again, as guaranteed by the marking estimate.
If $c_{\rm pad}<M(y)$ the strict terminal transfer below
applies whether or not $y$ is in $\mathcal Y$.
Otherwise $y\in\mathcal Y$ and
\begin{equation}\label{eq:band}
  \mathsf B _{\min}:=\min_{z\in\mathcal Y}(M(z)-\pi z-m)
    \le b_x:=c_{\rm pad}-\pi y-m < \mathsf B _0 .
\end{equation}
An empty list needs no new continuation. Otherwise
$\mathsf B _{\min}>0$. If it were zero, the endpoints of every
classification pair at a minimizing centre would have
zero reduced cost. All their solutions would use only
minimizers at $\pi$. At this price only the fewer than $R$ labels with ties
can vary. Each projected simplex on one label has its entire
difference body in $\nu \mathcal S $ by convexity. Consequently the
difference body of the set of minimizing totals is contained
in $R\nu \mathcal S $ with $\nu=2/T_{\rm norm}$,
where $\mathcal S $ denotes the phase section $\mathcal S _0$. But
$\conv\{\pm v_j\}$ contains $2\delta \mathcal S $ by Lemma~\ref{lem:charge}.
The same difference body would contain $4\delta \mathcal S $, impossible in
positive rank for large $N$.

Test a number $\mathsf B $ between $\mathsf B _{\min}$ and $\mathsf B _0$.
Retain the choices of reduced cost at most
\[
        \theta_{j+1}(\mathsf B )
               =\big(2-(j+1)/(2J)\big)\mathsf B /\tau ,
\]
where $J$ is the least integer at least $4R$ satisfying
$2^J>d!(2N)^d$.
Their image lattice is contained in $\Gamma$ by the
threshold inclusions of Lemma~\ref{lem:resets}. Apply Lemma~\ref{le:robust} and
put the copies in $X$ at their references for the
geometric calculation.

\smallhead{Witnesses common to all tests}
Write $\gamma_c=\delta/(4096R)$. The $2r$ basic
source solutions $x_j^\pm$ at $y_s\pm 8R\gamma_c z_j$
of \CH\ Lemma 5.1 have reduced cost at most $\mathsf B /64$
and their positive options belong to the retained sets.
To see this, give a minimizing target in \eqref{eq:band}
the auxiliary allowance $2\mathsf B $. Its endpoint mean is
strictly below this price bound. The price estimate in Lemma~\ref{lem:resets} below needs
only that inequality and the source window. It gives cost at most $2\mathsf B /128$ and
individual reduced costs below $2\mathsf B /(4J\tau)$.
These same solutions extended by the root factors
have root reduced cost at most $4g_0$, where $g_0$
is the anchor slack, by Lemma~\ref{le:entry}.

Compute these witnesses once at the fixed source targets.
For nonempty $\mathcal Y$ certify their bounds with the allowance
$2\mathsf B _{\min}$. Increasing $\mathsf B $ only weakens those inequalities.
The targets and the true LP objective never depend on $\mathsf B $.
For empty $\mathcal Y$ only the entry bounds for marking are needed.
Use deterministic tie choices. Reuse the same witnesses at every trial, restricting
to the surviving labels only after determining $X$. This order
makes the comparison of adjacent allowances below valid.

Enlarge the logarithmic scales to
\begin{equation}\label{eq:newscales}
 \tau=h\ell^4,\qquad T_{\rm norm}=h\ell^6,\qquad
 \mathsf K =h\ell^8,\qquad T=h\ell^{R+22}.
\end{equation}
In particular $|X|=o(\tau)$ and $|X|\nu=o(1)$.
Restrict the solutions to $I'=I\setminus X$ and
write $z(x)=\sum_{i\in I'}u_i(x_i)$ for their auxiliary
sums. Their projected convex hull contains
$y_s-y_b+3\gamma_c \mathcal S $, since putting the removed copies
at reference changes each point by at most $|X|\nu \mathcal S $.
This rules out a rank-zero stop and shows that
$\Gamma'=\Phi\Lambda$ has full phase rank. A proper
inclusion $\Gamma'\subsetneq\Gamma$ gives the usual
restriction, transferring $X$ and using allowance $\mathsf B $.
For the moment we just record this outcome, without
committing it to the search.

\subsection{One fibre serving every passing set}

Suppose now that $\Gamma'=\Gamma$. Form one body $J_\mathsf B $
using the retained options on $I'$, including all
potential reserve copies. In the definition use the
rounded costs $r'_i$ of \eqref{eq:fib} at budget $\mathsf B $.
Denote by $x_c$ the uniform average of the $2r$
restricted source solutions, put $t_c=\Phi z(x_c)$
and define
\[
 J_\mathsf B =\{z(x)+\zeta:r'(x)\le 1/8,\ \zeta\in hC\},
 \qquad \mathcal K _{\mathsf B} =J_\mathsf B \cap\Phi^{-1}(t_c),\qquad
 D_\mathsf B =\mathcal K _{\mathsf B} -\mathcal K _{\mathsf B} .
\]
We have $t_c\in y_s-y_b+o(1)\mathcal S $.
The centre may be rational. We use the width of
this fibre on $\ker\Phi$, never its own integrality.

\begin{lemma}[Stability of the fibre]\label{le:stability}
One can mark an additional $O_{d,\sigma}(\mathsf K )$ copies so
that the following holds for every $G$ of size at most $\mathsf K $
passing the count test on the enlarged marks, including
the original source marks of Lemma~\ref{lem:resets} and $H_R$. For every
$y\in\mathcal Y$, choose a reserve $R_G$ from
Lemma~\ref{le:robust} and put
\[
 I_f=I'\setminus(G\cup R_G),\qquad
 t_f=y-y_b-\Phi(a_{R_G}).
\]
Here $a_{R_G}\in\Lambda$ is a lifted sum, whereas $t_f$ is
a phase vector. The congruence $y-y_b\in\Phi\Lambda$ implies
$t_f\in\Phi\Lambda$. As $a_{R_G}$ is an attainable sum on the
reserve, $\Phi(a_{R_G})\in |R_G|\nu \mathcal S $. Both conclusions use the
decoder even if the two spaces happen to have the same dimension.
Define $\mathcal K_f$ as above with copies $I_f$ and projection
$t_f$, keeping the same rounded coefficients and
offset box. There is a constant $\kappa>0$ depending
only on $d,\sigma$ such that
\begin{equation}\label{eq:stable}
                        \mathcal K_f-\mathcal K_f\supseteq\kappa D_\mathsf B  .
\end{equation}
The quantifier order is important: first choose the constants and
prepare the pool, reserve marks and additional stability marks. For
every passing $G$ thereafter choose one reserve from Lemma~\ref{le:robust}
(and one of its attainable central sums); the conclusion holds for
\emph{every} such reserve with the prescribed size and translate,
and for every target in $\mathcal Y$. Thus the marks are independent
of $G$, $y$ and the reserve's actual realization. They are computable with a bounded
number of short LPs and scans of the active options.
\end{lemma}

\begin{proof}
Use $\|\,\cdot\,\|_\mathcal S $ for the gauge of $\mathcal S $. We can
work with the sum of absolute phase spanner coordinates
when computing bounds. It lies between this gauge and
$2r$ times the gauge. For $D_\mathsf B $ use the same convention
in the kernel space, of dimension $k=e-r$. It has full
relative dimension since the central solution accepts
the whole offset box. If $k=0$ only the horizontal
feasibility argument below is needed. Otherwise take a
$2$-barycentric spanner $d_l$ of $D_\mathsf B $ with fixed endpoint
representations
\[
 d_l=(z(x_l^+)+\zeta_l^+)-(z(x_l^-)+\zeta_l^-),
      \qquad 1\le l\le k ,
\]
both endpoints in $\mathcal K _{\mathsf B} $. Use the bounded family $\mathcal X$
of these $2k$ distributions and the $2r$ source solutions.

\smallhead{Step 1. Control horizontal changes on a subset}
For every $x\in\mathcal X$ and $Y\subseteq I'$ with
$|Y|\le T$ we claim
\begin{equation}\label{eq:hbound}
       \Big\|\sum_{i\in Y} v_i(x_i)-\sum_{i\in Y}v_i(b_i)
                         \Big\|_\mathcal S \le C_3 .
\end{equation}
For a source solution and for the references, apply
reflection separately using the $4,4$ estimates of
Lemma~\ref{le:entry}. Each subset displacement from the
entry factors is in $12\mathcal S ^{\rm ent}$. Their difference is
in the regular span and hence in $24\mathcal S $. For a fibre endpoint,
$\Phi z(x)=t_c-\Phi\zeta$. Since
$C\subseteq C_1\conv u(A_{I'})$ and
$\Phi u(A_{I'})\subseteq\nu \mathcal S $,
$\Phi(hC)\subseteq C_1h\nu \mathcal S =o(1)\mathcal S $.
Extend $x$ by $b$ on $X$. Its total is within
$o(1)\mathcal S $ of $y_s$.

We justify a constant bound on its root reduced cost.
At $y_s$ the incoming large record is below the root
cap in the sense $M(y_s)<A_{\rm root}(y_s)$. Each
endpoint's root reduced LP cost is then at most $4g_0$,
since the opposite endpoint has nonnegative reduced
cost. The plane of price $\pi$ lies below these values.
Subtracting the root plane of price $\pi_0$, its value
at $y_s$ is between zero and $2g_0$, and
$h_{\conv\{\pm v_j\}}(\pi-\pi_0)\le4g_0$.
On $y_s+2\gamma_c \mathcal S $ the difference is consequently
between $-g_0$ and $3g_0$, by $2\delta \mathcal S \subseteq
\conv\{\pm v_j\}$ and the choice of $\gamma_c$.
All incoming members defining $\mathsf B _0$ lie in this
neighbourhood and below the root cap. Hence
$\mathsf B _0\le 3g_0$. The endpoint has root reduced cost at
most $3g_0+\mathsf B /8<4g_0$. Its extended total is in
$y_0+4\mathcal S $ in the root coordinates. The reflection argument
in Lemma~\ref{lem:resets} with parameters $4,4$, applied to
the endpoint and separately to $b$, gives
\eqref{eq:hbound} with $C_3=24$. Only the inclusion
of signed sums in $12\mathcal S $ is needed here, so this step
does not use any denominator restriction on the means.

\smallhead{Step 2. Remove horizontal motion in the auxiliary space}
Define a linear map $L_s$ by sending the half-differences
of the projected source pairs to their actual auxiliary
half-differences. The projected vectors are
$8R\gamma_c z_j+o(1)\mathcal S $. Their symmetric convex hull
contains $3\gamma_c \mathcal S $ by the phase spanner bound.
Thus they form a basis, $\Phi L_s$ is the identity,
and a vector $w$ in the phase span uses coefficients
of sum of absolute values at most
$\|w\|_\mathcal S /(3\gamma_c)$ in this basis. Put
$\Pi=1-L_s\Phi$, the projection to $\ker\Phi$.
For every $x\in\mathcal X$ and $|Y|\le T$,
\begin{equation}\label{eq:vbound}
              \Pi\sum_{i\in Y}u_i(x_i)\in C_4 D_\mathsf B 
\end{equation}
for a fixed constant $C_4$.

Indeed both $z=z(x)$ and the sum obtained by replacing
the choices in $Y$ by their zero labels belong to $J_\mathsf B $.
Their projections differ from $t_c$ by at most a fixed
multiple of $\mathcal S $ by \eqref{eq:hbound}. For either of
these points $z'$ choose a sufficiently small fixed
$\lambda>0$ and form
\[
 z(x_c) + \lambda(z'-z(x_c))
             -\lambda L_s(\Phi z'-t_c).
\]
It belongs to $\mathcal K _{\mathsf B} $. The first two terms form a mixture
with weight $(1-\lambda)/(2r)$ on each source solution.
The last term changes these weights by opposite amounts
on the paired solutions, of total absolute value
at most $\lambda\|\Phi z'-t_c\|_\mathcal S /(3\gamma_c)$.
For sufficiently small $\lambda$ all weights stay
nonnegative. The rounded costs of the source solutions
are below $1/64+1/1000<1/8$ and all the other costs
used here are at most $1/8$. Subtract the two constructed
points. The result is \eqref{eq:vbound} with $C_4=1/\lambda$.

\smallhead{Step 3. Mark copies of large influence}
For each of our finitely many solutions mark a copy
when either the phase coordinate norm of
$\Phi u_i(x_i)$ or the kernel coordinate norm of
$\Pi u_i(x_i)$ exceeds $\epsilon_0/\mathsf K $, for a fixed
small $\epsilon_0=\min\{\gamma_c/100,1/(24R)\}$.
Take the fixed lower cutoff on $N$ large enough that
$(C_R+1)h\nu$ and $|X|\nu$ are at most $\gamma_c/100$. For each coordinate
and any subset of at most $T$ labels, apply
\eqref{eq:hbound} or \eqref{eq:vbound} to its positive
and negative parts separately. The sum of absolute
coordinate values is bounded by a fixed constant: for each coordinate
split an arbitrary test set into positive and negative contributions,
apply the two bounds separately, and sum over at most $R$ coordinates.
If more than $c_0\mathsf K /\epsilon_0$ labels violate a given norm threshold,
choose $\lfloor c_0\mathsf K /\epsilon_0\rfloor+1$ of them, where $c_0$ bounds
these absolute sums. For large $N$ this subset still has size at most
$T$ and contradicts the preceding bound. A union over the fixed
family $\mathcal X$ preserves the $O(\mathsf K )$ estimate.
Since $T/\mathsf K $ tends to infinity, the number marked is
$O(\mathsf K )$, by the counting argument of Lemma~\ref{le:entry}.
These computations are short and scan the active
options only. In particular every subset $U$ of at
most $\mathsf K $ unmarked copies satisfies
\begin{equation}\label{eq:unmarked}
 \Phi z_U(x)\in\epsilon_0 \mathcal S ,\qquad
 \Pi z_U(x)\in\epsilon_0 D_\mathsf B ,\qquad
 z_U(x)=\sum_{i\in U}u_i(x_i)
 \quad(x\in\mathcal X).
\end{equation}

\smallhead{Step 4. Restore the projection after deletions}
Write the removed set within $I'$ as a disjoint union
$U\cup Z$, where $U$ consists of the unmarked exceptions
and $Z$ consists of the marked exceptions and $R_G$.
Then $|Z|\le(C_R+1)h$. Write $z_f$ for the sum on $I_f$.
The projection of each restricted source solution moves
by at most $(\epsilon_0+(C_R+1)h\nu)\mathcal S $.
The centre $t_f$ is within
$(\gamma_c+C_Rh\nu)\mathcal S $ of $y_s-y_b$.
It follows that there is a mixture $x_*$ of the
restricted source solutions at $t_f$ with every
coefficient at least $1/(8r)$. In detail, for large
$N$ and sufficiently small $\epsilon_0$ their convex
hull still contains $y_s-y_b+(5\gamma_c/2)\mathcal S $ and
their uniform average is within $(\gamma_c/4)\mathcal S $
of $y_s-y_b$. Use one quarter of this average and
three quarters of an appropriate point of the hull.
This also gives nonemptiness when $k=0$.

For an endpoint $z(x)+\zeta$ define the point
$w_x=z_f(x)+\zeta+z_Z(x)$. Its projected value
is $t_c-\Phi z_U(x)$. Before the final scaling we
allow offsets larger than $hC$. The half-differences
of the source pairs restricted only by $U$ still project
to a basis whose symmetric hull contains $2\gamma_c \mathcal S $.
Use these pairs to add a signed correction $q_x$ to
$w_x$ such that $\Phi q_x=\Phi z_U(x)$. Its coefficients
on individual solutions sum to zero and their absolute
sum is at most $\epsilon_0/(2\gamma_c)$. To make this explicit, index the source distributions by $a$.
Express $\Phi z_U(x)$ in the projected half-difference basis.
A coefficient $d$ contributes $d/2$ and $-d/2$ on the two
members of that pair. Writing the resulting coefficients as
$\rho_a$, we have
\[
 q_x=\sum_a\rho_a\big(z(x^a)-z_U(x^a)\big),\qquad
 \Pi q_x=-\sum_a\rho_a\Pi z_U(x^a).
\]
The second equality holds because each original half-difference
lies in the image of $L_s$ by its definition.
Hence $\Pi q_x\in(\epsilon_0^2/(2\gamma_c))D_\mathsf B $
by \eqref{eq:unmarked}. In representing $q_x$, use
the free coordinates of each source solution and put
its contribution on $Z$ into the offset. We have
\[
 \Phi(w_x+q_x)=t_c,\quad
 (w_x+q_x)-(z(x)+\zeta)\in
       (\epsilon_0+\epsilon_0^2/(2\gamma_c))D_\mathsf B  .
\]

\smallhead{Step 5. Get genuine differences on the surviving copies}
For the two endpoints of $d_l$ let $d'_l$ be the
difference of the corrected points. Its projection is
zero and $d'_l-d_l\in 3\epsilon_0 D_\mathsf B $ for
$\epsilon_0\le\gamma_c$. Choose $\epsilon_0$ also so
that $3\epsilon_0\le1/(4k)$ when $k>0$.
Put
\[
           \lambda_0=\min\{1/(100R),1/(8(C_R+2))\}.
\]
We claim $\lambda_0 d'_l\in \mathcal K_f-\mathcal K_f$. To see this, start with
\[
 (1-\lambda_0)x_{**}+\lambda_0 x_l^\pm|_{I_f}
\]
on the two sides, and add the source coefficients of
$\lambda_0 q_{x_l^\pm}$. Here $x_{**}$ is a mixture
of the free source solutions projecting to
$(t_f-\lambda_0 t_c)/(1-\lambda_0)$. Its distance from $t_f$ in the phase norm is at most
$2\lambda_0\gamma_c/(1-\lambda_0)<\gamma_c/10$.
The resulting target is within $6\gamma_c/5$ of $y_s-y_b$.
After reserving one quarter of the average as above, the
remaining target is within
$(6/5+1/16)(4/3)\gamma_c<5\gamma_c/2$ of that centre.
Consequently every coefficient of $x_{**}$ can be at least
$1/(8r)$. The absolute change of any coefficient is at most
$\lambda_0\epsilon_0/(2\gamma_c)\le\lambda_0/200
<(1-\lambda_0)/(8r)$. This proves nonnegativity.
All participating distributions have rounded cost
at most $1/8$ on the free labels. The offsets on
each side are in
\[
 \lambda_0\big(1+(C_R+1)(1+\epsilon_0/(2\gamma_c))\big)hC .
\]
The multiplier is below one by the displayed choice of $\lambda_0$.
In particular, the adjustment on $Z$ is counted only in the
offset. The adjusted coefficients on the free labels sum to one
because $\sum_a\rho_a=0$.
The common part cancels in the difference and the two
projections are exactly $t_f$. Finally
$\conv\{\pm d_l\}\supseteq D_\mathsf B /(2k)$. For any linear functional $a$ on the kernel, take $l$ and a sign
that maximize $a(\pm d_l)$. The support of their convex hull is at
least $h_{D_\mathsf B }(a)/(2k)$. Since $d'_l-d_l\in3\epsilon_0D_\mathsf B $ and
$D_\mathsf B $ is symmetric, the same signed value after correction is at least
$[1/(2k)-3\epsilon_0]h_{D_\mathsf B }(a)\ge h_{D_\mathsf B }(a)/(4k)$.
Separation of closed convex sets therefore gives
$\conv\{\pm d'_l\}\supseteq D_\mathsf B /(4k)$. Thus
\eqref{eq:stable} holds with $\kappa=\lambda_0/(4k)$.
\end{proof}

\subsection{The trial alternatives and their use}

The fixed-rank width procedure can be applied to $D_\mathsf B $
at a constant scale. It either gives a nonzero integral
functional $\psi$ on $\Lambda_0=\Lambda\cap\ker\Phi$
of width at most a fixed $W_*$ on $\mathcal K _{\mathsf B} $, or guarantees
an integer point in \emph{every} $\mathcal K_f$ of
Lemma~\ref{le:stability}. We give the scaling argument.
For any convex body $\mathcal K_f$ in its affine space of dimension
$k>0$, take a $2$-spanner of $\mathcal K_f-\mathcal K_f$ and write its
vectors as differences of endpoint pairs. Their $2k$
endpoints have an average $a_f$. Replacing one endpoint
by the other shows, by convexity, that
\[
                   a_f+(\mathcal K_f-\mathcal K_f)/(4k^2)\subseteq \mathcal K_f .
\]
It suffices that every translate of
$\kappa D_\mathsf B /(4k^2)$ within the kernel space meet
$\Lambda_0$. Indeed $t_f\in\Phi\Lambda$ by the
congruence, so subtract an integral point of that affine
space first. In rank zero this last fact suffices.

We describe the width computation on the scaled symmetric
body in the kernel, following~\cite[Lemma B.1]{ch}. Map a spanner to the coordinate
basis and scale by a constant so the transformed body
contains a Euclidean unit ball and is contained in a
ball of bounded radius. Reduce a basis of the transformed
lattice by LLL. If all basis norms are below $1/k$,
rounding in this basis covers every translate. Otherwise
the dual row paired with a longer vector has bounded norm
by the reduced-basis estimate proved in Lemma~\ref{lem:oursbox}.
Take the dual row to a vector of length at least $1/k$,
so its norm is at most $kc_k$.
The transformed scaled body lies in a Euclidean ball
of radius $2k^2$ by the construction in Lemma~\ref{lem:oursbox}.
Its support on this dual row is at most $2k^3c_k$.
Since the support on $D_\mathsf B $ gives the width on $\mathcal K _{\mathsf B} $,
we may take $W_*=8k^5\lceil c_k\rceil/\kappa$, or the
maximum of this quantity over $1\le k<R$ for one common
bound. This uses only
short rational data. No centre with integral projection
is needed for this computation.

\smallhead{Extending the row to all labels}
The width computation gives an integer functional on $\Lambda_0$.
Individual columns may lie outside this kernel. To extend the
functional, first observe that $\Lambda_0$ is saturated in $\Lambda$.
Indeed, for $m$ a positive integer and $v\in\Lambda$, the equation
$\Phi(mv)=0$ implies $\Phi v=0$. In lattice coordinates put the
denominator-cleared projection into Smith normal form. Permuting
the columns of the unimodular change of basis puts a basis of
$\Lambda_0$ first. Assign the computed values on those vectors
and zero on the remaining basis vectors. Transforming back gives
an integral row on $\Lambda$. All differences in the fibre lie in
$\ker\Phi$, so the width stays unchanged. These fixed-dimensional
integer basis operations use polynomial bit complexity in the
short entries. We also denote the extension by $\psi$.

\smallhead{A covering outcome rules out large actual cost}
Suppose the trial has the covering outcome and that the
tracked optimum passed the enlarged marks with $y\in\mathcal Y$.
Take its own $G$, the reserve avoiding it, and an integral
point in the corresponding $\mathcal K_f$. Minimize the rounded
cost at this point on the free labels. As in
Lemma~\ref{le:fib}, round at most $e$ fractional choices
to the references. Let $u$ be the
integral point in $\mathcal K_f$ and $z_f$ the lifted sum of the rounded
free choices. The residual $u-z_f$ is integral and lies in $2hC$,
including the continuous offset. Choose the reserve sum
$a_{R_G}+u-z_f$. Combined with the free choices it gives
\[
  \Phi(z_f+a_{R_G}+u-z_f)=\Phi(a_{R_G})+t_f=y-y_b .
\]
On the new side set $X$ to the references. On the old side
keep the old ordinary choices on $X\setminus G$. Pad $G$ by
the same references on both sides. The displayed equality proves
that both padded assignments have the same working total $y$.
The new padded reduced cost is bounded by
\begin{equation}\label{eq:win}
              \mathsf B /8+C_Rh(2\mathsf B /\tau)\le3\mathsf B /8 .
\end{equation}
Cancel the supporting price now, in the working coordinates.
Equality of original weights alone would leave open the price
on an appended row. Decode ordinary differences by reversing
the basis changes and dropping previously appended coordinates.
The original totals agree. Restoring identical exceptional and
frozen choices on the two sides preserves this equality and the
cost difference. No frozen option has to belong to the restricted
product. If $b_x\ge \mathsf B /2$, the gain is at least $\mathsf B /8>0$,
contradicting optimality. Hence $b_x<\mathsf B /2$.

\smallhead{A narrow outcome gives one lift}
Use the supporting price for $\psi$ at $t_c$ in $J_\mathsf B $.
As in Lemma~\ref{le:fib} this gives
$l=\psi-\beta\Phi$ with $l(u)-l(v)\le W_*$
for $u\in \mathcal K _{\mathsf B} $, $v\in J_\mathsf B $, and $h_C(l)\le W_*/h$.
The restriction to $I'$ generates the full label lattice,
so the rank increases by one. The standard shear and
short-relation argument apply. We lift the whole product
on $I'$ at the tested cheap threshold and transfer only
$X$ for this lift. The source cap uses $\mathsf B $.

Here are the changes to the common strip argument.
For a lifted centre or clipped endpoint the normalized
old projection is within $11\mathcal S $ of the anchor. Indeed,
Lemma~\ref{lem:liftcap} gives the root ceiling, and the
reflection calculation in Lemma~\ref{lem:charge} gives
a half-difference in $8\mathcal S $ about a centre within $3\mathcal S $.
For the references and the restricted source solutions
use the $4\mathcal S $ displacement estimate of Lemma~\ref{le:entry}
and restore the entry factors on $X$. This changes the
displacement by at most $12\mathcal S $ by reflection since
$|X|\le T$. Thus both normalized projections are within
$16\mathcal S $, and the same holds for the average. Thus
each considered sum $z$, including the seed $0$, satisfies
$\Phi z-t_c\in32\mathcal S $. Its true normalized cost is at most
two for the centres and endpoints by the source cap and
nonnegativity, and zero for the seed. For
$\vartheta=\gamma_c/32$, choose a mixture of restricted
source solutions projecting to
$t_c-\vartheta(\Phi z-t_c)$. Its rounded cost is below
$1/64+1/1000$. Mixing this point with $z$ and with $0$
as in \CH\ Lemma 5.7 is allowed since
\[
     \vartheta(2+1/1000)+1/64+1/1000<1/8 .
\]
Write $a(z)$ for the correcting mixture. Compare
$(a(z)+\vartheta z)/(1+\vartheta)$ in $\mathcal K _{\mathsf B} $ with
$(a(z)+\vartheta 0)/(1+\vartheta)$ in $J_\mathsf B $. The terms
involving $a(z)$ cancel. For the reverse comparison use $a(0)$
in both expressions, putting the expression with zero first.
Its projection is then exactly $t_c$. Hence all the required
points satisfy $|l(z)|\le (1+1/\vartheta)W_*$.
This is a fixed-width strip, which is all that the
traversal and array count for a lift require.

\smallhead{Finding an adequate allowance}
A trial is called continuing if it gives a proper
sublattice or a narrow direction. First test $\mathsf B _{\min}$
and $\mathsf B _0$. In the covering case at $\mathsf B _{\min}$, no
passing optimum can satisfy \eqref{eq:band}, so there
is no need for a new continuation. In the continuing
case at $\mathsf B _0$, take that result. Otherwise keep a
continuing left endpoint and a covering right endpoint
in a sorted list. Include both original endpoints and
every number in their interval of the form
\[
        2^j v,\qquad
        0\le j\le \lceil\log_2(10^5(p+1)(\tau+1))\rceil ,
\]
where $v$ runs over the positive reduced option costs
in the current product. Here $j$ is a list index
independent of the restriction counter. Bisect by index,
replacing the endpoint of the same outcome as the new
test. No monotonicity of the geometric outcomes is used.

We take $\tau\ge2$ in this search, as ensured by the
scales for all kernels beyond the enumeration cutoff. Hence
every cheap positive value at $\mathsf B ^+$ is strictly below $\mathsf B ^+$.
For adjacent endpoints $\mathsf B ^-<\mathsf B ^+$ of different outcomes
we have $\mathsf B ^+\le 2\mathsf B ^-$. To prove this, suppose the
reverse strict inequality holds. For every $v\le \mathsf B ^+$
the dyadic list for $v$ either ends at or below $\mathsf B ^-$
or starts at $\mathsf B ^+$. Otherwise some value would occur
strictly between the endpoints. Hence the cheap sets
are identical at the two tests. Indeed every option cheap
at the right endpoint is either free or has its final dyadic
multiple at most $\mathsf B ^-$. It is therefore cheap also at the
left endpoint. The converse follows by inclusion. Every positive cost
in these sets is at most
$\mathsf B ^-/(10^5(p+1)(\tau+1))$. All its rounded entries
are then the first positive mesh value at both tests.
Zero costs stay zero. All geometric decisions use only
these sets, the same source witnesses and the rounded
row, with deterministic tie choices. They give the
same outcome, a contradiction.

Include the marks of the covering right endpoint and
the original source marks in the count test. We may
include the extra marks from all tested values. A
passing optimum which needs a continuation satisfies
$b_x<\mathsf B ^+/2\le \mathsf B ^-$ by \eqref{eq:win}. Use the
continuing trial at $\mathsf B ^-$. In every case where we
commit a continuation the padded cost is strictly
below the chosen price cap. With $s_{\rm act}$ active options, the number of trials
is $O(\log(2+s_{\rm act})+\log(2+\ell))$, since the list
has $O(2+s_{\rm act}\ell)$ entries.
The size of the original profits has no effect on
this count.

\subsection{Tracking a fixed optimum through the scans}
The following details identify the uses of the threshold recursion
of~\cite{ch} when the correction table is absent. Fix $x^*$ after
the global perturbation and before any local subdivision. The
tracked object is always $x^*$ with a changing padding. The
algorithm stores references and targets. Only the proof needs
the assignments on the exceptional sets.

\smallhead{A strict small exit}
Let $y,c$ denote the working total and cost of the padding at exit
and let $\Delta$ be the labels moved to the frozen set between
the exit and the end of the phase. Write $z_\Delta,c_\Delta$ for
their padded contributions. For the final product $\mathcal P _*$ outside
the final frozen set the new total and cost are
$y'=y-z_\Delta$ and $c'=c-c_\Delta$. Keep the exit references
on the surviving exceptions. For each direction $v_j$ append
the same choices on $\Delta$ to both endpoint solutions. Thus
\[
 f_\mathcal P (y\pm v_j)\le f_{\mathcal P _*}(y'\pm v_j)+c_\Delta,\qquad
 c'<M_\mathcal P (y)-c_\Delta\le M_{\mathcal P _*}(y').
\]
Here $M_\mathcal P $ is the maximum of the endpoint means for product $\mathcal P $.
An infeasible endpoint on the right has value $+\infty$.
The surviving padding is integral, so its target passes the
affine lattice test. The root window and strict root cap follow
from Lemma~\ref{lem:resets} with
$|E_*|+\mathsf K \le T$. Consequently the final scan contains the positive
record at $y'$ with cap $\min\{A_{\rm root}(y'),M_{\mathcal P _*}(y')\}$.
This is the deletion argument of~\cite[Lemma 4.8]{ch}. Retain a
pointer to its cell for the ordinary child traversal. This pointer
is a seed, and need not equal $x^*$. The strict inequalities show
that the same padded witness is represented in the child.

\begin{lemma}[Caps after freezing and lifting]\label{lem:liftcap}
Let $I$ be the current unfrozen labels at a source and
$D=I\setminus X$ the labels kept for a committed lift.
Use the entry factors $x_i^0$ of this phase for normalization.
For a set $D$ of surviving labels define
\[
 r_D=\sum_{i\in D}v_i(x_i^0),\qquad
 c_D^0=\sum_{i\in D}c_i(x_i^0),\qquad
 L_D(y)=c_D^0+\pi_0(y-r_D).
\]
Here $c_i(x_i^0)$ denotes the mean cost, and $\pi_0$ is
the price supporting the entry optimum. On $D$ use the
new coordinates $(w,k)=(\Phi z,\psi z)$ relative to the
source references before the integral shear. Put
$y_D=\sum_{i\in D}v_i(b_i)+w$. The exact lift scan uses
\begin{align}
 y_D-r_D&\in 3\mathcal S ,\label{eq:liftwindow}\\
 A(w,k)&=\min\left\{L_D(y_D)+2g_0,\
              \pi y_D+\sum_{i\in D}m_i(\pi)+\mathsf B \right\}.
 \label{eq:liftceiling}
\end{align}
Apply the affine lattice test to the lifted product and
retain only positive records. The tracked lift gives such
a record. Every clipped endpoint of every retained record
has root reduced cost at most $4g_0$ and source reduced
cost at most $2\mathsf B $, both measured on $D$.
\end{lemma}
\begin{proof}
Every $x_i^0$ still present is integral and minimizes at
$\pi_0$. Hence $L_D(y)=\pi_0y+\sum_{i\in D}m_i(\pi_0)$,
where the minima here are in the entry menus, even if a
later restriction excludes an entry option. Restoring the
other entry factors adds exactly $y_0-r_D$ to the sum and
$f(y_0)-c_D^0$ to its cost. This proves the window formula
and the first ceiling. The minima at $\pi$ are over the
source menus, and $b_i$ attains them also in the lift.

After the successful reset, delete $X$ and replace any
remaining ordinary choice of reduced cost above $3\mathsf B /(2\tau)$
by $b_i$. These operations remove nonnegative terms in the
source reduced cost, which was strictly below $\mathsf B $. Fewer
than $2\tau/3$ new exceptions are needed. All other ordinary
choices survive because $\theta_{j+1}(\mathsf B )\ge 3\mathsf B /(2\tau)$.
The window and strict root ceiling persist by
Lemma~\ref{lem:resets}. The resulting padded tuple passes
the new affine lattice test and its cost is strictly below
both ceilings. Its LP value is no larger.

For an arbitrary retained record take optimal fractional
solutions at two opposite clipped endpoints. Their mean cost
is at most $A(w,k)$, and each supporting plane in
\eqref{eq:liftceiling} is affine in the old projection.
Subtract each plane separately and average. All individual
reduced costs are nonnegative. This proves the two endpoint
bounds, including records that have no integral solution.
The argument uses no knowledge of the cells that will
represent the endpoints.
\end{proof}

\smallhead{A committed lift}
Use a separate copy of the frozen set for this branch. Among
surviving labels pad every old exception and any newly excluded
ordinary choice by $b_i$. If $z$ is the sum of the resulting
departure labels, use $(\Phi z,\psi z)$ before shearing. It lies
in the affine lattice because it is an integral sum. The new
exceptions remove nonnegative source reduced costs, so the sum
stays strictly below $\mathsf B $. Lemma~\ref{lem:liftcap} maintains the root window. Enumerate the
capped records passing this window, including records that would
fail an additional correction-cost test. For a fixed old projection
the strip proved above bounds the number of integer levels by
$1+\lfloor 2(1+1/\vartheta)W_*\rfloor$.
Here is the enumeration order. First enumerate $\bar y$ in the phase array with
$\bar y-y_0\in 3\mathcal S $. For each one set
\[
  w=\bar y-y_0+r_D-\sum_{i\in D}v_i(b_i).
\]
The right hand side is the old departure sum on $D$ by
\eqref{eq:liftwindow} and the definition of the frozen offset. Conversely any
lifted target passing the affine lattice test projects to
such an array point. Indeed $w$ is a lattice sum of old
departures and $\sum_{i\in D}v_i(b_i)-r_D$ is a sum of
post-trim differences, since the nonfrozen entry factors
were integral. Thus $\bar y-y_0$ is in the phase lattice,
and the window puts it in the array. For each such $w$
enumerate the integers in
\[
  \beta w-(1+1/\vartheta)W_*\ \le k\le\
  \beta w+(1+1/\vartheta)W_*.
\]
Replace $k$ by $k-\operatorname{round}(\beta)w$ if using
sheared coordinates. Test the lifted lattice and the cap
of Lemma~\ref{lem:liftcap}. The width proof applies to
every true positive record before enumeration. To see the
order of implications, the endpoint cost estimates follow
from the cap alone. Reflection in Lemma~\ref{lem:charge}
then bounds their old projections. The correcting mixtures
give the strip, after which Lemma~\ref{lem:walkproof}
justifies the finite cell search. The old projections of
the private bodies lie in $y_0+11\mathcal S $ after normalization. Counting
each lattice point once by disjointness therefore gives the
array estimate of~\cite[Proposition 5.9]{ch} with this changed
constant. The bound counts all such records, independently of
whether we know which one represents $x^*$.

\smallhead{Traversal dependence}
The seed at the root differs from the original fractional total
on at most $d$ fractional labels. Its distance to the target in
row $j$ is at most $2dW_j$. This uses the original seed, even
though the subsequent trim uses the globally perturbed optimum.
The root box of Section~\ref{sec:interface} contains the seed and
the clipped endpoints. For an ordinary phase use the full product
at each fixed frozen set and scan every target in the window,
as in~\cite[Proposition 9.4]{ch}. Attach each accepted anchor
to its visited cell. Replaying a traversal for each source
and changing fewer than $R$ varying factors per extracted cell
charges only polylogarithmically many replays per phase.
The active-list estimate uses the surviving pivots as in
\cite[Lemma 9.5]{ch}. The transfer argument uses these geometric
window and traversal estimates for the enlarged scales. It does
not invoke the correctness of a threshold solver with an exact
correction table as a substitute for tracking the same optimum.

\begin{proof}[Proof of Theorem~\ref{th:dictionary}]
The exact local transition proof is given in Appendix~\ref{sec:localclosure}.
Theorem~\ref{th:localclosed} verifies the hypotheses of the finite-prefix
accounting lemma below and yields a terminal prediction close to the fixed
preferred optimum. Its distance is $O_{d,\sigma}(h\ell^{R+18})$. The array
sum in \eqref{eq:U} holds for all generated products, not just for that path.
Lemma~\ref{lem:listclosure} implements these geometric operations with
$\Ot_{d,\sigma}(h^4 U^2)$ comparison work and $\Ot_{d,\sigma}(U)$ gates and
single-label changes. Mark the terminal references, including the initial
ones if the root is already of rank zero. Since each phase has array size
at least one, the number of such marks is at most the array sum.
The comparison lists have length $\Ot_{d,\sigma}(h)$ and common cleared
denominators of polylogarithmic bit length. In particular no correctness
of a threshold solver that uses a correction table is invoked here.

For fixed $d$ choose a positive rational $\sigma<\min(1,\xi/(12d+10))$.
Since $N\le O(V)$, we have $h=O(V^\sigma)$ and
\[
 \Ot(h^4U^2)=\Ot(V^{2+(6d+4)\sigma}),\qquad
 \Ot(U)=\Ot(V^{1+3d\sigma}).
\]
All fixed powers of $\ell$ in the distance fit inside $O(V^\xi)$.
The walk, gate and work bounds now follow by the displayed strict
exponent inequalities. The finitely many smaller kernels use the stated
enumeration cutoff. Feasibility is not assumed to produce the walk;
it is only used in proving the existence of a good marked prediction.
\end{proof}

\subsection{Finite-prefix accounting for the tracked assignment}
\label{sec:finiteprefix}
The following lemma separates the global counting argument from the
local strict inequalities. In particular a bound on the number of
exceptions or transfers is not assumed in order to prove itself.

\begin{lemma}[Composition of the local tracking steps]\label{lem:prefix}
Fix the preferred integral optimum at the initial exact target.
Suppose that, as long as the path has at most $\mathsf K$ current
exceptions and fewer than $T$ frozen and exceptional labels, the
local geometric steps satisfy the following contracts.
\begin{enumerate}[label=(\roman*)]
\item Entry produces a padding of that same optimum in the new
product, losing at most $C T_{\rm norm}$ ordinary labels to the
exception set and freezing at most $R$ split labels. The padding
passes the strict entry cap and the affine test.
\item At a live descriptor a strict small exit remains a strict
terminal record under every subsequent union of frozen labels.
Otherwise a source is scanned. Failure consumes more than $h/4$
previously unfrozen exceptions and retains the old descriptor with
a valid padding. Success gives an exit, a strict full-rank lattice
restriction, or a committed lift. In a restriction or lift at most
$C\tau$ further ordinary labels become exceptional. The local cap,
window and congruence guarantees are preserved by the same padding,
after all the transfers, not just those of the selected source.
\item There are at most $J=O(\ell)$ strict full-rank restrictions
between phase transitions. A committed lift increases the rank before
trimming, and at most $C$ lifts occur on a path. Ordinary transitions
contract the array by a fixed factor $\rho<1$; a lift increases the
array by at most $\ell^C$ times a constant. The initial array is of
size polynomial in $N$, and every array has at least one point.
\item In each pass there are at most $C\ell^R$ sources,
at most $C\ell$ tested trials per source, and at most
$C\mathsf K$ labels marked or transferred per trial, including
the union of original source marks and the extra stability marks.
The algorithm uses the pass limit
$2+J+\lceil4\mathsf K/h\rceil$. At rank zero all nonfrozen,
nonexceptional choices of the fixed optimum are the minimizing
references. The strict positive records of exits are assigned to
one of the ordinary child anchors by the entry rule.
\end{enumerate}
Here $C$ denotes fixed constants depending only on the geometry,
and the bounds include the last batch of a finite prefix. With the
scales of \eqref{eq:newscales}, for sufficiently large $N$ no cutoff
interrupts the tracked path. A terminal prediction differs from the
same optimum in at most $O_{d,\sigma}(h\ell^{R+18})$ labels.
The total number of newly exceptional labels on the path is
$O_{d,\sigma}(h\ell^7)$ and the total transfer count is
$O_{d,\sigma}(h\ell^{R+18})$.
\end{lemma}
\begin{proof}
First bound the number of phases in any finite prefix. If it has
$a$ ordinary transitions and $b\le C$ lifts, the last array has
size at most $N^{C'}\rho^a(C'\ell^{C'})^b$. Since its size is
at least one, taking logarithms yields $a=O(\ell)$.
This bound uses the array and rank properties, not the size of the
exception set. The same calculation includes the last child of
any prefix where the local contracts have held.

In each visited phase charge its entry losses once. Charge a batch
of new ordinary exceptions to a successful restriction or to a lift;
there are at most $J+1$ such batches per phase. Deletions do not
create new exceptions, and an exceptional label remains exceptional
until it is frozen. Thus the total number of labels newly made
exceptional, even counted with multiplicity to obtain an upper
bound, is at most
\[
 C''\ell\bigl(T_{\rm norm}+(J+1)\tau\bigr)
       =O(h\ell^7).
\]
A pass with failed tracking consumes more than $h/4$ of these
labels, never to be consumed again. Before any exit or lift the
number of such passes is therefore strictly less than
$4\mathsf K/h$ for sufficiently large $N$. The successes before
exit or lift are bounded by $J$. A live descriptor could not still
remain after the imposed pass limit: otherwise all previous passes
would be failures or restrictions on that descriptor, contradicting
these two counts. Once an exit is obtained, subsequent passes in
that phase preserve its strict terminal record by (ii); no further
tracking of a live descriptor is needed there.

The pass limit also bounds all work in a phase after a tracked
exit. Its order is $O(\ell^8)$ independently of the tracking.
The number of transferred labels along the whole path, counting
repeated marks and every tested trial rather than just the selected
one, is therefore bounded above by
\[
 O(\ell)\,O(\ell^8)\,O(\ell^R)\,O(\ell)\,O(\mathsf K)
       +O(R\ell)=O(h\ell^{R+18}).
\]
This counts the fractional entry labels as well. In particular this
count plus the exception count is $o(T)$, since $T=h\ell^{R+22}$.
The exception count itself is $o(\mathsf K)$, since
$\mathsf K=h\ell^8$.

For formality, stop at the first event that would exceed either
cutoff or interrupt a live descriptor. The earlier states satisfy
the size hypotheses of the contracts. Include the last local batch
in the preceding upper bounds. The two little-$o$ inequalities
exclude exceeding either cutoff and the pass calculation excludes
the interruption. Hence there is no such first event. This argument
also covers a transfer consisting of marks from several discarded
trials: those labels have already been counted in the product of
all sources and trials above.

At a strict exit, (ii) and (iv) give a tracked ordinary child;
at a lift, (ii) gives a tracked lifted child. The phase bound
forces a terminal phase because a nonterminal phase would supply
another child with the stated properties. In rank zero, (iv) gives
agreement on all labels except the frozen and exceptional ones.
The two counts bound the distance as claimed. At no point has the
identity of the preferred optimum changed. The proof makes no
assumption that a computed record admits an integral solution:
it follows the one represented by the padding of the optimum.
\end{proof}

\section{Balancing differences while separating errors}
\label{sec:split}

We need many small parts. A fixed set of at most $\mathsf p $ errors
has to lie in distinct parts for at least one of the partitions
we try. In every partition the predicted weights of a part
must occupy a short interval on each axis. We also want to
recognize when two whole predictions are close by comparing
them on only one part. Separating the errors without this last
guarantee would leave the later grouping argument unjustified.

\subsection{Two elementary tools}

Let $\mathsf L $ be the walk bound, raised to at least $\max(2,V)$.
Include the initial baseline and every intermediate edit in
this bound, even if it is not a marked prediction.
Let $N_0$ be the number of labels in the kernel.
Throughout the pricing argument put
$\ell_0=10+\lceil\log_2(2+\mathsf L +N_0+q+V)\rceil$, where $q$
is the number of parts specified below. In this section
logarithmic factors in combinatorial counts involve these
quantities only. All of them are bounded by fixed powers of
$2V$. Only numerical bit costs use the full input length.

\begin{lemma}[Sparse rows]\label{le:sparse}
For a matrix with $r$ rows of Euclidean norm at most one,
one can sign the columns with discrepancy
$O(\log(2r))$ in every row. The bit cost is nearly linear
in the dimensions and the number of listed incidences,
when the entries are short rationals.
\end{lemma}
\begin{proof}
Give each row two weights initially one. For the next
column with row entry $x$ and proposed sign $\sigma$,
multiply its two weights by
\[
           \frac{1\pm \sigma x/2+x^2/4}{1+x^2/4}.
\]
The two signs average to a multiplier of one. Round the
proposed weights upward to a common dyadic mesh of width at
most $1/(4+4s_0)$ for $s_0$ incidences. Use the sign giving
the smaller rounded total. Only incident rows need inspection.
At all stages the total is at most $2r+1$, by summing
the rounding errors. Since $1+y+y^2\ge e^y$ for
$|y|\le1/2$ and $1+y^2\le e^{y^2}$, a final weight of
a row dominates
$\exp(\pm\sum_j\sigma_j x_j/2-\sum_j x_j^2/4)$.
Take logarithms. All comparisons before rounding use short
numbers, and the sums after rounding are on a common grid.
One can apply the lemma to rows of arbitrary norms by dividing
each nonzero row by a power of two between its norm and twice
its norm. For the latter operation we use rows on a common
short grid, so their squared lengths are easy to calculate.
\end{proof}

\begin{lemma}[Lists for pairs of predictions]\label{le:rect}
For $\mathsf k $ selected positions in the walk, one can construct
lists of labels with $\Ot(\mathsf L ^2)$ incidences in $\Ot(\mathsf L ^2)$
time such that the disagreement set of each pair of positions
is the disjoint union of $O(\log^2(2\mathsf L ))$ of these lists.
\end{lemma}
\begin{proof}
Use a complete binary interval tree on the selected positions,
in their order. A label with $f>0$ edits has at most $1+f$
constant runs in that sequence. For each ordered pair of
runs with different choices split each run into its maximal
tree intervals. There are at most two at each depth.
Insert the label in the list for every ordered pair of
intervals of the two decompositions. For a queried pair
only the pairs of ancestors of its positions can contribute.
A differing label occurs once there and an agreeing label
does not occur. Constant labels can be omitted. The sum of
$(1+f)^2$ over positive frequencies is at most $4\mathsf L ^2$.
The construction follows by replaying the walk and sorting
the incidences by their interval pairs.
\end{proof}

\subsection{How to distribute all disagreements}

For any binary tree of $g$ parts, obtained by halving
each node in a complete tree of depth $\log_2 g$, we can
assign the labels so that at every split and for every
prediction pair with $t$ disagreements in the node, the
two child counts differ by at most
\begin{equation}\label{eq:spliterr}
                         C\ell_0^2\sqrt t .
\end{equation}
Here and below $g$ is a power of two of size polynomial
in $\mathsf L +N_0+q$. At a depth, intersect the lists of
Lemma~\ref{le:rect} with the current nodes. Use one
indicator row for each nonempty intersection. Apply
Lemma~\ref{le:sparse}, scaling by row norm as above.
For a pair, sum over its disjoint lists and use
Cauchy--Schwarz. This gives \eqref{eq:spliterr}, with
$\Ot(\mathsf L ^2+N_0)$ total work. Rows can also be restricted
to any given subset of labels.

It follows that in a part at depth $l$ the number of
disagreements of an initial set of size $t$ is at most
\begin{equation}\label{eq:disupper}
                   \big(2^{-l/2}\sqrt t+C'\ell_0^2\big)^2
\end{equation}
and at least
$\max\{0,2^{-l/2}\sqrt t-C'\ell_0^2\}^2$.
Indeed a child of a node with count $z$ has count
$z/2+e$ with $|e|\le C\ell_0^2\sqrt z/2$. For $z>0$
divide the absolute difference of the squares by at least
$\sqrt{z/2}$ to bound the difference of the square roots.
For $z=0$ the difference is zero. Sum the geometric series.

\subsection{Discrepancy on a walk and on a short list}

The preceding row argument alone can give an error
of order $\sqrt \mathsf L $ in weight. The next tool reduces this
to order $\mathsf L ^{1/4}$. It also supplies the linear algebra
for a second signing algorithm, used when the list is short.

\begin{lemma}[Signing with a column norm bound]\label{lem:sign}
Let $A$ have $n\le \mathsf L $ columns of Euclidean norm at most one and $m$
rows. Suppose its entries have a common denominator of $O(\log(2V))$ bits,
$\mathsf L \le V^{O(1)}$ and $\log(2m)=O(\log(2V))$. One can find
$\chi\in\{-1,1\}^n$ satisfying
\[
     \norm{A\chi}_\infty=O(\log(2m\mathsf L ))
\]
in $\Ot(\mathsf L ^3+m \mathsf L ^2)$ bit operations. The conclusion also holds if the
hypothesis on column norms is replaced by the same bound on row norms.
\end{lemma}
\begin{proof}
We use the weighted potential method for vector balancing as in
\cite{lrr}. We include the precision estimates since the cost of
computing the signs matters for the final exponent. Increase $\mathsf L $ by an absolute constant if necessary. Use
a dyadic mesh $\delta=2^{-\ceil{200\log_2 \mathsf L }}$. Start with
$x=0\in[-1,1]^n$ and two weights $w_j^+=w_j^-=1$ on every row $A_j$.
Write $\Phi=\sum_j(w_j^++w_j^-)$.

\emph{One epoch.}
Coordinates fixed at $1$ or $-1$ are no longer active. If fewer than 16
coordinates are active, round them arbitrarily and finish. Otherwise let
$n_0$ be the active count at the beginning of the epoch. Work in those
$n_0$ coordinates. Freeze every row whose squared norm on them exceeds
8. Under the column norm assumption there are at most $n_0/8$ such
rows by summing the squares. Under the alternative row norm assumption
there are none. Keep the same rows frozen until the active count falls
below $n_0/2$.

\emph{The direction needed.}
At a step with $l\ge n_0/2$ active coordinates we will find a dyadic
vector $v$ supported on those coordinates with
\begin{align}
  1/5\le\norm v_2^2\le 2,\quad &|x\cdot v|\le \mathsf L ^{-10},
  \qquad |A_jv|\le \mathsf L ^{-10}\text{ on frozen rows},\label{eq:dir}\\
  &\sum_j(w_j^++w_j^-)(A_jv)^2\le 100\Phi/l.\label{eq:quadratic}
\end{align}
Choose its sign so that $\sum_j(w_j^+-w_j^-)A_jv\le0$.
Take the longest step $x+\alpha v$ in the cube with $0\le\alpha\le1/10$.
Round each active coordinate to the nearest point of the mesh, preserving
both endpoints. Call the result $x'$.

\emph{Progress and discrepancy.}
Every step with $\alpha<1/10$ fixes an additional coordinate.
By \eqref{eq:dir}, the squared norm increases by at least
$\alpha^2/5-O(\mathsf L ^{-10})$. During the epoch, squared norm can increase
by at most $n_0$. For precision, consider any finite prefix with $a$ full steps
and $b$ shorter steps. The latter fix distinct coordinates, so
$b\le n_0$. Its total increase is at least
$a/500-O((a+b)\mathsf L^{-10})$ and at most $n_0$.
Increasing the absolute cutoff for $\mathsf L$ gives $a=O(n_0)$
for every prefix, not merely for a completed epoch. Thus the
epoch terminates after $O(n_0)$ steps. Put $s_j=A_j(x'-x)$ and update
\[
    w_j^\pm\ \gets\ \delta\ceil{w_j^\pm(1\pm s_j+s_j^2)/\delta}.
\]
Here $|s_j-\alpha A_jv|\le \mathsf L \delta$ because each matrix entry has
magnitude at most one. On unfrozen rows Cauchy--Schwarz gives
$|A_jv|\le\sqrt8\sqrt2=4$. Thus $|s_j|\le1/2$ for all rows.
For $|z|\le1/2$, $1+z+z^2\ge\exp(z)$, so each weight dominates
$\exp(\pm A_j x')$. In particular $\Phi\ge2m$.
The sign choice and \eqref{eq:quadratic} now give
$\Phi'\le\Phi(1+O(1/l))$, since the total upward rounding error is
at most $2m\delta$. Each epoch multiplies $\Phi$ by at most
a constant, and there are $O(\log(2\mathsf L ))$ epochs. Taking logarithms proves
the discrepancy bound. The final rounding adds at most 32 per row.
All weights have $O(\log(2m\mathsf L ))$ bits including the fractional part.

\emph{Finding a direction.}
Make a matrix $F$ of the frozen rows, the unit rows of the coordinates
fixed during the epoch and the current row $x^\top$, all restricted to
the initial $n_0$ coordinates. Only the last row is temporary.
Set $\gamma=\mathsf L ^{32}$ and consider
\[
     \mathsf H =I+\gamma F^\top F,\qquad \mathsf p _0=\mathsf H ^{-1}.
\]
The eigenvalues of $\mathsf p _0$ are in $(0,1]$. It acts as the identity on the
kernel of $F$, of dimension at least $l-n_0/8-1\ge l/2$.
The singular values of $F\mathsf p _0$ are of the form
$t/(1+\gamma t^2)\le1/(2\sqrt\gamma)$. In particular each fixed row
of $\mathsf p _0$ has norm at most $\mathsf L ^{-16}$.
Summing the squared column norms of $\mathsf p _0$ gives at least $l/2$.
Even after excluding the fixed indices, at least $l/4$ active columns
have squared norm at least $1/4$. Otherwise the sum on active indices
would be at most $l/4+3l/16$.
Also $\norm{A_j\mathsf p _0}_2^2\le 8$ for every row, by contraction for the
unfrozen rows and the singular value bound for frozen ones. Thus among
these columns one has weighted square sum at most $32\Phi/l$.

Use approximations to $\mathsf p _0$ and $A\mathsf p _0$ with entrywise errors at most
$\mathsf L ^{-30}$. Select the smallest weighted square sum computed from the
second array among active indices with squared column norm at least
$0.23$ in the first array. Use the corresponding column of the first
array, zeroing its fixed coordinates. No candidate of squared norm at
least $1/4$ in the exact array was excluded. Zeroing and approximation
alter any row product and the scalar product with $x$ by at most
$O(\mathsf L ^{-15})$. Thus \eqref{eq:dir} holds. The error in the weighted
square sum is $O(\mathsf L ^{-15}\Phi)$, which proves \eqref{eq:quadratic}
with room to spare. Recompute $Av$ exactly for the choice of sign.

\emph{Maintaining the two arrays with short numbers.}
Start every epoch with the identity and the restriction of $A$ to its
$n_0$ columns. Insert the frozen rows once, then permanently insert
each newly fixed unit row. For scoring insert the current $x^\top$ on
a temporary copy. There are $O(n_0)$ insertions per epoch. The temporary insertion
changes only a scratch copy of both arrays, which is discarded after
scoring; its errors do not enter the next permanent insertion. If $Q$ is
the current symmetric approximation to the inverse and the new row is
$f^\top$, compute
\[
   u=Qf,\qquad J=\frac{uu^\top}{\gamma^{-1}+f^\top u},\qquad
   Q_{\rm new}=\operatorname{round}_\delta(Q-J).
\]
Round symmetrically. In the second array subtract
$(Au)u^\top/(\gamma^{-1}+f^\top u)$, computing $Au$ directly from
$A$ and $u$, then round to the same mesh.

Here are explicit stability bounds. All exact precision matrices $\mathsf H $
have eigenvalues between 1 and $\mathsf L ^{36}$, since there are at most
$2\mathsf L +1$ rows with entries of magnitude at most one. Write
$Q^{-1}=\mathsf H +E$ with $\norm E_2\le1/2$ initially true with $E=0$.
Before rounding, the rank-one inverse formula gives exactly
$(\mathsf H +\gamma f f^\top+E)^{-1}$. Its smallest eigenvalue is at least
$1/(2\mathsf L ^{36})$. The rounding error has norm at most $\mathsf L \delta$.
By $X^{-1}-Y^{-1}=X^{-1}(Y-X)Y^{-1}$ the extra inverse error is at
most $8\mathsf L ^{73}\delta$ and positive definiteness is preserved.
After $O(\mathsf L )$ insertions $\norm E_2=O(\mathsf L ^{74}\delta)$, proving the
induction and giving the same order of error in $Q$ itself. In the
second array the error relative to $AQ$ grows by at most $(\mathsf L +1)\delta$
per insertion, since the rank-one correction is computed afresh.
Both errors are below $\mathsf L ^{-30}$.

An insertion or step on $b$ coordinates uses $O(b^2+mb)$
arithmetic operations; $\mathsf L$ is a precision parameter,
not a required matrix dimension. In particular with $b\le\mathsf L$
this is $O(\mathsf L ^2+m\mathsf L )$. Sums
are taken on common grids. The denominator in the rank-one correction
is shared by its entries and is at least $\gamma^{-1}$. Its numerator
and denominator have $O(\log(2V))$ bits after the indicated common
denominators are cleared. The same holds for the scores, cube step and
weight update before rounding. Thus word lengths stay logarithmic.
The sum of the $n_0$ over epochs is $O(\mathsf L )$, which gives the bit bound.
\end{proof}

\subsection{A partition balancing the entire walk}

Write $\mathsf L $ for an upper bound on the number of single-copy
edits and marked visits, increased to at least $V$. By
Theorem~\ref{th:dictionary} we can take $\mathsf L =\Ot(V^{1+\xi})$,
where $\xi>0$ can be arbitrarily small. Let $\mathsf p =O(V^\xi)$
bound the number of changes to the unknown good prediction.
Keep only predictions within $\mathsf p W_j$ of the target in each
row. Let $b^0$ be the first retained prediction. At a restart first apply
the same filter for its new radius and choose $b^0$ again.
If none exists on the first run, there is no feasible solution.
On subsequent runs applied to sublists we can skip an
empty sublist. Use integer bounds throughout, with $\mathsf p \ge1$.

\begin{lemma}[One split]\label{le:split}
For any subset of labels there is a signing of the labels
in that subset such that for every time on the walk and
every row $j$ the signed sum of changes from $b^0$ is
$\Ot_d(W_j\mathsf L ^{1/4})$ in absolute value. The computation
uses $\Ot_d(\mathsf L ^2+V^2)$ short operations.
\end{lemma}
\begin{proof}
A label of frequency $f_i$ changes $f_i$ times in the walk,
where $\sum_i f_i\le \mathsf L $. Ignore constant labels. Use
the row differences from $b^0$ divided by $W_j$, so
each entry has absolute value at most one. For the at most
$\sqrt \mathsf L $ labels of frequency greater than $\sqrt \mathsf L $,
use all times and all rows and apply the row version
of Lemma~\ref{lem:sign}, scaling by $\lceil \mathsf L ^{1/4}\rceil$.
The work is $\Ot_d(\mathsf L ^2)$.

Group the other labels into dyadic buckets $t\le f_i<2t$.
For one bucket split its at most $\mathsf L /t$ labels into chunks
of at most $\lceil\sqrt \mathsf L \rceil$ labels. There are
$O(\sqrt \mathsf L /t)$ chunks in the bucket. For each constant time
interval of a label, store its vector at the canonical nodes
of a binary tree on the walk times. The values for one time
are read by summing along a path. Thus each column of the
matrix indexed by tree nodes and rows has $\Ot_d(t)$
nonzero entries and norm $\Ot_d(\sqrt t)$. A chunk has
$\Ot_d(t\sqrt \mathsf L )$ nonzero rows. Divide by an integer
upper bound on the column norms and use the column version
of Lemma~\ref{lem:sign}. Summing down the time paths gives
discrepancy $\Ot_d(\sqrt t)$ for each chunk at each time.
Apply the signing lemma with its dimension bound set to
$\max(100,\ceil{\sqrt{\mathsf L}})$, not the length of the walk.
The time per chunk is $\Ot_d(t\mathsf L ^{3/2})$, giving
$\Ot_d(\mathsf L ^2)$ per bucket.

Finally form one column for each chunk, with the signed
sums at each time in each row. Replay its signed contributions:
one initial sum and at most one update per edit of a member
of that chunk suffice. Writing the time series for all chunks
uses $\Ot_d(\mathsf L^{3/2})$ operations. This is a matrix with
$O_d(\mathsf L )$ rows and $\Ot(\sqrt \mathsf L )$ columns. The squared
row norms are at most
$\Ot_d(\sum_t(\sqrt \mathsf L /t)t)=\Ot_d(\sqrt \mathsf L )$.
The row version of the lemma therefore gives signs to
flip the chunks with discrepancy $\Ot_d(\mathsf L ^{1/4})$ and
work $\Ot_d(\mathsf L ^2)$. The denominators are short since
$d$ is fixed and one integer divisor per matrix suffices.
Combine the two frequency ranges. The constant labels can
use any signs.
\end{proof}

\begin{lemma}[Few rows]\label{le:fewrows}
Let $m\ge1$ and let $A$ have $m$ rows and $n_1$
columns, entries of absolute value at most one with
a short common denominator. In
$\Ot((n_1+m)m^2)$ bit operations one can obtain signs
with
\[
                        \|A\chi\|_\infty
                             =O(\sqrt m\log(2m)).
\]
Here the dimensions are polynomially bounded in the
input parameters. It is also possible to start with a partial vector
in $[-1,1]$ on the dyadic mesh specified in the proof,
measuring the change in each row from its starting value.
\end{lemma}
\begin{proof}
We first make all but at most $8m$ entries integral
signs while approximately preserving all row sums.
Process batches of $8m$ new coordinates, starting
from zero, and retain the unfixed coordinates from
the preceding batch. Within a batch there are at most
$16m$ coordinates. For the last incomplete batch
the same bounds apply.

Here are precision and running-time details. Put
$\mathsf L '=\max(100,n_1+16m+1)$ and use the mesh of
Lemma~\ref{lem:sign} with $\mathsf L '$ in place of $\mathsf L $.
While $l>8m$ coordinates in the batch are unfixed,
freeze all $m$ rows, the fixed unit rows and the
current point as a temporary row. Use exactly the
matrix $\mathsf p _0$ of that lemma on the batch columns.
The common nullspace has dimension at least
$l-m-1\ge l/2$. Consequently an active column of
$\mathsf p _0$ has squared norm at least $1/4$, by the same
trace and fixed-row estimates. Choose such a column
using the approximate threshold $0.23$ and set its
fixed coordinates to zero. No weighted score is
required. The first bounds of \eqref{eq:dir} hold
for the point and every frozen row. Take the positive
step of length at most $1/10$ with the same boundary
and mesh rule. The squared-norm calculation in
Lemma~\ref{lem:sign} gives $O(m)$ steps before the
unfixed count is at most $8m$. It applies also with
nonzero initial entries because the total possible
increase is at most $16m$. The cumulative error in a
row over all batches is $O((n_1+m)(\mathsf L ')^{-10})$.
When the coordinates retained from a batch are used
again, start a new matrix on the new list with the
actual current mesh point. This does not change any
row sum.

Rebuilding by rank-one insertions takes $\Ot(m^3)$
per batch by the precision proof of
Lemma~\ref{lem:sign}. There are $O(1+n_1/m)$
batches. Round the remaining at most $8m$ entries
deterministically. For an entry $x$ write $y=(x+1)/2$.
Process the dyadic grid of the $y$'s from its finest level
to the integer grid. At mesh $2^{-i}$ change just the odd
multiples by $\pm2^{-i}$. Either sign stays in $[0,1]$.
Choose all signs by Lemma~\ref{le:sparse} on the affected
columns, whose row norms are at most $\sqrt{8m}$.
In the original $x$ coordinates this costs
$O(2^{1-i}\sqrt m\log(2m))$ per row. Summing over
$i\ge1$ proves the bound. The same proof starts at any
specified point on the grid, using its values when the
corresponding batch enters.
\end{proof}

\subsection{The simultaneous construction}

Take $q$ to be the smallest power of two greater than
$2+\binom{\mathsf p }{2}\lceil\log_2(2N_0+2)\rceil$.
The bound $q=\Ot(\mathsf p ^2)$ will be sufficient. A binary
partition tree has $q$ leaves, some possibly empty.

\begin{theorem}[Partitions with three guarantees]\label{th:parts}
For a list of $\mathsf k \ge1$ retained positions of a walk of at most $\mathsf L $
edits, suppose every retained prediction has total in the box of
radii $\mathsf p  W_j$ about the prescribed target. Let $q$ be the power of two
chosen above. There is a deterministic family of $q$ binary partition
trees on the labels with the following properties.
\begin{enumerate}
\item Every set of at most $\mathsf p $ labels is in distinct
leaves of at least one tree.
\item In every tree, any two retained predictions
differing at most twice in one leaf have total Hamming
distance at most $\mathsf H =\Ot(q)$, where Hamming distance
counts unequal choices.
\item For every node $I$ at depth $l$ in every tree,
every retained prediction $b$ and every row $j$,
\begin{equation}\label{eq:drift}
 |w_{I,j}(b)-w_{I,j}(b^0)|
          \le W_j(2^{1-l}\mathsf p +D).
\end{equation}
Here $w_{I,j}$ sums the row on the labels of $I$.
One can use $D=\Ot_d((q\mathsf L )^{1/4})$ or
$D=\Ot_d(q\sqrt \mathsf k )$.
\end{enumerate}
The first version uses $\Ot_d(q^2(\mathsf L ^2+N_0))$ bit
operations. The second uses
$\Ot_d(q^2(\mathsf L ^2+N_0)+(\mathsf L +q^2\mathsf k )(q^2\mathsf k )^2+q^2)$.
\end{theorem}

\begin{proof}
\smallhead{Step 1. A family with adjustable bits}
Work over $\F_q$ in a binary polynomial basis.
One can find an irreducible polynomial by trying all
monic polynomials of the required degree and all possible
monic divisors of positive degree at most half that degree.
The work is $\Ot(q^2)$. Give each label $i$ a distinct
nonconstant polynomial $\mathsf p _i$ whose coefficients of
degrees one and higher are the bits of its positive
identifier and whose constant term is zero. In the tree
for $a\in\F_q$, give $i$ the leaf
\[
                        \mathsf p _i(a)+z_i .
\]
The offsets $z_i\in\F_q$ are still arbitrary but must
be shared across all $a$. Regardless of their values,
a pair of labels agrees at no more than
$\lceil\log_2(2N_0+2)\rceil$ seeds, since its difference
polynomial remains nonconstant. Counting pairs proves
the first assertion. Choose the offset bits in order
from the root to the leaves. Once a depth has been
reached, membership in every current node is fixed.

\smallhead{Step 2. Prepare small groups}
At each depth put the varying labels in $g$ groups
by the construction of \eqref{eq:disupper}, with $g$
the next power of two above a sufficiently large
multiple of $\ell_0^8$. Use it simultaneously for all
seeds by first intersecting the rectangle lists with
each current node for each seed. This multiplies the
incidences by at most $q$. At each depth of the auxiliary group
partition, key every incidence by its seed, current node,
interval pair and current group-prefix. Sorting by these keys
constructs the nonempty intersection rows, with each incidence
used once per seed at that depth, not once per group. There is one common group
number per label. For every current node of every seed,
a set of $t$ disagreements of two predictions in that
node therefore contributes at most
\[
                 \left(\sqrt{t/g}+C'\ell_0^2\right)^2
\]
labels to any group. This is at most $4t/g$ once
$t\ge t_0=C''g\ell_0^4$. Labels constant on the walk
can take zero offsets since they contribute neither
weight differences nor disagreements.

\smallhead{Step 3. Balance the weights within each group}
Within one group choose provisional signs for the
next common offset bit. At seed $a$ the actual sign
of a label is this sign times the known sign of the
next bit of $\mathsf p _i(a)$, since addition is bitwise exclusive-or.
For each seed and each of its nodes ask for balance
of all the row differences from $b^0$, restricted to
the group and node and multiplied by these known signs.
Divide row $j$ by $W_j$.

To apply Lemma~\ref{le:split} to this collection, concatenate
the masked walks. For each seed each label participates in
just one of its current nodes. Start each masked walk at
zero, set the initial entries, replay just its edits and
return to zero. At most $\mathsf L $ labels vary. Thus the concatenation
has $O(q\mathsf L )$ single-label edits and $O(q\mathsf L +q^2)$ records
if empty walks are included. Drop empty walks and repeated
unchanged times. The remaining length is $O(q\mathsf L )$.
Every normalized contribution has magnitude at most one.
The signing proof uses just this bound, the common
denominators and the edit count, so it applies to the
masked walks. The achieved bound is $\Ot_d((q\mathsf L )^{1/4})$.

For the other version use Lemma~\ref{le:fewrows}. There are
at most $dq^2\mathsf k $ rows and at most $\mathsf L $ columns.
The resulting bound is $\Ot_d(q\sqrt \mathsf k )$. This also
accounts for the work of writing the dense array.
In either case we are free to reverse all signs of
each group independently. The discrepancy for weights
in any node increases by at most the factor $g$,
which is logarithmic to a fixed power.

\smallhead{Step 4. Choose the group signs}
For every seed, node and pair of predictions let $d_c$
be the sum of the signed incidences of their disagreements
in group $c$, using the known seed signs and the provisional
offset signs. Compute these sums by accumulating the lists
of Lemma~\ref{le:rect} and querying their ancestor pairs.
Store the signed incidences under keys consisting of seed,
node, group and ordered interval pair; combine equal keys
by summation. The total number of incidences at a depth
is $\Ot(q\mathsf L^2)$. A specified node and group can
then be queried by at most $O(\log^2(2\mathsf L))$ ancestor
pairs. The queried rows can be written explicitly, allowing
zero sums, at a cost of $\Ot(q^2\mathsf k^2)$ including all
$g$ groups, because $g$ is polylogarithmic. Even scanning all nodes of all seeds
for each pair costs only $\Ot(q^2(\mathsf L ^2+N_0))$ per depth.

When $t\ge t_0$, the group sizes on these disagreements
sum to $t$ and each is at most $4t/g$. Hence
$\sum_c d_c^2\le4t^2/g$. Apply Lemma~\ref{le:sparse}
with the group reversals as columns to all these rows.
The absolute difference of the two new disagreement
counts is at most
\[
             O(\ell_0)t/\sqrt g\le t/(4\log_2(2q)).
\]
This choice of the final common offset bit is valid
simultaneously for all seeds. Smaller counts require
no restriction. If a pair starts with more than
$2qt_0$ disagreements, every node at depth $l$ has
more than $t_0$ by induction. Indeed the count there
is at least
\[
   \frac{t}{2^l}
      \left(1-\frac{1}{4\log_2(2q)}\right)^l
        \ge \frac{3t}{4\cdot 2^l}
\]
where $t$ now denotes the initial count. Thus
$\mathsf H =\lceil2qt_0\rceil$ suffices for the second assertion.

\smallhead{Step 5. Bound the total deviation}
At the root all retained predictions are within
$\mathsf p W_j$ of the target on row $j$ by the explicit premise. In using
the theorem, discard predictions outside this observable box
before the first pricing run and each restart. No good prediction
is discarded: a prediction differing from a feasible optimum in
at most $\mathsf p $ labels changes any row by at most $\mathsf p W_j$. Test all marked
positions by maintaining the total along the original walk in
$O_d(\mathsf L +N_0)$ short operations. Their differences
from $b^0$ are therefore at most $2\mathsf p W_j$ in absolute
value. Each child difference is half its parent
difference plus or minus half the signed discrepancy
of the parent. Sum the geometric series to obtain
\eqref{eq:drift}. The number of groups and depths
costs only logarithmic factors. Summing the stated
charges proves the time bounds.
\end{proof}

\subsection{Grouping the predictions deterministically}

After making the leaf tables we shall need a second
partition of the labels. Here it is important to avoid
a small set of labels while distinguishing all far
pairs of predictions.

\begin{lemma}[A family of samples]\label{le:sample}
For any integer $J\ge1$ there are $r=\Ot(J+1)$
samples, computed in $\Ot(\mathsf L ^2+N_0+r)$ time, such that
every set of at most $J$ labels is missed by some
sample, and for \emph{each} sample, predictions agreeing
on it differ at most $D_1=\Ot(r)$ times overall.
We assume $J$ polynomially bounded in $2V$.
\end{lemma}
\begin{proof}
Take $r$ the smallest power of two greater than $J$.
Use the binary partition giving \eqref{eq:disupper} and
its lower bound, with $r$ parts. At each depth a listed
incidence belongs to exactly one current part and hence
is processed once at that depth. Empty parts need no row.
Thus the work grows logarithmically in $r$ apart from writing
the $r$ parts, not by a multiplicative factor of $r$. Give constant labels
any part. Every set in the statement misses one of
the parts. A pair with $t$ disagreements agreeing on
one part satisfies
$\sqrt{t/r}\le C'\ell_0^2$, proving the result.
\end{proof}

These are disjoint samples. One need only try $r$ of
them even though the number of possible exceptional
sets may be much larger.

\section{Pricing predictions on the same partition}
\label{sec:local}

Fix the cost objective throughout pricing and break its ties by
lexicographic order in the original order of labels. Write $x^*$
for the preferred optimum at the specified exact weight. In the
geometric application use the common integral cost perturbation
in the prediction proof: Equation~\eqref{eq:win} excludes a
solution by strict improvement and the transfers preserve the
actual choices. For an externally supplied walk, the costs may
instead be arbitrary real numbers; no perturbation is needed.
All comparisons of entries use this one fixed objective and tie
order.

An important observation is that each restriction of $x^*$
is preferred among all assignments of the same weight on
that set of labels. A competing assignment could be
substituted at equal weight. Either it improves the total
cost or it wins the lexicographic comparison even when
the other labels are interleaved.

\subsection{Building the tables}

Keep the original walk and mark the current sublist of $\mathsf k $
positions. Assume for the proof that a retained prediction
$b^*$ differs from $x^*$ on at most $\mathsf p $ labels. We call such
a prediction good. Take a tree from Theorem~\ref{th:parts}
that separates these labels. All trees are tried in the
algorithm. For each node $I$ use one entry per integral
weight in the box of radii $(3\mathsf p +D)W_j$ about $w_I(b^0)$.
By \eqref{eq:drift} the restriction of $x^*$ lies in
that box. There are at most
\[
                        \mathsf s =O_d(V(1+\mathsf p +D)^d)
\]
integer positions. An entry holds an actual assignment,
its cost and a pointer to a retained prediction.

At a leaf try each retained prediction restricted to
the leaf with no change or one change there. Keep the
preferred assignment at each weight, with a pointer to
one of its originating predictions. At an internal node
we consider certain pairs of child entries. Every pair
is legal as the two sets of labels are disjoint. Add
weights and costs, test the parent box and keep just
the preferred assignment per weight, with the pointer
of the left child. Fix all ties of representations
deterministically, for example by first occurrence.
The prediction pointed to by any entry differs from its
assignment on at most one label of the leftmost leaf
of that node.

\smallhead{Implementation of the leaves}
Sweep the original walk from the baselines. On each
leaf group all changes of the current choices by their
weight displacement. Keep the switches within each
displacement in order of their cost differences, with
ties broken by the resulting assignment. This tie
comparison examines at most two labels. The order of
two switches outside an edited label does not change.
An edit affects at most $O_d(V)$ switches and makes
one change to the cost total of one leaf. At every
marked position it suffices to read the best switch
in each of $O_d(V)$ buckets per leaf. A better
alternative at the same displacement could replace a
worse one at the same leaf weight. Add the no-change
proposal separately. Initialization, edits and proposals
use $\Ot_d(qV^2+\mathsf L V+q\mathsf k V)$ short operations and comparisons.
A new list at a later stage requires only a replay of
the original walk.

Represent a leaf assignment by a persistent binary tree
on the label indices, with blanks off the leaf. At every
level, give identical pairs of child identifiers the
same identifier using an ordered dictionary. This costs
only logarithmic work per edit up to logarithms for the
dictionary. To compare trees descend to the first
difference by following unequal children, left first.
A union is a list of at most $q$ such trees. Store the
list for a winning entry; for each proposed pair inspect the
concatenation of its two child lists, without copying any
assignment. Tree identifiers are determined by the complete
ordered pair and level, not by probabilistic hash values. For a cost
tie compare corresponding trees and use the smallest
reported original label index. Initializing even the
blank portions takes $\Ot_d(qV^2)$ time. Attaining
pointers allow the final assignment to be read off.

A leaf total starts at zero relative to baseline: for an
externally supplied walk subtract the initial cost of each
label from all its options, an additive constant on every
complete selection. Keep the resulting difference as two
original atoms if necessary. It
needs a constant number of addition gates per edit.
Store a leaf proposal by its current total and one
difference. A union uses at most $q$ such descriptions,
so no new gate is needed for it. Clearing denominators
and expanding a comparison into original atoms gives
a polynomial bound on the sum of absolute coefficients
up to a factor of short binary length. This also follows
directly by counting labels, perturbation multipliers
and the at most $q$ leaf totals. A comparison and
the associated tie test therefore cost $\Ot(q)$ in the
comparison model. We use only $\Ot(\mathsf L )$ gates per tree. A proposed switch
needs no new cost gate: it is described by the stored total
and two option atoms. Its assignment tree changes just one
leaf, requiring only logarithmically many canonical nodes.
At a restart replay the same original walk, visiting the
retained positions in their original order. Deduplicate
positions deterministically; the number of visited edits
never increases with the size of the restart tree.

\section{Restarting with fewer predictions in one dimension}
\label{sec:reduce}

A direct merge using all pairs of table weights would pay
twice for the discrepancy. We bound the number of partners
of each entry by grouping predictions as in Section~\ref{sec:input}.

\begin{theorem}[Deterministic one-row pricing of a supplied walk]\label{th:one}
Fix $\eta>0$. There is $\xi>0$ depending only on $\eta$
with the following property. Let each label have distinct integral
weight options of range at most $W\ge2$ and let there be at most
$O(W^2)$ options altogether. Supply a walk of at most
$W^{1+2\xi}$ single-label edits and marked positions, and an
integer error radius $1\le\mathsf p_0\le W^{2\xi}$. For a given
integral target, if a marked prediction is within Hamming distance
$\mathsf p_0$ of the preferred optimal selection at that target,
the algorithm returns that selection. Every returned target
selection is feasible, even without the proximity premise.
The algorithm uses $\Ot_\eta(W^{2+\eta})$ comparison work,
$\Ot_\eta(W^{1+\eta})$ gates and lists of length at most
$\Ot_\eta(W^\eta)$ per comparison. In the exact-real operation
model stated in the introduction, this pricing bound holds
also for arbitrary real costs: only additions, subtractions
and comparisons of them are needed. No partition family or
sample oracle is part of the input.
\end{theorem}
\subsection{The search in one run}

Build the leaf tables of Section~\ref{sec:local} on
the current list. Use the first version of
Theorem~\ref{th:parts} in the first run, the second
version in every subsequent run. In each tree use
Lemma~\ref{le:sample} with $J=q\mathsf H $. For each of its
$r$ samples partition predictions by their choices on
the sample. Compute the group of each prediction by
another persistent tree, with blanks at all unsampled
indices. Its root identifier gives the group after
each edit. This takes $\Ot(W^2+\mathsf L )$ per sample.

\begin{lemma}[One successful pair of choices]\label{le:success}
For a good prediction $b^*$ there is a tree and a
sample in which all $q$ leaf restrictions of $x^*$
win and their pointers belong to the group of $b^*$.
Every member of that group differs from $x^*$ on at
most $\mathsf p +D_1$ labels, where $D_1=\Ot(q\mathsf H )$.
\end{lemma}
\begin{proof}
Choose the separating tree for $b^*$. The $q$ leaf
restrictions are generated and win their comparisons.
Their fixed pointers each differ at most twice from
$b^*$ on their originating leaf. In total each differs
from $b^*$ on at most $\mathsf H $ labels. The union of the
disagreement sets therefore has size at most $q\mathsf H $.
One sample misses this entire union. The diameter
bound in Lemma~\ref{le:sample} and the triangle
inequality give the assertion. This proof uses only
the winning pointers chosen before the grouping.
\end{proof}

For a positive integer threshold $M$, process each
tree and sample as follows. Keep one preferred entry
per weight across all groups. At every nonroot node,
including the leaves, finish the comparisons at equal weights
before counting the surviving entries in each group. Whenever the count exceeds $M$, save
one prediction of that group on a new list and
remove the group from the table. Include a group at
most once in this list. At a merge try only pairs of
entries in the same group. A surviving union inherits
the pointer of the left member. At the root look for
the required weight. In addition, restart once with
the whole new list of this tree and sample and with
\[
                     \mathsf p _{\rm new}=\mathsf p +D_1=\Ot(\mathsf p ^4).
\]
Here $q=\Ot(\mathsf p ^2)$, $\mathsf H =\Ot(q)$ and $r=\Ot(q\mathsf H )$.
Empty lists require no restart. Every new list
consists of positions of the original walk.

\begin{lemma}[Number of pairs and number of representatives]
\label{le:heavy}
For the tree and sample from Lemma~\ref{le:success},
the root gives $x^*$ or the new list contains a good
prediction at radius $\mathsf p _{\rm new}$. In every tree
and sample the list has at most $2q\mathsf s /M$ members,
and all merges together inspect at most $q\mathsf s M$ pairs.
\end{lemma}
\begin{proof}
If the group of $b^*$ is recorded, its representative
is good by Lemma~\ref{le:success}. Otherwise none of the
correct leaf restrictions is removed. If the correct
children survive, both their pointers are in the group,
so their union is considered. It lies in the box,
wins at its weight and has a pointer in the same group.
This proves the assertion by induction, with one tie detail.
The preferred assignment at a weight is unique after applying the
fixed lexicographic order. An identical parent assignment, even if
encountered twice in enumeration, has uniquely determined left and
right weights and restrictions, because the two label sets are fixed.
There is a single retained entry per child weight. Its pointer and
group were already fixed before the merge. Therefore a duplicate
representation of the correct parent cannot silently change its group.

Every recorded group occupied more than $M$ distinct
weights where it was first recorded. There are fewer
than $2q$ nodes and at most $\mathsf s $ weights per node.
For every left entry there are at most $M$ right
partners in its group. Build the right lists indexed by group
by sorting their retained entries once; then iterate exactly
these lists, so rejected pairs from other groups are not
examined. The representatives are collected from pointers
of entries in the deleted group; a dictionary enforces at
most one per group in the new list. Only the $q-1$ internal nodes merge
pairs. Thus $(q-1)\mathsf s M\le q\mathsf s M$ suffices, whereas the count
of saved groups includes leaves as well.
\end{proof}

\begin{example}
Suppose for illustration that $\mathsf s =W^{5/4}$, and choose
$M$ near $W^{3/4+t}$ for a fixed small $t>0$. The pair
bound per merge is then of order $W^{2+t}$. Apart from
the small factor $2q$, the new list has at most
$W^{1/2-t}$ members. Its square root is
$W^{1/4-t/2}$. The second balancing procedure uses
this square root, so the new exponent in the
discrepancy drops by $t/2$.
\end{example}

\smallhead{Choosing bounds without knowing the optimum}
Use the supplied radius $\mathsf p_0$ for the first run
(or the integer $T$ of \eqref{eq:newscales} in the geometric application). Record the actual walk length and list size.
In each run the radius and $q$ are therefore known before
partitioning. The discrepancy bound used to allocate boxes
can be measured by replaying the walk, keeping the maximum
of the absolute normalized differences at retained positions
over all nodes and rows. Taking its ceiling instead of $D$
adds at most $2\mathsf p +1$ to the bound in \eqref{eq:drift}.
For $\mathsf H $ one can take the largest overall disagreement count
among pairs disagreeing at most twice on a leaf, including
zero as a candidate. Compute this per tree from the rectangle
lists of Lemma~\ref{le:rect}, intersected with leaves.
Use $\max(1,q\mathsf H )$ as the sample parameter. After grouping,
take the maximum distance within any sample group as $D_1$.
Pairwise counts follow from the same rectangle lists.
These choices use $\Ot(q^2(\mathsf L ^2+N_0))$ work for all trees
before sampling and $\Ot(\mathsf L ^2+N_0)$ per tree and sample
afterwards. They never use the unknown errors or the
identity of the good prediction.

\subsection{All branches together}

\begin{proof}[Proof of Theorem~\ref{th:one}]
Choose a positive rational $t<\min(1/80,\eta/80)$.
Each threshold $\ceil{W^{a/b}}$ with fixed positive integers
$a,b$ is computed exactly by integer binary search using the
test $z^b\ge W^a$. Its bit length and the search cost are
polylogarithmic; no real-cost operation is involved.
Use $a_0=1/4$, $a_{i+1}=a_i-t/2$ while $a_i>t$,
and use $M_i=\lceil W^{1-a_i+t}\rceil$ in run $i$.
As soon as $a_i\le t$ try the full products of the
two child tables without samples or further restarts.
It suffices in this last run to try every separating
tree. The substitution argument then gives $x^*$ on
the successful branch. Compare the returned target entries
over \emph{all} trees, samples and recursive calls, retaining
the preferred complete tuple. A first feasible root alone
need not be optimal. Two final witnesses represented on
different trees can be compared on the label order by
materializing both tuples in $O(W^2)$ time per final
comparison, already covered by the per-sample leaf bound.
Their costs use the stored leaf descriptions. Every complete
candidate is a genuine assignment. If the proximity premise holds for every feasible instance,
then absence of a root at the target certifies infeasibility
by the same induction. For an arbitrary externally supplied
walk without that premise, absence of an entry certifies
only failure of this walk to produce one.

Put $J_*=\lceil1/t\rceil+2$, an upper bound on the
number of runs on a path. Choose
$\xi<t/(10^5\cdot100^{J_*})$ in the supplied-walk hypothesis
and set $e_i=100^{i+1}\xi$. We verify, for sufficiently
large $W$, the following bounds in each run, with $\mathsf k _i$
the number of predictions there.
\[
 \begin{gathered}
 \mathsf p _i,\ q_i,\ \mathsf H _i,\ r_i \le W^{e_i},\qquad
 \mathsf s _i\le W^{1+a_i+e_i},\\
 \mathsf k _{i+1}\le W^{2a_i-t+3e_i}
                         \quad(a_i>t).
 \end{gathered}
\]
The walk has $\mathsf L \le W^{1+2\xi}$ edits and positions and
$\mathsf p _0\le W^{2\xi}$. With the first partition bound this
gives the initial inequalities. At every run the last
inequality follows from $2q_i \mathsf s _i/M_i$. Its exponent
is less than $1/2$. In the next run
\[
 D_{i+1}=\Ot\!\left(q_{i+1}\sqrt{\mathsf k _{i+1}}\right)
   \le \Ot\!\left(q_{i+1} W^{a_{i+1}+3e_i/2}\right).
\]
More precisely $\mathsf p _{i+1}\le W^{3e_i}$ by $\mathsf p _i+D_1$
and $D_1=\Ot(r_i)$. Thus $q_{i+1}\le W^{7e_i}$,
$\mathsf H _{i+1}\le W^{8e_i}$ and $r_{i+1}\le W^{16e_i}$.
This proves the induction with room to absorb the
logarithms. The logarithms in these counts involve
only the kernel parameters. For bounded $W$ solve
the bounded kernel directly.

A run at depth $i$ creates at most $q_i r_i\le W^{2e_i}$
branches. Consequently at every depth the number of
runs is at most $W^{2\sum_{j<i}e_j}\le W^{e_i}$.
This bound is essential for enumerating samples
deterministically. For one run the partition costs
$\Ot(W^{2+7e_i})$, since $\mathsf k _i\le\sqrt W$ after the
first run. For each tree and sample use
$\Ot(q_i^2 \mathsf s _i M_i)$ work for the pairs and their
comparison lists, or $\Ot(q_i^2 \mathsf s _i^2)$ at the last
run. The leaves require at most
$\Ot(q_i^2(\mathsf L ^2+W^2))$ per tree and sample.
For completeness, write $e=e_i$ at a fixed depth. The first
partition bound is at most $\Ot(W^{2+2e+4\xi})$. In a later run
$\mathsf k_i\le W^{1/2}$, so the additional work in its second
partition bound is at most
\[
 \Ot\bigl((W^{1+2\xi}+W^{1/2+2e})W^{1+4e}\bigr)
       =\Ot(W^{2+7e}).
\]
The equality of upper-bound orders here uses $2\xi\le e$ and
$2e<1/2$. For a nonfinal tree/sample pair the merge work is
$\Ot(W^{2+t+3e})$ by substituting the bounds on $q_i,\mathsf s_i,M_i$.
In a final run $a_i\le t$, so it is instead at most
$\Ot(W^{2+2t+4e})$. The leaf term is $\Ot(W^{2+2e+4\xi})$.
There are at most $W^e$ runs at this depth, each with at most
$W^{2e}$ tree/sample pairs. Multiplying these charges and then summing
over the constant number of depths bounds even the branches that never
produce a feasible root. Including all runs, trees, samples and the rounding
of thresholds, the total is bounded by
$\Ot_\eta(W^{2+2t+15\max_i e_i})$. There are $\Ot(\mathsf L )$ addition gates per tree and sample. Counting
all tree/sample pairs at depth $i$, not only a successful pair, gives
at most $W^{3e_i}$ pairs. Therefore the gate count sums to
$\Ot(\mathsf L \sum_{i<J_*}W^{3e_i})=\Ot(W^{1+2\xi+3\max_i e_i})$.
The largest comparison list has length $\Ot(\max_i q_i)$.
The number of depths is a constant depending on $\eta$.
For the stated choices of $\xi$ and $t$, $2t+15\max_i e_i<\eta$ and also
$2\xi+3\max_i e_i<\eta$. For $\eta\ge1$ apply the result with a
smaller positive exponent. These inequalities give all three bounds. The partition,
sample, table and pointer constructions above supply the
required executions. Since cost comparisons in pricing use
only sums and differences of actual atoms and saved totals,
the same work bound applies directly to real costs. No
realization of the geometric comparison transcript is needed
for the supplied-walk theorem.
\end{proof}

\section{Combining the construction and the operation bounds}\label{sec:assemble}
\begin{proof}[Proof of Proposition~\ref{prop:uniform}]
The preprocessing of Section~\ref{sec:linear} gives the starting kernel,
its LP support and the required displacement counts. Apply Theorem~\ref{th:dictionary}
for $d=1$ at the small exponent specified by Theorem~\ref{th:one}.
The fixed preferred optimum of the perturbed kernel is exactly the one
tracked by Theorem~\ref{th:localclosed}, with no change of objective or
priority order between predictions and pricing. Apply Theorem~\ref{th:one}
to the resulting walk; its proximity premise holds for every feasible
kernel. Thus any returned target solution is feasible and the preferred
optimum is among the returned candidates when one exists. If no target
entry is found the kernel is infeasible. The initial geometric cap is
strict and the affine test cannot reject a feasible starting kernel.
The list and height charges, including all geometric branches and all
restart branches, are those of Lemma~\ref{lem:listclosure} and
Theorem~\ref{th:one}. No convolution oracle or cost-dependent numerical
precision is used. This proof concerns integer costs and is uniform in
their magnitudes; the exact real execution is obtained separately in
Section~\ref{sec:linear}.
\end{proof}

\smallhead{Order of the parameter choices}
To apply this proposition to a prescribed $\eps>0$, fix
rational $0<\eta<\min(1,\eps/2)$ and take
\[
 t=\eta/160,\quad J_*=\lceil1/t\rceil+2,\quad
 \xi=\frac{t}{2\cdot 10^5\cdot 100^{J_*}},\quad
 \sigma=\xi/40 .
\]
For $d=1$, $10\sigma<\xi$ and $3\sigma<\xi$. The first
bounds the excess exponent of prediction work, and the
second bounds the excess in the walk length. At every
pricing depth $i<J_*$ the value $100^{i+1}\xi$ is at
most $t/(2\cdot10^5)$, so $2t+15\max_i e_i<\eta$.
The remaining logarithms in $W$ are absorbed by the
difference $\eps-\eta$. In particular no exponent
allowance depends on $n$, on the costs or on a minimum
nonzero profit gap.

\smallhead{Scope of the proof}
The proposed construction uses Steinitz rearrangement, LLL,
exact rational separation and elementary linear programming.
Section~\ref{sec:linear} constructs the initial LP solution
directly. The class-dependent estimates in the following
appendix are separate from this proof.

\section{Using the smaller range}\label{sec:exchange}

We give the reduction in detail because minimizing weight
at a fixed profit threshold and optimizing profit at a
fixed weight capacity have different objectives.

\begin{proof}[Proof of the other bounds of Theorem~\ref{th:real}]
We first reduce the instance using profit changes.
Test feasibility by the lightest choices. Translate profit
minima to zero. Counting-sort by the resulting profits
in $[0,P]$ and distribute to classes. For repeated profits
keep a lightest choice. In order of decreasing profit retain
only strict improvements of weight. In the reverse order
the surviving weights and profits strictly increase.

If the most profitable choices fit, return them. Otherwise
use the upper hulls and threshold slope as before, now
with the actual real lengths as weights in the median
selection. Starting at the lightest surviving choices, take
all edges of greater slope and then scan the threshold
edges, taking each one that fits. Let $g$ be the resulting
selection, $c$ the capacity and $\mu>0$ the threshold slope.
If the lightest selection already fills the capacity, return
it before selecting a slope. If $w(g)=c$, return $g$,
since the supporting inequality below certifies optimality.
This includes the case in which all threshold edges were taken.
One may also stop at the first threshold edge that does not
fit. Both rules choose a supported endpoint in every class,
since a class has at most one edge of this slope.
If capacity remains and the most profitable choices do not fit,
the total length at or above the threshold reaches
the requested length, so we skipped at least one threshold
edge. Its length $l$ exceeded the residual capacity when
examined and therefore exceeds the final residual capacity.
Consequently
\[
  0\le c-w(g)<l,\qquad
  \mu l\le P,\qquad
  p(x)-p(g)\le\mu(w(x)-w(g))
\]
for every selection $x$. Indeed $g$ maximizes $p-\mu w$
in each class and the skipped edge goes between two items
of one class. No comparison requires division by a real
length. Two slopes can be compared by multiplying their
lengths by integral profit differences.

Choose an optimum $x$ changing as few classes of $g$
as possible. Its total profit gain is an integer in
$[0,P-1]$. A subset of changes with zero total gain
has nonnegative weight change by the last displayed
inequality applied to just that subset. Undoing it
would preserve feasibility and profit, contrary to
minimality. The prefix-sum argument from Section~\ref{sec:linear},
with $P$ replacing $W$, shows at most $2P$ changes.
The bound $2P$ suffices here. For each nonzero profit
change retain the $2P+1$ smallest weight changes,
or all if fewer exist. Each class occurs at most once
at a given change. A retained change on an unchanged
class can replace any discarded one used by the
optimum. This preserves profit and cannot increase
weight. The reference items and retained alternatives
therefore preserve an optimum. Fix classes without
a retained alternative, reduce the capacity accordingly,
and denote it by $c'$. Including the references, the
remaining number of items is $O(P\min\{m,2P\})$.
The work to this point is $O(n+P)$.

For each remaining class let $b_i$ be its maximum
profit and let $B=\sum_i b_i=O(P^3)$. For an integer
$t\in[0,B]$ give option $a$ the new data
\[
        w'_{ia}=b_i-p_{ia},\qquad p'_{ia}=-w_{ia},
        \qquad c_{\rm new}=B-t .
\]
Then
\[
 \sum_i w'_{i,a_i}\le B-t
         \quad\Longleftrightarrow\quad
 \sum_i p_{i,a_i}\ge t .
\]
The optimum of the new problem, if feasible, is minus
the lightest original selection meeting this threshold.
Test whether its value is at least $-c'$. This gives
the required monotone predicate. The new weights are
integers with range at most $P$. The new profits can
be arbitrary reals. Binary search costs $O(\log(2+P))$
calls on the reduced input only. Apply the first bound
of Theorem~\ref{th:real} with $\eps/2$ and recover the
selection at the largest passing threshold. The total is
\[
 O_\eps\big(n+P+(P^2+P^{2+\eps/2})\log(2+P)\big)
                   =O_\eps(n+P^{2+\eps}).
\]
When both ranges are integral choose the smaller one.
\end{proof}

\section{Exact weights and one convolution entry}\label{sec:conv}
Jansen and Pirotton~\cite[Corollary 3]{jp} obtain
$O_\eps(n+W^{3+\eps})$ for one prescribed entry from the
elementary one-capacity algorithm. We give the reduction in
full to show where the improved exponent enters and how to
recover the indices. Computing one optimum over a list of
targets also returns a single witness.

\begin{corollary}[Exact weight]\label{co:exact}
With integer
weights and real profits we can require total weight exactly
$t$ in $O_\eps(n+W^{2+\eps})$ deterministic operations.
\end{corollary}
\begin{proof}
Translate each class by its smallest weight and adjust $t$.
Reject if the adjusted target lies outside the range of possible
totals. Write $a$ for a translated weight and set
\[
 M=1+\sum_i\left(\max_j p_{ij}-\min_j p_{ij}\right).
\]
Use capacity $t$ and profit $Ma+p_{ij}$ for each option of
weight $a$. The original profits of any two selections differ
by at most $M-1$. A gain of at least one unit of weight therefore
increases the new profit by at least one. Among selections of
equal weight the original order is preserved. Solve the capacity
problem and check the returned weight. If it is below $t$, equality
is impossible. The operations forming $Ma$ multiply a real by
a machine integer. Translation, the scans and recovery cost $O(n)$.
\end{proof}

\begin{theorem}[A prescribed entry with witnesses]\label{th:single}
For each of $z\ge1$
sequences let $A_i\subseteq\Z$ list its finite indices. Write
$n=\sum_i|A_i|$ and suppose $\max A_i-\min A_i\le W$ for
each nonempty list. Given a prescribed integer $t$, one can compute
\[
 F(t)=\min\left\{\sum_{i=1}^{z} f_i(a_i):
                 a_i\in A_i,\ \sum_i a_i=t\right\}
\]
and an attaining index tuple whenever finite, deterministically
in $O_\eps(1+n+W^{2+\eps})$ operations. The minimum over an
empty set is $+\infty$. The analogous max-plus statement holds.
\end{theorem}
\begin{proof}
Stop at the first empty list. All preceding lists are nonempty,
so this costs $O(1+n)$ even for an input with many empty lists.
For each finite index $a$ in list $i$, create one item with
weight $a$ and profit $-f_i(a)$. An exact-weight selection of
weight $t$ is precisely a tuple in the displayed minimum. Its
profit is the negative of that tuple's value. Apply
Corollary~\ref{co:exact}, keeping the original indices. For
max-plus use $f_i(a)$ as the profit. As in the operation model,
indices, targets and their sums occupy a constant number of words.
\end{proof}

\begin{corollary}[Choosing a target]\label{co:window}
Given a nonempty finite set $D$ of targets of diameter at most
$W$ and arbitrary real penalties $g(t)$ for $t\in D$, we can
return $\min_{t\in D}(F(t)+g(t))$, an optimizing target and a
witness when finite in $O_\eps(n+|D|+W^{2+\eps})$ operations.
\end{corollary}
\begin{proof}
Append the list with value $g(t)$ at index $-t$ and compute
entry zero by Theorem~\ref{th:single}. The last index forces
all preceding indices to sum to $t$. The new list has range
at most $W$. Its chosen index recovers the target.
\end{proof}

\begin{example}
Let $f_1(0)=4$, $f_1(2)=1$, $f_2(1)=2$ and $f_2(3)=6$.
All other entries are infinite. At $t=3$ the two possibilities
have costs $4+6=10$ and $1+2=3$. The witness is $(2,1)$.
For $D=\{1,3\}$ and penalties $g(1)=0$, $g(3)=5$, the best
penalized value is $\min\{6,3+5\}=6$, attained at $1$.
One such optimization returns a single target. The all-entry
problem would require reporting each value separately.
\end{example}

\section{Verification status and proof dependencies}\label{sec:audit}
The earlier geometric interfaces were (a) tracking and containment of
one fixed preferred optimum while constructing predictions and (b) the
uniform local comparison-work and traversal bound. The present revision
replaces them with the following mathematical arguments.
\begin{enumerate}
\item Lemma~\ref{lem:affineoffset} treats the affine translations even
with fractional entry factors, a reduced rank and a lifted strip.
Lemma~\ref{lem:passclosure} establishes the strict local tracking
invariant across every outcome of a pass. It uses the lattice index
in the fixed phase lattice, the unchanged incoming padding, and the
entire union of marks. Lemma~\ref{lem:prefix} then supplies the global
cutoffs; it is not used to assume that the local transitions work.
\item Lemma~\ref{lem:allwindows} establishes the clipped endpoint
containment and seed for every generated positive record, including
those without an integral witness. It applies the strip estimates
before cell traversal and does not infer positivity from a lattice
test. Theorem~\ref{th:localclosed} gives the geometric tracking and
all-branch array counts.
\item Lemma~\ref{lem:outsidegate} removes a potential hidden active-cost
sum and fixes the version of every frozen-label subtraction. In
particular its transfer count is on \emph{all} paths, not just the
tracked one. Lemma~\ref{lem:listclosure} supplies the local comparison
and data-structure construction charges, using the rollback schedule.
\item Theorem~\ref{th:one} supplies the independent deterministic
pricing algorithm for the resulting walk. The integer realization and
short-list simulation of Section~\ref{sec:linear} are invoked last.
No price geometry requires an oracle for real profits.
\end{enumerate}
The explicit geometric hypotheses have thus been replaced by proofs
in this revision. This is a manuscript-level derivation, not an
assertion that an independent reviewer or a proof assistant has
certified all statements of the paper. In particular the mathematical
proofs of the auxiliary short-sum, width, reserve and pricing lemmas
remain part of the proof chain, and the complete formalization of
these algorithms is not supplied.

\smallhead{Formalization status}
The existing Lean development contains 52 checked declarations for
algebraic, comparison, reflection, tagging, and recursive charging
components, including the pricing recurrence under explicit local
conditions. A separate Lean check accompanying this revision proves
11 further local algebraic theorems (affine offset, lattice sum, shear,
strict cap, strict exit, endpoint bounds, trial commitment, outside
cost and restoration identities, and positivity, with a sum lemma).
Lean 4.37.1 accepts this check without admissions. In addition, a
small exact-rational regression test verifies 1461 positive-record
reflection cases, 1796 strict-exit cases and 831 price-change cases
on one-dimensional products. These are checks of local identities,
not of the full multidimensional lift or algorithm. Neither Lean
development constructs the full geometric objects or partition family.
The new manuscript proofs should be independently reviewed and
formalized before describing the full result as machine-verified.

\section{What remains open}
The immediate verification task is an independent audit and complete
formalization of the proof chain in Section~\ref{sec:audit}, including
the short LP, reserve and deterministic partition routines. No full
end-to-end implementation and test on arbitrary menus is claimed here.
Beyond verification, can the arbitrarily small fixed power of $W$
spent by the restart analysis be reduced to a polylogarithmic factor?
Can a single run return witnesses for every finite entry in a window
of the convolution rather than one optimum over that window?

\appendix
\clearpage
\section{Supporting geometric and implementation arguments}\label{sec:complete}

This section verifies the parts of the geometric recursion
that must remain valid without a cost table. We follow the
packing and cell methods of~\cite[Sections 3--6 and 9]{ch}.
It is useful to distinguish three sets of choices. The true
optimizer stays fixed. Its padding is a witness in the proof.
A pivot assignment is computed by the algorithm and may be
unrelated to that witness except at an output of rank zero.

\subsection{Short sums without a progression theorem}\label{sec:smallbox}

We give direct proofs of the additive statements used above.
They replace the long-sumset and dense-box inputs in the
coordinate and reserve arguments of~\cite[Appendix B]{ch}.
The basic idea is to keep a bounded number of rational
coordinates first. Their common denominator might be large.
We use this denominator only in a counting argument.

\begin{lemma}[A rational model at a smaller scale]\label{lem:model}
Let $0\in A=-A$ be a set in an integer lattice with
$|hA|\le h^b$, for a fixed $b$ and sufficiently large $h$.
There are vectors $\lambda(a)\in\mathbb Q^k$, with
$k=O_b(1)$, satisfying the following properties. They include
the coordinate unit vectors, are odd in $a$, and decode
linearly to $a$. Put $\mathsf B =\lambda(A)$ and $L=\operatorname{lat}\mathsf B $.
For every fixed $c>0$ and $t\ge\sqrt h$,
\[
 (ct\conv \mathsf B )\cap L\ \subseteq\ \lceil C_{b,c}t\rceil \mathsf B ,
 \qquad |2tA|\le C_b |tA| \quad(t\text{ integral}).
\]
Here and below we use integer summand counts. Every
rational-valued function on $A$ vanishing at zero and
respecting all equalities of
sums of at most $2h$ terms on either side is linear in
$\lambda(a)$.
\end{lemma}
\begin{proof}
Put $s=\lfloor h^{1/10}\rfloor$. Choose a maximal list
$a_1,\ldots,a_k$ with no nontrivial integer relation whose
coefficients have absolute values at most $s$. For any fixed
$k_0>10b$ a sublist of size $k_0$ would give $(s+1)^{k_0}$
distinct sums in $hA$, since $k_0s\le h$ for large $h$.
Thus $k<k_0$. For $a$ outside the list, maximality gives
\[
  m a=\sum_{i=1}^k n_i a_i,\qquad
  1\le m\le s,\quad |n_i|\le s.
\]
Use $\lambda(a)=(n_i/m)_i$ and use the standard basis on
the list. Choose negatives consistently and set $\lambda(0)=0$.
Every relation here is an equality with at most $(k+1)s$
terms per side. This proves the assertion about functions.
The decoding sends the $i$th unit vector to $a_i$. For
$A=\{0\}$ the zero-dimensional assertion is immediate.

First consider a point of $L$ of $\ell_1$ norm at most
$C s$, where $C$ is fixed. The quotient $L/\Z^k$ has order
at most $(s!)^k$, since $s!$ clears every denominator.
Select at most $k\log_2(s!)$ generators from $\mathsf B $ by adding
one outside the current subgroup whenever necessary. Each
strict enlargement at least doubles the order. The order
of each individual generator modulo $\Z^k$ is at most $s$.
We can therefore represent the required coset with
$O_b(s^2\log(2s))$ terms of $\mathsf B $. Subtraction leaves an
integer vector of norm $O_{b,C}(s^3\log(2s))$. The signed
unit vectors represent it. Thus the original point needs
$o(\sqrt h)$ terms, uniformly for fixed $C$.

Any point of $ct\conv \mathsf B $ is a nonnegative combination
of at most $k+1$ points of $\mathsf B $ of total coefficient $ct$
by Carath\'eodory's theorem. Round down these coefficients.
For a lattice point the remainder lies in $L$ and has
norm at most $(k+1)ks$, proving the first inclusion.

For doubling take $k$ columns $d_i$ of $\mathsf B $ maximizing the
absolute determinant. Every column has coordinates of magnitude
at most one in this basis by replacement of a column. A point
of $2t\mathsf B $ has coordinates $z_i$ bounded by $2t$. Subtract
\[
               \sum_i m_0\lfloor z_i/m_0\rfloor d_i,
       \qquad m_0=\lfloor t/(2k)\rfloor .
\]
There are only $O_b(1)$ possible translations. The remaining
coordinates lie in $[0,m_0)$. Their integer parts use at
most $t/2$ terms and their fractional parts give a point
of $L$ of norm at most $k^2s$, requiring fewer than $t/2$
terms. This covers $2t\mathsf B $ by a bounded number of translates
of $t\mathsf B $. Applying the decoder proves doubling for $A$.
The same proof works after any linear map on $\mathsf B $.
\end{proof}

\begin{lemma}[Short integral coordinates]\label{lem:oursbox}
Under the preceding hypotheses there are integral labels
$u(a)$ generating $\Z^e$ with $e=O_b(1)$ and an integer box
$C=\prod_i[-n_i,n_i]$ with $n_i\ge1$ such that
\[
  2\conv u(A)\subseteq C\subseteq O_b(1)\conv u(A),
       \qquad |hC\cap\Z^e|=O_b(|hA|).
\]
The labels preserve equalities of sums of up to $2h$
terms on either side, and there is an integer linear
decoder to the original lattice. For fixed ambient rank
and entries of $O_b(\log h)$ bits they can be computed
in $\Ot_b(h|hA|^2)$ bit operations.
\end{lemma}
\begin{proof}
In the notation of Lemma~\ref{lem:model}, let $E$ be the
rational span of all differences of sums of $\lambda(a)$
arising from the prescribed equalities. Pass to the quotient
by $E$ and let $\mathcal P $ denote the quotient map. The image $\mathcal P L$
is a full lattice in the quotient, since all data are rational.
Use a lattice basis to identify it with $\Z^e$. The labels
$u(a)=\mathcal P \lambda(a)$ respect the equalities by construction.
Decoding vanishes on $E$ and is integral on $\mathcal P L$ because
the generators decode to integer vectors. The coordinates
span exactly the rational functions in Lemma~\ref{lem:model}
by the definition of $E$.

For clarity we recall how to choose the lattice basis and box.
Let $\mathsf K =2\conv u(A)$. In coordinates of a $2$-spanner of
$\mathsf K $, followed by scaling by $e$, the body contains the
Euclidean unit ball and is contained in the ball of radius
$2e^2$. Apply LLL~\cite{lll} to the transformed lattice.
For its reduced basis $b_i$ with dual forms $b_i^*$ we have
$\|b_i\|_2\|b_i^*\|_2\le c_e$. Indeed the standard LLL
orthogonality defect bound for parameter $3/4$ is
$\prod_i\|b_i\|_2\le 2^{e(e-1)/4}|\det(b_i)|$, and
the dual norm bound follows by the cofactor formula.
The support of $\mathsf K $ on $b_i^*$ in these coordinates is
at least one since $\mathsf K $ contains independent lattice vectors.
Rounding it up at most doubles it. These rounded supports
give an enclosing box of radius at most $4e^3 c_e$ in
the transformed space, proving the inclusions on return
to lattice coordinates. Dimension zero is trivial.

Here is the counting step. Take $x\in hC\cap\Z^e$.
There is an integral-lattice preimage $w_0\in L$ and a
real preimage $w\in c h\conv \mathsf B $ for a fixed $c$ by the
box inclusions. Choose a basis $r_1,\ldots,r_j$ for $E$
from the defining differences. Each belongs to $L$ and
to $4h\conv \mathsf B $ by symmetry. Write $w_0-w=\sum_i t_i r_i$.
Then
\[
 w'=w_0-\sum_i\operatorname{round}(t_i)r_i
      \in L\cap(c+2j)h\conv \mathsf B ,\qquad \mathcal P w'=x.
\]
Lemma~\ref{lem:model} represents $w'$ by $O_b(h)$
summands. Thus all the points being counted lie in an
$O_b(h)$-fold sum of $u(A)$. The final doubling assertion
of Lemma~\ref{lem:model} applied to $\mathcal P $ bounds the count
by $O_b(|hu(A)|)=O_b(|hA|)$. We used preservation of
equalities only up to the prescribed scale, even though
the representation of $w'$ can be longer.

\smallhead{Construction without the factorial}
We give details to ensure a small exponent on $h$.
The list and $\lambda$ above are existence devices.
For computation use successive extensions by an opposite
pair as in~\cite[Lemma B.5]{ch}. The just-proved dimension
and box estimates apply to every intermediate symmetric set
$A'$ with the same $h$. Keep integer labels forming a
coordinate basis for the functions that preserve short
relations and generating the entire coordinate lattice.
Start from zero. For each key $x\in(2h)A'$ store a
shortest length $l_x$ and its label sum $v_x$.

For a new pair $\pm a$ append a zero coordinate on old
labels and use $\pm e_{\rm new}$ for the new pair.
At key $x+ma$ propose length $l_x+|m|$ and vector
$(v_x,m)$ whenever $l_x+|m|\le2h$. Keep one shortest
proposal at each key and accumulate a basis of differences
of coincident proposals over all keys. Comparing each new
proposal with the currently saved one suffices by transitivity.
Every possible equality is imposed this way. In fact one
can cancel opposite new terms and replace the old part by
its shortest representation without changing the value of
any old admissible function. Conversely each comparison is
a required equality.

By unimodular row operations put the matrix of independent
difference columns in a form with its last rows zero,
as many as the codimension of their span. Use these last
rows of the unimodular transformation on the provisional
labels and saved sums. They give a basis of the annihilator
and map the entire provisional integer lattice onto the
new integer lattice. Apply the box construction to this
lattice before the next extension. All coordinates of the
labels and saved sums then have $O_b(\log h)$ bits by the
box count. Before the basis change the same height bound
up to a fixed factor follows by fixed-dimensional integer
elimination. The number of keys is $O_b(|hA|)$ by doubling,
there are at most $4h+1$ proposals per old key and at
most $|hA|$ stages. The basis box needs only support scans
and fixed-dimensional lattice operations. This proves the
time bound.
\end{proof}

\begin{lemma}[Filling a box by dense sets]\label{lem:oursdense}
Let $C$ be an origin-symmetric coordinate box of positive
integral half-widths in dimension $e$. Let $Y_i\subseteq
C\cap\Z^e$ contain zero, generate $\Z^e$ as a group and
have size at least $\rho|C\cap\Z^e|$ for fixed $\rho>0$.
For any fixed $a\ge1$, the sum of sufficiently many such
sets, in terms of $a,e,\rho$ alone, contains a translate
of $aC\cap\Z^e$.
\end{lemma}
\begin{proof}
First, every $v\in(a+1)C\cap\Z^e$ is a sum of at most
$D=D(a,e,\rho)$ signed elements of any one such $Y$.
Take a shortest signed representation, append $-v$,
scale each coordinate by the corresponding half-width,
and apply Steinitz's theorem~\cite{steinitz}. Cyclically
move the extra term to the end. In the original coordinates
all partial sums of the reordered representation lie in
$2e(a+1)C$, since each is a difference of two partial
sums before the cyclic shift. The translates of $Y$ by
every third partial sum are pairwise disjoint. An intersection
would replace at least three terms by two signed terms.
All translates lie in $(2e(a+1)+1)C$. Comparing lattice
counts with $|Y|$ bounds the length as claimed.

Put $\mathcal S _i=Y_1+\cdots+Y_i$. Choose $\epsilon'>0$ with
$D\epsilon' |(a+1)C\cap\Z^e|<\rho|C\cap\Z^e|$ uniformly
in the half-widths, possible by coordinate counting.
For some bounded $i\ge1$ we have
$|\mathcal S _{i+1}|\le(1+\epsilon')|\mathcal S _i|$. Otherwise exponential
growth from $|\mathcal S _1|\ge\rho|C\cap\Z^e|$ would exceed
$|iC\cap\Z^e|\le i^e|C\cap\Z^e|$. Write $\mathcal S =\mathcal S _i$,
$Y=Y_{i+1}$. For $y\in Y$ we have
$|(\mathcal S +y)\setminus \mathcal S |\le\epsilon'|\mathcal S |$, since $0\in Y$.
This quantity is symmetric in the shift and subadditive
by the triangle inequality for symmetric difference.
The first paragraph gives $|(\mathcal S +v)\setminus \mathcal S |\le
D\epsilon'|\mathcal S |$ throughout $(a+1)C\cap\Z^e$.

Average over $x\in \mathcal S $. Some $x$ has fewer than $|Y|$
missing points of $\mathcal S $ in $x+(a+1)C$ on the lattice.
For every $u\in aC\cap\Z^e$, all $|Y|$ points of
$x+u-Y$ are in this box. One belongs to $\mathcal S $, so
$x+u\in \mathcal S +Y$. All later sets contain zero.
\end{proof}

\subsection{Choosing the reserve constants in dependency order}
\label{sec:effective}

The existence proof for a reserve uses the fact that an entire
designated set survives removal of the reserve itself. To check
the order of quantifiers we give conservative choices of the
constants. They are used only for the asymptotic guarantee.
Write $|C|_{\Z}$ for the lattice point count of a box. Choose
\[
 b=d+\lceil d/\sigma\rceil+3,\qquad
 a=10b+2,\qquad C_{\rm dbl}=(20a+3)^a .
\]
For large $h$, the short-sum estimate gives $|hA|\le h^b$
with slack for all the constant dilates used below. In fact
$|hA|\le(5h)^d V$ and $V\le h^{d/\sigma}$. First apply
Lemma~\ref{lem:model} at $h$. Its dimension is at most $a$.
For $t\ge\sqrt h$ the step in its covering argument is at
least $t/(4k)$ in positive dimension $k$. Each coordinate
of a translation is therefore specified by an integer between
$-8k$ and $8k$. Thus $C_{\rm dbl}$ suffices for doubling,
including after linear projection. The same holds for any
subset containing zero and closed under negation, by applying
the lemma anew. Iterating first at scale $h$ gives the
hypothesis at any later fixed multiple $H$ of $h$, so no
choice of that multiple is needed to determine $C_{\rm dbl}$.

Put
\[
 L_0=8a^3 2^{a^2},\qquad
 L_1=C_{\rm dbl}^{\lceil\log_2(L_0+2a+2)\rceil}.
\]
The basis argument in Lemma~\ref{lem:oursbox} gives
$C\subseteq L_0\conv u(A)$, since the norm product there is
at most $2^{a^2}$. Its counting proof represents each point
of $hC$ by at most $(L_0+2a+1)h$ terms for large $h$.
Indeed the residual in the rational model requires fewer
than $\sqrt h$ terms. Doubling after projection therefore
gives $|hC|_{\Z}\le L_1|hA|$.

For Lemma~\ref{le:few} choose $C_0=2C_{\rm dbl}$,
$D=C_0!$ and $H=(8C_0+4)h$. A common multiple in place
of the least common multiple is enough. Its proof injects
the sums into $DC_0H C_\mathsf B $. The count increases by at most
$(DC_0)^a$ from $HC_\mathsf B $. We can therefore use
\[
 c=\big((DC_0)^a L_1
        C_{\rm dbl}^{\lceil\log_2(8C_0+4)\rceil}\big)^{-1}
\]
as the guaranteed fraction. In Lemma~\ref{le:robust} take
$C_d'=C_{\rm dbl}$ and the stated $\eta_b$.

Now choose a block length $C_2 h$ where
$C_2=20(1+\lceil\log_2(C_{\rm dbl}+1)\rceil)$.
For a fixed final untouched set of generators $Y$, reaching
$|jY|/2$ at the first scale takes $O_b(\sqrt h\log h)<h$
steps. Here $Y$ may be viewed in label coordinates, since
the counts through $h$ agree with the decoded counts.
At each subsequent scale $j$ up to $h$, with the last
doubling truncated if necessary, the required growth factor
is at most $C_{\rm dbl}$. Each $2j$ steps at least double
the size until the threshold is reached, by
$(1+1/(2j))^{2j}\ge2$. The sum of the scales is at most
$3h$. Each block consequently has density at least
\[
 \rho=\frac{c(1-\eta_b)}{2 C_2^a L_1}
      \quad\text{in } C_2hC\cap\Lambda.
\]
At a nondoubling step all remaining generators belong to
the difference set of the current attainable sums. Such a
step occurs since the containing box has polynomial size.
The untouched set generates $\Lambda$, as required.

In Lemma~\ref{lem:oursdense} the requested dilation is two.
The disjoint-translate estimate permits
$D_f=\lceil 3(6a+1)^a/\rho\rceil+3$ signed terms.
Set $\epsilon'=\rho/(2D_f3^a)$. Take an integer $n_f\ge2$
with $\rho(1+\epsilon')^{n_f-1}>n_f^a$. The growth argument
then uses at most $n_f$ blocks. Set $C_R=C_2 n_f$.
Thus the designated-set count in Lemma~\ref{le:robust} is
fixed before the attempt begins. More formally, any prefix
of at most $C_Rh$ distinct selected copies leaves a whole
designated set untouched, even after the allowed exceptions.
It follows inductively that all blocks can be completed.
Only after completing them do we fix the final $Y$ used
in the growth analysis. Neither $C_2$ nor $n_f$ was chosen
in terms of the number of designated sets.

The stability constant and the width threshold can now be
chosen in that order. Separately, with $A$ as in
Lemma~\ref{lem:charge}, one may take
$m_0=\lceil A(4A)^{1/\sigma}\rceil$ and
$\delta=1/(16m_0R)$. None of these constants depends on
a cost comparison. The finitely many requirements on $N$
are satisfied for all sufficiently large $N$ since fixed
powers of $\ell$ are eventually dominated by $N^\sigma$.
The exhaustive fallback below the fixed cutoff is on
the locally indexed kernel, never on all input classes.

\subsection{An elementary reduction for the short linear programs}
\label{sec:shortlp}

We give an alternative to the local LP implementation in
\cite[Lemma A.3]{ch}. Polynomial factors in the short bit
length are harmless for this purpose. The initial scan on
the unreduced one-row input uses Section~\ref{sec:linear}
and does not call the following lemma.

\begin{lemma}[Only fixed-dimensional separation is needed]\label{lem:shortlp}
Consider unit simplices with $q$ options altogether and a fixed
number $r$ of aggregate equations. Suppose the coefficients,
targets and costs have at most $b$ bits after clearing a
common denominator separately in each row and the objective.
An optimal basic solution and a supporting price, or an
infeasibility report, can be obtained deterministically in
$q(b+\log(2+q))^{O_r(1)}$ bit operations. The masses of
the solution have a common denominator of $O_r(b+\log(2+q))$
bits independent of the objective precision when $b$ in
this last bound measures the equations only.
\end{lemma}
\begin{proof}
After clearing denominators consider the dual in $r+1$
coordinates $(\pi,z)$,
\[
 \max z,\qquad
 z\le\pi y+\sum_i(c_i(a_i)-\pi v_i(a_i))
                 \quad\text{for all tuples }(a_i)_i .
\]
Each inequality has encoding length $O_r(b+\log(2+q))$.
Strong separation at a rational point needs one scan to
take a minimizer on every label. The exact equivalence of
strong separation and optimization for well-described rational
polyhedra~\cite[Theorem 6.4.9]{gls} therefore gives the stated
time, including the bit lengths of the queries. The dual
has a feasible point for every $\pi$ if $z$ is sufficiently
small. Its unboundedness is equivalent to primal infeasibility
by LP duality and compactness of the product. Save an optimal
price for the given objective in the feasible case.

To recover a basic primal optimum without a large-dimensional
oracle, use a second search. At any vertex choose one
positive option on each label. Subtract these columns of the
aggregate system within their labels. The remaining positive
columns are independent differences, at most $r$ of them.
The equations determine their masses by independent rows,
with common denominator at most a minor bound $D$ of the
difference columns, raised to at least one. All other masses
follow by subtraction from one. Thus distinct integer-cost
vertex values differ by at least $1/D^2$. Use the power tags
of Section~\ref{sec:predict} with local rank bound $r+1$,
minor bound $D$ and all $q$ option indices. Multiply the
original objective by an integer exceeding both the indicated
tie bound and $2qD^2\max_j q_j$, where $q_j$ denotes a tag.
The perturbed objective still has short entries and every
optimal vertex for it is optimal for the previous objective.

Solve the perturbed dual and retain all minimizers at its
optimal price. The independence proof of Lemma~\ref{lem:rankties}
uses only the minor bound and the distinct indices, so it
applies here, even if columns coincide. There are at most
$r$ additional options. Complementary slackness ensures a
feasible choice of masses on this support. The independent
differences determine it uniquely. It is basic and optimal
for the original objective, and the original saved dual
price supports it. Undo the row and objective scalings.
\end{proof}

For the bodies in this paper an interval is represented by
a two-option simplex. A bounded inequality uses the same
representation for its slack, with an upper bound obtained
by adding the per-label extrema. A convex hull of a listed
set uses one simplex. Taking a section adds a bounded number
of equations and a difference of two bodies uses independent
copies. The projected coordinates are sums on a common grid,
so basic images have short coordinates independently of
the objective direction.

For completeness, here is a bounded-call spanner construction.
At any stage let $\mathcal P $ be the orthogonal projection onto the
complement of the span already found. Maximize the coordinates
of $\mathcal P x$ and their negatives by support calls and take a
maximizing point giving the largest absolute coordinate.
The projection matrix is rational. Stop if that maximum
is zero. Otherwise the chosen distance to the old span
is at least $1/\sqrt a$ times the largest possible distance
in ambient dimension $a$. In rank $k$ write $d_i$ for the
successive distances. The resulting basis has volume
$\prod_i d_i$. In its orthonormal Gram--Schmidt frame every
point has $i$th coordinate at most $\sqrt a\,d_i$ in
absolute value. Thus any other basis from the body has
volume at most $k!a^{k/2}\prod_i d_i$ by determinant expansion.
Maximize signed coordinates in the chosen basis and replace
a vector whenever its coordinate maximum exceeds two.
Each replacement more than doubles the volume, proving a
bounded number of calls. Every direction is computed afresh
from a bounded number of short basic images. No real profit
enters these rational support computations.

\subsection{The geometric induction}

Use the original coordinates and keep every row appended on
the current path. A rank restriction amounts to intersecting
with the new span. Row projections used to solve small systems
are injective on the relevant span and can always be undone
on differences. One may translate a menu to its reference
after recording the shift of the target. In particular a lift
retains all old differences. After each lift, and initially,
set $\widehat D$ equal to twice the convex hull of all signed
departures from one fixed option per surviving label in the
current product. Until the next lift intersect this same clip
body with any committed smaller span. It contains every
surviving within-label difference by symmetry and convexity.
There are $O_d(V)$ distinct departures by the argument below.

\begin{lemma}[Rank, coordinates and ties]\label{lem:rankties}
Every lift in the prediction algorithm increases the current
rank by one before any subsequent restriction. All working
and auxiliary ranks are below $R$. At most $\lceil d/\sigma\rceil$
lifts occur on a path. A single choice of the tags in
Section~\ref{sec:predict} makes all the pivot ties independent
simultaneously at all prices in all the products used there.
\end{lemma}
\begin{proof}
Let $D$ be the set of current within-label differences, including
zero. Write $\Delta(D)$ for the largest absolute full minor
in a basis of its own lattice, with value one in rank zero.
Restriction cannot increase this quantity. Indeed, extend any
independent set in a restriction to a full independent set by
old columns. The subgroup index for the restricted independent
set in the restricted lattice is at most the index for the
extended set in the old lattice. The map on cosets is injective
because an integer combination of the added columns in the old
restricted span must have all the added coefficients zero.

Initially $\Delta(D)\le d!(2N)^d$ by projection to independent
rows. Equality of two sums of $h$ differences can be tested
on the original rows. This latter property persists at a
restriction. At a lift it persists by the equality property of
the labels of Lemma~\ref{lem:oursbox} applied
to the restricted signed departures. Indeed a within-label
difference is the difference of two departures, so each
side uses at most $2h$ terms. Its label lies in
$2\conv u(A)\subseteq C$, and the appended coordinate
is linear in these labels. Thus
\[
 |hD|\le\prod_j(4hW_j+1)=O_d(Vh^d)=O_d(h^{R-1}).
\]
Rank at least $R$ would yield at least $\binom{h+R}{R}$
distinct sums by taking nonnegative combinations of independent
vectors and padding with zeros. The identical count holds for
the auxiliary generators, whose $h$-term equalities are
preserved. In particular one difference has a unique working
image for each original difference, by padding with zeros.

For the induction step the pool after deletion has full old
rank by the restricted source witnesses. Its integer labels
generate $\Lambda$, and the new row is nonzero on $\ker\Phi$,
so the rank increases. The supporting price estimate in
Section~\ref{sec:predict} gives
$|t-\beta w|\le W_*/h$ for every new difference $(w,t)$.
In coordinates of the old lattice times $\Z$, subtract the
linear combination $\beta$ of the old rows. Expansion along
the last row bounds the new determinant by
$RW_*\Delta(D)/h$. Changing to the lattice actually generated
can only divide this bound by a positive index. For sufficiently
large $N$ the factor is below one, justifying the determinant
hypothesis for the next application of the label theorem.
After $\lceil d/\sigma\rceil+1$ lifts the bound is less than
one, impossible. These arguments apply inductively to any
prefix, starting with the original integer rows.

Here are explicit height precautions. Extend $\beta$ by zero
from a set of independent coordinate rows and subtract the
componentwise nearest integer row from it, applying the same
integer shear to the appended coordinate. On a difference
the new last entry is at most $W_*/h+\|w\|_1/2$ in absolute
value. Thus the original $2N$ bound on entries grows by
at most a fixed factor per lift. We may choose $J_0$ in the
tag construction from all minors of size at most $R$ of
matrices with this entry bound, using the determinant expansion.
This choice precedes the search. If desired, use $N^2$ as
the entry bound for sufficiently large $N$ and the corresponding
factorial bound for minors. No price or optimum enters the choice.

For any dependent family of tied departures from the chosen
pivots take a minimal dependence. Cofactors on independent
rows give nonzero integer multipliers of magnitude at most
$J_0$. Multiplying the tie equalities by them eliminates the
price. The original costs are integers, so the inequality
defining $D_0$ forces the sum of the signed tags to vanish.
Every coefficient of a power of $b_0$ in this sum has absolute
value less than $b_0/2$. Reduction modulo $b_0$ and division
successively give zero for each power sum. There are at most
$2R+2$ distinct option indices. Inverting their Vandermonde
matrix forces every net multiplier to be zero. A nonpivot
option appears just once, a contradiction. This last observation
is why one uses a single pivot per label. The argument does
not require integral prices. Summing tag differences over at
most $p$ labels also shows that $D_0$ preserves every strict
ordering of complete integral costs.
\end{proof}

\begin{lemma}[Simultaneous restoration, without accumulation]\label{lem:restoreexplicit}
Fix entry distributions $x_i^0$ of a phase, their supporting price
$\pi_0$, and one incoming padding $x$. Write
$Z_i=v_i(x_i)-v_i(x_i^0)$ and denote the nonnegative root reduced
cost of an option or distribution by $r_i(\cdot)$. Suppose
\[
 \Big\|\sum_i Z_i\Big\|_{\mathcal S^{\rm ent}}\le\gamma,
 \qquad \sum_i r_i(x_i)\le(1+2\gamma)g_0,
 \qquad \Big\|\sum_{i\in Y}Z_i\Big\|_{\mathcal S^{\rm ent}}\le9/4
       \quad (|Y|\le T).
\]
For any disjoint $F,G$ with $|F\cup G|\le T$, replace the choices on
$F$ by the entry factors and on $G$ by the latest references $b_i$.
If
\[
 \sum_{i\in G}\|v_i(b_i)-v_i(x_i^0)\|_{\mathcal S^{\rm ent}}\le a,
 \qquad \sum_{i\in G}r_i(b_i)\le a g_0,
\]
then the normalized result has displacement at most
$\gamma+9/4+a$ and root reduced cost at most $(1+2\gamma+a)g_0$.
The conclusion is independent of the number of earlier reference
changes. If the restored difference is in the post-trim span,
the displacement estimate holds in the phase section $\mathcal S$.
\end{lemma}
\begin{proof}
The normalized assignment $x'$ is $x^0$ on $F$, $b$ on $G$, and
$x$ elsewhere. Its displacement from the entry total is exactly
\[
 \sum_i Z_i-\sum_{i\in F\cup G}Z_i
               +\sum_{i\in G}(v_i(b_i)-v_i(x_i^0)).
\]
The triangle inequality in the symmetric entry body yields the first
bound. Because the entry factors minimize at $\pi_0$, they have zero
root reduced cost. Thus additivity gives the exact identity
\[
 \sum_i r_i(x'_i)=\sum_i r_i(x_i)
        -\sum_{i\in F\cup G}r_i(x_i)+\sum_{i\in G}r_i(b_i).
\]
All subtracted terms are nonnegative, giving the second bound. At each
subsequent reset the same formulas apply with the \emph{original}
incoming padding $x$ and the new sets; no term representing an earlier
reference occurs. This proves non-accumulation. Finally a vector in
the post-trim span belongs to $c\mathcal S^{\rm ent}$ if and only if
it belongs to $c\mathcal S$ by the definition of the section, for $c>0$.
\end{proof}

\smallhead{When the positive-record arguments apply}
A feasible target with finite LP value is admitted only after the
strict comparison $f_{\mathcal P}(y)<A_y$. If the LP is infeasible,
or the slack is zero or negative, the record is discarded and no
normalization by its slack is allowed. A tracked padding below its
cap always passes this test since its LP value is at most its cost.
For a large record $M(y)<A_y$, every endpoint LP value is finite.
If the cap is the minimum of the root cap and a descriptor cap,
its descriptor allowance must be positive: the supporting plane
is a lower bound for $f_{\mathcal P}(y)$. These statements justify
using positive scales locally; they do not justify assuming that
all newly enumerated candidates are feasible. The strict test must
be applied afresh after every lift and transfer.

\begin{lemma}[Reference changes and price changes]\label{lem:resets}
The root window and strict root cap persist for every tracked
padding. At a successful reset the new target passes the
source window and congruence. A strict restriction increases
the counter by one and the counter remains below $J$.
\end{lemma}
\begin{proof}
We detail the argument because the algorithm can encounter
many positive records for which no integral solution exists.
Use the entry body before sectioning and write $Q$ for its
version without the clip. Suppose two feasible distributions
have totals $y_0+x\pm u$, $x\in aQ$, and mean root reduced
cost at most $bg_0$. Mix each with weight $a$ of a solution
at $y_0-x/a$ of reduced cost at most $2g_0$, omitting that
summand for $a=0$. Add weight $D-1-a$ of the root optimum,
where $D=\max(1+a,b+2a)$, and divide by $D$. This proves
$u\in DQ$. For any distribution $z$ with displacement in
$aQ$ and reduced cost at most $bg_0$, apply the argument
to the two copywise mixtures
$(z_i+x_i^0\pm\theta_i(z_i-x_i^0))/2$, $|\theta_i|\le1$.
It follows that
\[
 \sum_i\theta_i(v_i(z_i)-v_i(x_i^0))
       \in\max(2+a,b+2a)Q.
\]
With at most $T$ nonzero coefficients the sum also belongs
to the clip. This proves the reflection estimate used in
Lemmas~\ref{le:entry} and~\ref{le:stability}.

An incoming padding assigned to the anchor has displacement
in $\gamma \mathcal S ^{\rm ent}$ and root reduced cost below
$(1+2\gamma)g_0$. Indeed the centre's LP reduced cost is
at most $2\gamma g_0$ by convex interpolation, and its slack
is at most $g_0$. Restore the entry factors on the subsequently
frozen labels and all current exceptions, then put the current
references on the exceptions. The first replacement acts on
one subset of the incoming padding of size at most $T$. It
leaves displacement in $(\gamma+9/4)\mathcal S ^{\rm ent}$ and does
not increase reduced cost. The second replacement initially
adds zero, since all entry exceptions use the entry references.

At a source use the maximum of the entry coordinate norm of
$b_i$, its root reduced cost divided by $g_0$, and the entry
coordinate norms of the $2r$ basic witness means, all norms
measuring displacement from the corresponding root factor.
Mark if this maximum is at least $\gamma_c/(32\mathsf K )$. For each subset of at most $T$ labels, Lemma~\ref{le:entry}
bounds the sum of those maxima by $48R^2$. If there were
more than $1536R^2\mathsf K /\gamma_c$ marks, the first integer
number exceeding this bound would still be at most $T$
for large $N$ and would contradict that estimate.
When the count test passes, the sum on $G$ is at most
$\gamma_c/32+h/(4T_{\rm norm})\le\gamma_c/8$.
Before the next successful reset at most one new batch of
fewer than $2\tau/3$ exceptions arises. Its additional sum
is at most $\tau/T_{\rm norm}\le\gamma_c/8$. Deletions
only remove terms. Thus the radius is below
$\gamma+9/4+\gamma_c/4<3$ and the reduced cost below
$(3/2+\gamma_c/4)g_0<2g_0$. Lemma~\ref{lem:restoreexplicit} proves that these estimates do not accumulate a fresh displacement on every
successful reset. The frozen part is always restored from the
entry optimum. On the currently exceptional labels we use
only the most recent references, replacing all earlier ones
simultaneously. On the remaining labels the incoming choices have
not changed. Thus each estimate uses just one subset of the
incoming padding, namely the frozen and exceptional labels together.
The total difference belongs
to the post-trim span by restoration of all frozen factors.
Old and new exceptional reference displacements sum in norm
to at most $3\gamma_c/8$. The incoming centre is within
$\gamma_c \mathcal S /2$ of the source. Indeed, the grid below gives
coordinate sum at most $\delta/(2048J)\le\gamma_c/2$,
since $J\ge4R$. Hence the reset target is
within $\gamma_c \mathcal S $. These estimates use the original marks
even when the trial procedure adds further ones.

To check the price estimates, put $C_v=\conv\{\pm v_l\}$
and $F_\lambda(y)=f_\mathcal P (y)-\lambda y-m_\mathcal P (\lambda)$.
If $M(y)\le\lambda y+m_\mathcal P (\lambda)+\mathsf B $, then
$0\le F_\lambda\le2\mathsf B $ on $y+C_v$, by the endpoint
inequalities and convexity. At any $w\in y+C_v/2$
and supporting price $\pi$ the supporting inequality on
$w+C_v/2$ gives $h_{C_v}(\pi-\lambda)\le4\mathsf B $.
The change of any individual reduced cost is bounded by the
largest absolute price change on a within-label difference,
hence by $2\nu \mathsf B /\delta<\mathsf B /(4J\tau)$. Here we used the
maximum over comparisons with each alternative on that label.
For the common witness at $w=y_s\pm8R\gamma_c z_j$ use
$\lambda$ equal to the source price and $\mathsf B =2\mathsf B _{\min}$.
Indeed $w\in y+C_v/2$ at the minimizing centre and
$w-y_s\in C_v/1024$. Supporting at $w$ and using
$F_\lambda(y_s)=0$ yields $F_\lambda(w)\le4\mathsf B /1024$.
Every used choice has zero reduced cost at the supporting
price there. This proves both estimates for the witnesses,
including the case of equality at the endpoint mean.

For an incoming descriptor $a$, use its price for $\lambda$,
$\mathsf B =\mathsf B _a$ and $w=y_s$. The grid can be taken to have side
$\delta/(2048Jr)$ in the phase spanner coordinates, grouped
also by counter. Its centres lie in $[-6,6]^r$. Thus
$y_s-y_q\in C_v/(4096J)$ for each member $q$. The maximum
$\mathsf B _0$ is at most $(1+1/(1024J))\mathsf B _b$ by the supporting
inequality at $y_s$ and the price bound just proved.
Put $t_s=(\theta_j(\mathsf B _b)+\theta_{j+1}(\mathsf B _b))/2$.
The half gap $\mathsf B _b/(4J\tau)$ gives the inclusions
\[
 \{\bar c^{a}\le 3\mathsf B _a/(2\tau)\}
 \subseteq\{\bar c^\pi\le t_s\}
 \subseteq\{\bar c^{a_{\max}}\le\theta_j(\mathsf B _b)\}
\]
on every copy, where $a_{\max}$ attains $\mathsf B _b$. Also
$\theta_{j+1}(\mathsf B _0)\le t_s$. For the first inclusion use
$t_s\ge(3/2+1/(4J))\mathsf B _b/\tau$ for $j\le J-1$.
For the second use $\theta_j(\mathsf B _b)-t_s=\mathsf B _b/(4J\tau)$.
Finally
\[
 \theta_{j+1}(\mathsf B _0)-\theta_{j+1}(\mathsf B _b)
       \le 2\mathsf B _b/(1024J\tau)< \mathsf B _b/(4J\tau).
\]
To see the congruence, subtract the source references from
the reset padding. On ordinary labels both choices have
source reduced cost at most $t_s$, by the first inclusion
and minimality of the reference. On exceptional labels the
difference vanishes. Summing gives $y-y_b\in\Gamma$. Changing padding deletes nonnegative source
reduced costs, giving strictness under the reset cap.

Finally, associate to a descriptor the lattice generated by
differences of options below or at $\theta_j(\mathsf B _a)$ at its
price on surviving labels. Whenever full rank, its index
in the fixed phase lattice is at least $2^j$. This holds
at entry, and deletions can only shrink the subgroup. For
a new restriction the new lattice lies in $\Gamma'$ by
the transfer of $X$. This is a proper full-rank subgroup
of $\Gamma$, itself contained in the lattice of $a_{\max}$
by the second inclusion. Thus the index at least doubles
relative to that descriptor, which has the same counter.
The determinant bound of Lemma~\ref{lem:rankties} at phase entry
gives index at most $d!(2N)^d<2^J$ in the fixed phase lattice.
It is essential that this comparison uses the entry lattice: a
normalized minor in a later, smaller lattice would not suffice. For a descriptor with a large record, apply the
price estimate at its own centre with $\mathsf B =\mathsf B _a$. The optima
throughout $y+C_v/2$ use options of reduced cost below
$\mathsf B _a/(4J\tau)$, so their differences span the phase.
Thus a deficient lattice cannot supply a large record. This proves the counter assertion.
\end{proof}

\subsection{Counting all branches, including unsuccessful trials}

\begin{lemma}[Array and depth bounds]\label{lem:charge}
For the recursion with the enlarged marks and with one committed
trial at each source, the ordinary children of a phase $F$ satisfy
$\sum M_{\rm child}^{1+\sigma}\le M_F^{1+\sigma}/4$.
The sum of array sizes of its lifted children is at most
$\log^{O_{d,\sigma}(1)}(2N)M_F$. The bounds include all positive
records admitted without any correction-cost test.
\end{lemma}
\begin{proof}
For a symmetric convex set $\mathcal S $, the number of lattice points
in $C\mathcal S $ is at most $\lceil 2C/a\rceil^R$ times the number in
$a\mathcal S $ for $0<a\le C$. Partition by residue modulo that integer
times the lattice, subtract a representative and divide by the
integer. The map on each class is injective by subtraction
and its image lies in $a\mathcal S $. The same argument applies in
translated coordinates centred at a lattice point.

In the phase span let $z_l$ be the section spanner.
Round the coefficients of $6r\delta z_l$ in a basis of
post-trim differences to integers. The error belongs to
$(r\nu/2)\mathcal S \subseteq\delta \mathcal S $ for large $N$. The symmetric
hull of these integer directions contains $2\delta \mathcal S $ by
support comparison, and lies in $8R\delta \mathcal S $. Use the
parallelotope with spanner coordinates at most $64$ in
absolute value for the array, centred at $y_0$. It contains
$32\mathcal S $ and lies in $64R\mathcal S $ in offset coordinates. To list it
in output-linear time up to logarithms, take coset representatives
modulo the directions by triangular Hermite form in the phase
lattice. Reduce each to the half-open unit parallelepiped of
the directions. These distinct representatives lie in $r\mathcal S $,
so there are $O_R(M_F)$ by the residue count. Each can have
only a bounded number of relevant translates since
$64R\mathcal S \subseteq (32R/\delta)C_v$. Test the translates in
this fixed coordinate box, enlarged by one for rounding.

For a child anchor $e$, use its private body of radius
$\alpha=\gamma/(8R)$ in its true pretrim body $\mathcal S _e$.
Let $N_e$ count the private lattice points in the parent
affine lattice, translated by the common frozen offset.
At a lift use the old lattice times $\Z$ in the new
coordinates with the corresponding translation. In both
cases the anchor belongs to the counting lattice by the
affine test. Every child difference belongs to its difference
lattice or a subgroup thereof. Indeed an offset from
the child centre is a sum of post-trim differences since
the frozen factors restore the exact fractional centre.
Thus the residue bound gives
\[
 M_e\le A N_e,\qquad A=\lceil 128R/\alpha\rceil^R .
\]
This comparison uses the pretrim body even for a rank drop.

For any current record extend both endpoint solutions by the
frozen entry factors. Their midpoint displacement is in $3\mathcal S $
and their mean root reduced cost is at most $2g_0$. Reflection
gives projected half-difference in $8Q$, where $Q$ is the
unclipped root body. Ordinary clipping is unchanged. For a
lift the projected new clip is contained in $2T\widehat D$
since every lifted departure projects to an old difference.
Thus the half-difference is in $8\mathcal S $ in both cases. In particular
the old projections of private points lie in $y_0+11\mathcal S $.
By Lemma~\ref{le:entry} private bodies are disjoint in each
packing. Ordinary children therefore satisfy $\sum M_e\le A M_F$.
For each separate lift, at each old projection the common strip
of Section~\ref{sec:predict} allows only a fixed number of
integer levels, so $\sum M_e=O_{d,\sigma}(M_F)$ for that lift.
This argument uses fractional endpoint solutions, including
at records with no integral witness.

For ordinary children let $v_l$ attain the terminal maximum.
Then $2v_l\notin \mathcal S _e$. Otherwise midpoint interpolation with
the centre gives $M(y_e)\le(f(y_e)+A_e)/2<A_e\le M(y_e)$.
This also excludes an infinite maximum. Translate the private
points of this one anchor by $iv_l$, $0\le i<m_0$, where
$m_0$ is fixed with $A(A/m_0)^\sigma\le1/4$.
An intersection of two translates would put $2v_l$ in
$4\alpha \mathcal S _e\subseteq \mathcal S _e$. Choose $\delta$ with
$8m_0R\delta<1$. The translates remain in $y_0+12\mathcal S $ and
are counted by the parent array. Hence $M_e\le A M_F/m_0$.
Multiplication by the $\sigma$-power of this bound and summation
give the first assertion.

To avoid a circular count, impose the pass limit
$2+J+\lceil4\mathsf K /h\rceil$ on every phase. With the grid above
there are $O_{d,\sigma}(\ell^{r+1})$ sources per pass.
Each active descriptor is continued only once with its old
data, and each source creates at most one new descriptor or
one lift. This proves the second assertion. The ordinary
contraction and Lemma~\ref{lem:rankties} give depth $O(\ell)$
since the root array has size $O_d((TN)^d)$ up to fixed
constants by the root clip. Along any path, entry losses and
new batches create at most
$O_{d,\sigma}(\ell(T_{\rm norm}+J\tau))=o(\mathsf K )$ exceptions.
A failure consumes more than $h/4$ of these, so the imposed
limit cannot interrupt a tracked path. A pass has at most
$O_{d,\sigma}(\ell^R)$ sources and $O(\ell)$ trials per source.
Thus transfers, including all additional marks, use at most
$O_{d,\sigma}(h\ell^{R+18})=o(T)$ labels along a path.
Formally apply the argument up to the first alleged violation
of either size bound, counting the last batch too. Only the
earlier levels need satisfy the inductive bounds. This excludes
such a violation.
\end{proof}

\subsection{Verification of the local transitions}\label{sec:localclosure}
We now distinguish three objects which must not be identified:
the actual integral optimum, its padding on the active product,
and the complete integral pivot tuple used in the traversal. The
first is used only in the proof. The second need not itself have
the original target. The third is used only to represent costs and
LP cells. In particular, freezing a coordinate in the traversal
is not an assertion about the actual choice of the optimum.

\begin{lemma}[Exact affine offsets]\label{lem:affineoffset}
Fix an entry product $I_0$, an integral anchor $y_0$, its basic
optimum $(x_i^0)_{i\in I_0}$, and the post-trim difference lattice
$\Lambda_F$. Include in $E_0$ all labels fractional at entry. For
any later product with surviving labels $I\subseteq I_0\setminus E_0$
and a subset of the post-trim menus, put
\[
 r_I=\sum_{i\in I}v_i(x_i^0),\qquad
 \omega_I=y_0-r_I,\qquad \bar y=y+\omega_I.
\]
All three vectors $r_I,\omega_I,y_0$ are integral. Every total $y$
passing the current affine-lattice test has $\bar y-y_0\in\Lambda_F$.
In particular all such totals passing the root window can be tested
by enumerating the phase array and translating by $-\omega_I$.
For any lift on $D\subseteq I$, with reference sum $b_D$ in the
old rows and new columns $(\Phi u_i(a),\psi u_i(a))$, the analogous
translation is
\[
     \bar y-y_0=b_D-r_D+w .
\]
An integral lifted total passing the affine-lattice test and the
root window is therefore not lost by the projected enumeration.
The assertion remains true after the integral shear.
\end{lemma}
\begin{proof}
The surviving entry factors are integral, so $r_I$ is integral.
The sum of all removed entry factors is $y_0-r_I$, including the
fractional ones; the latter need not individually be integral.
Every surviving option differs from its own integral entry factor
by an element of $\Lambda_F$, even if the entry factor has been
removed from a restricted menu. For a reference $b$ in the current
product, the current affine-lattice test says that $y-\sum_i v_i(b_i)$
is in the lattice of the surviving differences. This lattice is
contained in $\Lambda_F$. Add $\sum_i(v_i(b_i)-v_i(x_i^0))$ to
obtain the first claim. Conversely the array may contain additional
points; we test the current affine lattice on each of them rather
than using the phase lattice as a sufficiency condition.
In the lift the zero options are precisely the source references.
Thus a tested lifted total is in the image lattice generated by
its integral lifted departures. Its old projection $w$ belongs to
$\Lambda_F$, as does $b_D-r_D$. The displayed formula is exactly the
previous restoration rule on $D$. A shear $(w,k)\mapsto(w,k-aw)$
with $a$ an integer row is a lattice bijection. This proves all
claims and applies even when the current product rank is smaller
than the phase rank.
\end{proof}

\begin{lemma}[Tracking invariant for an entire pass]\label{lem:passclosure}
Suppose that an incoming positive record represents the fixed
integer optimum by padding its earlier exceptions, with its cost
strictly below the record cap. Use the entry rule, directions,
descriptors, trial search and transfers of Section~\ref{sec:predict}.
As long as the exception and transfer cutoffs of Lemma~\ref{lem:prefix}
are not exceeded, entry and every pass satisfy contracts (i) and
(ii) of that lemma. The rank and counter provisions of (iii) hold for
every generated restriction and lift, including those not tracking
an optimum.
\end{lemma}
\begin{proof}
We give the invariant with the product and cap explicit. During a
phase let $x$ denote its incoming padding, before trimming. Keep
$E$ the labels frozen within the phase and $G$ the surviving
exceptional labels. A tracked normalized tuple consists of the
entry factors on $E$, the current reference choices on $G$, and
the choices of $x$ everywhere else. Every label outside $E\cup G$
therefore still uses its actual option. Labels already frozen
before the phase are not in its entry product at all. The tuple
on the surviving labels is integral. Write $c$ and $y$ for its
cost and total there. In a live descriptor $a$ our invariants are
\begin{align*}
 \bar y-y_0&\in 3\mathcal S,\\
 c&<A_{\rm root}(y),\\
 c-\pi_a y-m_{\mathcal P}(\pi_a)&<\mathsf B_a,\\
 c_i(x_i)-\pi_a v_i(x_i)-m_i(\pi_a)&\le
           3\mathsf B_a/(2\tau)\quad(i\notin E\cup G).
\end{align*}
The references on $G$ minimize at $\pi_a$. In particular the
individual terms in the third inequality are nonnegative. At this
point the regular menus are the full surviving post-trim menus;
a descriptor does not change them by its cheap threshold.

\smallhead{Entry}
The anchor is assigned in decreasing slack order, so the incoming
normalized displacement and reduced cost are at most $\gamma$ and
strictly below $1+2\gamma$ in the units of the entry body and its
slack, respectively (Lemma~\ref{le:entry}). Apply its trim to the
incoming padding. Move the fractional entry labels to $E$ and
make every lost ordinary option exceptional. This costs at most
$(9R/2+3/2)T_{\rm norm}$ new exceptions and fewer than $R$ frozen
labels. Set the reference of each surviving exception to its entry
factor. The normalized tuple is now exactly the simultaneous
restoration in Lemma~\ref{lem:restoreexplicit} with $a=0$. Hence
its root displacement is at most $\gamma+9/4<3$ and its reduced
cost strictly below $2g_0$. Its offset is in the post-trim span.
All ordinary options have root reduced cost at most $g_0/T_{\rm norm}$,
which is at most $3(2g_0)/(2\tau)$. Thus the entry descriptor
$\pi_0,2g_0,j=0$ satisfies the invariant. The affine-lattice test
passes by integrality and Lemma~\ref{lem:affineoffset}.

\smallhead{Ordinary and exceptional labels at a scan}
The normalized tuple has cost strictly below both parts of its
cap. If $c<M(y)$, enter the exit case below. Otherwise
$M(y)\le c<\min(A_{\rm root}(y),\pi_a y+m_{\mathcal P}(\pi_a)+\mathsf B_a)$.
In particular this is a finite large record, hence is actually
scanned. It is not discarded by an affine or root-window test.
If several descriptors give the same total, regard each as a
separate record until grouping by counter and grid cell. This
multiplicity is at most the number of descriptors, not the number
of assignments representing the total.

\smallhead{Reset and all trial marks}
Let the source chosen for the group have price $\pi$ and reference
$b$. Define the union of its original marks, all reserve marks and
all stability marks of the trials actually tested at this source.
If more than $h/4$ of the current exceptions meet this union,
the algorithm's end-of-pass union freezes more than $h/4$ of
those exceptions. Keep the old descriptor. On removing labels,
subtract their padded contributions from the cost and target;
the descriptor reduced cost decreases by the sum of their
nonnegative reduced costs. The remaining individual ordinary
bounds do not change because each surviving menu is unchanged.
The root inequalities are checked below for the entire union.

Otherwise the count test passes for each of the sets of marks
used in any one tested trial, including the covering endpoint of
the search if there is one. Replace all exceptional choices by
$b_i$. The root bounds below apply already at this reset, before
the source scan. For the source window, the old reference
displacements have total gauge at most $\gamma_c/4$ at this state
and the new ones at most $\gamma_c/8$ by the passing marks. Since
$\|y_q-y_s\|_{\mathcal S}\le\gamma_c/2$ by the grid, the triangle
inequality gives $\|y-y_s\|_{\mathcal S}\le7\gamma_c/8<\gamma_c$.
Here we subtract and add the same entry factors when comparing
reference displacements; all differences are in the phase span.
Lemma~\ref{lem:resets} also gives $y-y_b\in\Gamma$. More explicitly, on ordinary
labels the first threshold inclusion in that lemma bounds their
reduced cost by $t_s$; the reference has reduced cost zero. Thus
each of their differences is a generator of $\Gamma$. Exceptions
contribute zero. The new source reduced cost is strictly below
$\mathsf B_0$: before replacement it was less than
$A_q-\pi y_q-m_{\mathcal P}(\pi)\le\mathsf B_0$, and replacement
only removes nonnegative summands. If the new cost is less than
$M(y)$, again enter the exit case. Otherwise the new target belongs
to the scanned list $\mathcal Y$ and inequality~\eqref{eq:band}
holds. In particular this list cannot be empty on this path.

\smallhead{Committing one trial}
If a covering trial occurs at $\mathsf B_{\min}$, the saving in
\eqref{eq:win} contradicts the band inequality for this passing
optimum. If the upper endpoint continues, its cap is already
strict. In the remaining case use the continuing left endpoint
of the adjacent opposite-outcome pair in the dyadic list. The
covering right endpoint forces $b_x<\mathsf B^+/2\le\mathsf B^-$.
These implications use the covering trial only for this one
padding; they do not condition the algorithm on recognizing it.
Consequently the chosen continuing allowance $\mathsf B$ strictly
exceeds the source reduced cost on the tracked path.

For a restriction, delete its requested set $X$ and make each
remaining ordinary option of reduced cost above $3\mathsf B/(2\tau)$
exceptional, replacing it by $b_i$. There are fewer than $2\tau/3$
such options before deletion. Every other ordinary choice belongs
to the trial's cheap menus, since $\theta_{j+1}(\mathsf B)\ge
3\mathsf B/(2\tau)$. The chosen references remain minimizing on
the full parent menus. The source reduced cost is still strictly
below $\mathsf B$, and all ordinary choice-reference differences
on the surviving labels are in the trial lattice $\Gamma'$.
This proves the new descriptor invariants except the root bounds.
For a lift do the same operations on the separate child product,
using only $X$ as its newly transferred set. All surviving
padding options now actually belong to the lifted menus. Their
auxiliary sum is integral and its image gives the lifted target.
Lemma~\ref{lem:affineoffset} verifies its projected array offset;
Lemma~\ref{lem:liftcap} gives the two strict ceilings once the
root bounds below are checked. The lifted target is thus a
positive record of that packing. No later marks in the parent
are applied to the already separated lift.

\smallhead{Root bounds after an arbitrary union}
This step also covers every intermediate state just considered.
Keep the original incoming padding $x$ fixed for the duration
of the phase. The normalized displacement from the entry total
is the exact expression
\[
  \sum_i Z_i-\sum_{i\in E\cup G}Z_i
       +\sum_{i\in G}(v_i(b_i)-v_i(x_i^0)),
       \qquad Z_i=v_i(x_i)-v_i(x_i^0).
\]
The corresponding reduced cost is the original incoming reduced
cost minus the nonnegative terms on $E\cup G$, plus the root
reduced costs of the references on $G$. No earlier reference
appears in either expression. The first two displacement terms
are in $(\gamma+9/4)\mathcal S^{\rm ent}$ by reflection, since
$|E\cup G|\le T$. At entry the last term is zero. After a successful
source reset its norm and the sum of normalized reference costs
are at most $\gamma_c/8$ by the original marking inequality,
including the marked exceptions. A subsequent batch of new
exceptions adds at most $\tau/T_{\rm norm}\le\gamma_c/8$ in either
bound. There is at most one such batch before the next successful
reset. Failed passes and additional freezing only delete terms
from these nonnegative absolute-sum bounds. Thus they remain
at most $\gamma_c/4$ in every state. The displacement belongs to
the phase span because all surviving choices are post-trim choices
and the frozen factors are restored exactly to the entry factors.
We obtain the strict estimates
\[
  \bar y-y_0\in(\gamma+9/4+\gamma_c/4)\mathcal S
                         \subseteq 3\mathcal S,
  \qquad \text{root reduced cost}
       <(1+2\gamma+\gamma_c/4)g_0<2g_0.
\]
These inequalities do not require a separate bound at each
source of a pass. They apply to the entire union of labels frozen
at its end, regardless of which source or rejected trial marked
them. A descriptor minimum after freezing uses precisely the
minima of its remaining labels, so the root and descriptor caps
refer to the same current product. The lift uses the same formula
on its own set of removed labels. In particular no reduction of
cost relative to the source plane is being used as a claim about
reduction relative to the different root plane.

\smallhead{Exit and terminal prediction}
Once the strict inequality $c<M(y)$ holds, keep the same reference
on every surviving exception until the ordinary child is formed.
On any later deletion add its padded choices to both endpoint
solutions for the smaller product. This yields
$M_{\rm old}(y)\le M_{\rm new}(y')+c_{\rm deleted}$, hence the
strict exit inequality persists. If an endpoint is infeasible
use the extended value $+\infty$; if $M_{\rm old}=+\infty$ the
inequality forces $M_{\rm new}=+\infty$. The root bounds just
proved and Lemma~\ref{lem:affineoffset} apply all the way to the
final product. Its record under $\min(A_{\rm root},M)$ is therefore
positive and assigned to an ordinary child anchor. At a rank-zero
stop, every ordinary choice of the preferred optimum must be a
minimizing option: otherwise replacing just that option preserves
the working total and thus the original total, while strictly
improving the objective or its fixed tie order. The prediction
uses these minimizing choices. All other labels are frozen or
exceptional, as claimed.

\smallhead{Index independent of tracking}
Fix the lattice of the entire post-trim phase, before any pass.
For a descriptor of counter $j$ its threshold lattice is a subgroup
of index at least $2^j$ whenever of full phase rank. Initially
this is immediate. Deleting labels preserves the index lower
bound, or reduces rank. Every descriptor supplying a large
record has full-rank threshold lattice by the endpoint price
argument of Lemma~\ref{lem:resets}; that argument uses only LP
values, not an integral witness. In a group, the source lattice
is contained in the threshold lattice of the descriptor with
maximum allowance, by the two threshold inclusions there. A
proper restriction $\Gamma'\subsetneq\Gamma$ of full rank doubles
the index before any end-of-pass deletions. The threshold lattice
of the new descriptor, after deleting $X$, is exactly $\Gamma'$
(or a subgroup after further transfers). For any full-rank
subgroup generated by a subset of the original phase differences,
choose independent generators in it. Their determinant in the
\emph{fixed phase lattice} bounds its index above by the entry
$\Delta(D)$ of Lemma~\ref{lem:rankties}. One must not use a
normalized minor in the potentially smaller lattice remaining
after deletions for this comparison. It follows that $j<J$.
The same lemma proves the rank increase and determinant decrease
at every narrow lift. These assertions apply to every generated
product, whether or not a padding is known to exist.
\end{proof}

\subsection{Geometric containment before cell enumeration}
\label{sec:containclosure}
\begin{lemma}[Windows for all positive records]\label{lem:allwindows}
The following statements hold independently of any tracked
integral solution. The root traversal window contains the seed
and the entire clipped body of its positive record. For an
ordinary phase, the open spanner parallelotope with absolute
coordinates less than $64$ contains its normalized seed, all
centres passing the root window, all classification and source
queries at these centres, and all clipped endpoints of its
positive ordinary terminal records. For a committed lift, use
the same old projection window and the strip of Section~\ref{sec:predict}
enlarged by one on each side. This contains the seed, every
positive lifted record and all its clipped endpoints. The size
bounds and adjacency traversal of Lemmas~\ref{lem:charge} and
\ref{lem:walkproof} therefore apply to the actual generated
packings; their window premise is not an oracle assumption.
\end{lemma}
\begin{proof}
At the initial root the clip is contained in the box of radii
$4TW_j$. The original supporting seed lies within $2dW_j$ of
the prescribed total. The root open box has a strict unit margin
beyond both bounds. Its full-cell traversal can be computed without
knowing the clipped body.

In a later ordinary phase normalize by the current $\omega_I$
of Lemma~\ref{lem:affineoffset}. All surviving entry factors are
contained in the regular product and minimize at $\pi_0$. They
supply a seed normalized to $y_0$, even after deletions. A record
centre satisfying the root window belongs to $y_0+3\mathcal S$.
Classification directions are in $\mathcal S$ and the witness
displacements are in $\mathcal S$, so their query points lie in
$y_0+4\mathcal S$. For any positive record under the root cap,
restore the frozen entry factors to both endpoint distributions.
Their midpoint is in $y_0+3\mathcal S$ and the mean root reduced
cost is at most $2g_0$. The reflection inequality with $a=3,b=2$
places the half-difference in $8Q$. For ordinary clipping the
half-difference also belongs to the entry clip and the phase span;
therefore it is in $8\mathcal S$. The two endpoints belong to
$y_0+11\mathcal S$. This is a feasibility-and-cap argument,
not an argument that the record contains an integral choice.

For a lift use the identical reasoning after projecting to the
old rows. The new clip projects into twice the old clip: the
new signed departures project to old within-label differences.
Thus the projected endpoints are again in $y_0+11\mathcal S$.
The two ceiling inequalities of Lemma~\ref{lem:liftcap}, proved
by restoration and supporting prices, give source reduced cost
at most $2\mathsf B$ for each endpoint and at most $\mathsf B$
for the centre. The source references and restricted source
witnesses are within $16\mathcal S$ of the normalized anchor by
reflection on $X$. Consequently their difference from the
projected central witness average is within $32\mathcal S$.
For every centre, endpoint or seed the correcting mixture of
Section~\ref{sec:predict} is feasible: its desired projection differs
from $t_c$ by at most $\vartheta\cdot32\mathcal S=\gamma_c\mathcal S$,
while the witness hull contains $t_c+2\gamma_c\mathcal S$ (the
uniform average differs from $y_s-y_b$ by $o(1)\mathcal S$).
Its rounded cost and that of the mixture with weight $\vartheta$
of the point under consideration have the strict bounds stated
there. Applying the width inequality of Lemma~\ref{le:fib} in
both directions gives
\[
  |k-\beta w|\le (1+1/\vartheta)W_*.
\]
In particular this bound holds before deciding which lifted
records are positive. Apply the integral shear to this strip
and enlarge by one. The seed old projection is within $16\mathcal S$;
all other required old projections are within $11\mathcal S$.
The coordinates of a true $2$-spanner of $\mathcal S$ are bounded
in absolute value by twice the gauge. Thus even the seed lies
strictly inside the open coordinate parallelotope of radius 64.
All the statements also hold in the affine hull of a rank-deficient
product on intersecting the windows with that hull.

The array enumeration in Lemma~\ref{lem:affineoffset} includes
all affine-lattice tests. In the lift it needs only the bounded
number of integer levels in the displayed strip for each old
array point. A centre violating any positivity or affine-lattice
test is discarded; no geometric body is constructed for it.
For the surviving centres the true clipped bodies are inside
these same windows. This justifies using the stored cell lists
for all later inner-body and section computations. Finally the
private-body and translation counts of Lemma~\ref{lem:charge}
apply, since their projected private points are already within
$11\mathcal S$, independently of traversal. In particular the
proof order is reflection and strip, then packing size, then
cell enumeration, and not the reverse.
\end{proof}

\begin{theorem}[Geometric tracking and array bounds]\label{th:localclosed}
Under the stated starting kernel conditions, the prediction
construction produces its records, trial outcomes and child
packings with the local geometric guarantees of
Lemma~\ref{lem:prefix}. If the initial exact target is feasible,
the terminal references of one path differ from the same fixed
preferred optimum by at most $O_{d,\sigma}(h\ell^{R+18})$ labels.
All phases, not just this path, satisfy the array, rank and
lift bounds of Lemmas~\ref{lem:rankties} and~\ref{lem:charge}.
\end{theorem}
\begin{proof}
At the root obtain its cell list using the initial window, without
constructing any of its entry bodies first. Inductively, at an
anchor of a parent packing use the already constructed parent
cell list. Its certified window contains all true clipped endpoints
of that record by Lemma~\ref{lem:allwindows}. Construct the entry
inner body from this list, trim, and only then compute the phase
section spanner, directions and array. The entry and post-trim
spanner estimates are Lemmas~\ref{le:inner}--\ref{le:entry}.
For the next ordinary traversal the normalized seed and window
come from the just computed section. For a lifted traversal the
strip and old projection bounds come from the parent section
and the current source witnesses, before the traversal or
packing is undertaken. Thus the proof of the next cell bound
never presupposes a section constructed from that same traversal.
In positive rank the source witnesses, reserve and fibre lemmas
apply to the actually retained menus: the cheap-generator set
has $h$-fold sums in the phase array and the short-relation
invariant holds by Lemma~\ref{lem:rankties}. This supplies the
local trial decisions with at most the stated number of marks.
The width and index arguments give valid lift or restriction
choices, and all their children satisfy the containment and
array estimates irrespective of integral feasibility. The
per-pass source bound follows from the fixed grid and counter
bound; each trial uses $O(\log(2+s_{\rm act})+\log(2+\ell))$ tests.
Thus (iii) and (iv) of Lemma~\ref{lem:prefix} are available without
assuming that a particular path survives. Its clauses (i) and
(ii) are Lemma~\ref{lem:passclosure}. At the initial exact target,
a feasible optimum has strictly less cost than the chosen root
threshold and passes the affine-lattice test. The first-prefix
argument of Lemma~\ref{lem:prefix} now applies, including its
strict-exit and rank-zero alternatives. This proves the tracking
assertion for the same optimum throughout. The independent
array contraction and lift bound give the all-branch estimate
\eqref{eq:U}. The proof of this theorem concerns the geometric
invariants and combinatorial counts; the charge for implementing
all cost-expression and data-structure operations is separate.
\end{proof}

\subsection{Traversing the cells with the same objective}

\begin{lemma}[A walk with short price equations]\label{lem:walkproof}
One can obtain the required basic solutions, their supporting
prices and a walk visiting the terminal references with
$\Ot_{d,\sigma}(U)$ edits. The work on cells and their
products is $\Ot_{d,\sigma}(U^2)$ before charging the lengths
of the cost expressions.
\end{lemma}
\begin{proof}
Work in the affine hull of the product. For a price take the
convex hull of the minimizing choices on every copy and add
their images. The resulting polytope is a cell of the lower
subdivision, by the supporting inequality. Conversely every
feasible total belongs to such a cell by LP duality. Equivalently
these cells are projections of the lower faces of the convex
hull of the aggregate vector-cost pairs. The price equations
of Lemma~\ref{lem:rankties} show that each is an injective
affine image of a product of simplices. A full cell has
exactly $r'$ independent ties in product rank $r'$ and
only a bounded number of vertices and facets. All membership
tests reduce to solving those constant-size systems with
column data. Their solutions specify the masses, the LP value
and a basic optimum even on a boundary.

At a seed maintain trees of switches, keyed by their globally
perturbed cost differences, one tree per nonzero displacement.
There are $O_d(V)$ trees and a pivot change affects only
$O_d(V)$ switches. For a price $\mu$, let $d_w$ be the
least switch cost in bucket $w$. The pivots minimize exactly
when $\mu w\le d_w$ for all buckets. Starting from a feasible
price choose a direction $a$ perpendicular to the tight rows
and oriented to have positive pairing with some remaining
row. Such a choice exists until the rows span. The next step is
\[
            \min_{aw>0}(d_w-\mu w)/(aw).
\]
Its denominator uses only columns. It is positive and adds
an independent tie. Thus at most $r'$ steps reach a full
cell incident to the seed.

At a facet choose pivots among the surviving options. Keep the
$r'-1$ independent facet ties and move so that the deleted
option becomes strictly worse. The same minimum either is
empty, on a boundary of the aggregate polytope, or supplies
the adjacent cell. For the empty case, all departures have
nonpositive pairing with the direction, which exposes the
boundary facet. In the finite case the entering departure has
positive pairing while the deleted one has negative pairing,
and independence prevents two entrants. The cells therefore
meet on precisely that facet. Recompute each full price from
its own ties. Use as the canonical identifier the complete set of varying
labels with their complete tied-option sets, in the fixed
label and option order. Do not include an arbitrarily chosen
pivot. The full set of ties specifies the price on the span,
so this identifier is independent of the facet of entry. A full price determines all remaining
minimizers uniquely.

Intersect the open convex search window with the affine hull.
Visit full cells meeting it by depth-first search, recording
visited identifiers and undoing pivot changes on return.
Here is the connectivity argument with boundary cases. Work in the
relative affine space and suppose its positive dimension is $r'$.
A full cell meeting the open window has a relative-interior point
there. The intersection of the relative interior of the aggregate
polytope with that window is open and convex. Choose interior points
of any two such cells in this intersection. If $r'=1$, their open
interval crosses only cell endpoints. If $r'\ge2$, perturb the two
points within their open cells. The finite union of affine subspaces
containing the codimension-two faces can be avoided by a generic
segment between the perturbed points: for fixed first point outside
the finite union, the set of second points whose segment hits any
one of those subspaces lies in an affine space of dimension at most
$r'-1$. Its complement meets every open cell. The segment stays in
the convex window and passes from cell to cell only through relative
interiors of facets. The seed can be extended to an incident full
cell by the preceding price steps. In rank zero there is only one
point to test. Hence the graph of full cells meeting the open window
is connected, assuming that the computed window contains the seed
and the required points. The perturbation is only an existence
argument; the traversal itself uses exact adjacency tests. A full cell meeting the
open window meets it in an interior point by convexity.
The window conditions are a bounded number of short linear
inequalities. Maximize a common margin on the cell to test
strict feasibility. Rank zero requires one point test.

Here is the size count. In each visited full cell take the
average of $r'+1$ affinely independent vertices. It lies
in the interior, so no two cells use the same point. Distances
from the window belong to $r'$ times the difference body,
since at most $r'$ labels vary. The root window is the open
box of radii $(4T+2d+1)W_j$ about the target. It contains
the seed, which comes from the original split choices, and
all required endpoints. Counting coordinates of denominator
at most $d+1$ gives $\Ot_{d,\sigma}(Vh^d)$ cells.

In an ordinary scan the normalized seed is the anchor and
the open array parallelotope contains every required query
in the affine hull, by the $11\mathcal S $ estimate above. For a lift
use the same old window and the computed strip enlarged by
one on either side. The normalized seed and the clipped
endpoints are in it by the strip argument, and enlarging
for the cell averages adds at most $r'W_*/h$ per side by
the shear bound. In both cases the old projections of the
averages are in $y_0+(64R+1)\mathcal S $ and in $y_0+\Lambda_{\rm ph}/(r'+1)$.
Multiply offsets by $r'+1$ and apply the residue count in
Lemma~\ref{lem:charge}. At a lift each fixed old projection
has a bounded number of levels spaced by $1/(r'+1)$ or more.
Thus there are $O_{d,\sigma}(M_F)$ visits per traversal,
also for the last product after deletions. When testing
membership in an earlier body, use the stored cells of
that earlier traversal. An endpoint outside the stored
cells can be rejected since every genuinely admissible pair
is inside the window.

Only polylogarithmically many replays per phase are needed.
Attach each child to a cell of its anchor, group the children
by that cell, and extract all of them during one replay.
At most $r'$ pivots must be changed to obtain each basic
support. A lift starts at the source pivots restricted to
its own surviving labels. A frozen label keeps its genuine
choice in the walk until the traversal is undone. This
constructs one walk starting from the original baselines
with $\Ot(U)$ changes, independently of the size of the
menus visited at the changes.

For completeness, implementing this order does not require
reading all labels at every anchor. Test the entry span and
coordinate norm once per displacement, then read the initial
segment of that switch tree passing the entry reduced cost
test. Skip at most $r'$ fractional labels per tree. A pivot
minimizes at the anchor price, so the segment is sorted by
the desired test. Store a label with no surviving switch by
its pivot and maintain aggregate totals by subtraction.
For a fixed displacement at most $O_d(V)$ unedited baseline
labels supply a switch and at most one switch comes from
each edited label. Every post-trim displacement belongs to
the new array in offset coordinates. This proves the active
list bound $\Ot(U M_F)$ per prepared phase, including references
on nonsingleton labels. No implicit singleton contributes a
nonzero departure or needs marking. For a fixed phase, the active-list bound pays for producing those
lists once per pass (including discarded trial preparations); the
number of passes and sources is polylogarithmic. An individual pivot
change costs $\Ot(V)$ switch updates, since one label has at most one
option per original displacement. Store each update with its old
pointer and reverse it on return, paying the same amount. The bound
$\Ot(U)$ changes would then imply $\Ot(UV)\subseteq\Ot(U^2)$ for these
edits, and $\sum_F\Ot(U M_F)=\Ot(U^2)$ for initialization and scans.
The rollback schedule below supplies the representation and
sharing argument using the local geometric bounds of
Theorem~\ref{th:localclosed}.
In particular initializing every child from the full $O(V^2)$-item
kernel would not justify the claim.
\end{proof}

\smallhead{Accounting for queries and unsuccessful scans}
We give additional implementation details to distinguish two
types of work. An individual fractional value query can scan
a whole list of cells. A test between two candidate anchors
must be much cheaper.

First form the cell list of a packing, including for a lift.
For an ordinary pass enumerate the array, check the root
window, and only then evaluate $M(y)$. The required endpoints
lie within $4\mathcal S $ after normalization. If there is no containing
cell, the endpoint really is infeasible because it is inside
the search window. This also handles a drop in affine rank.
For a window test on a scaled body, first divide the
displacement by the scale. Check the original clip and
section equations before evaluating the two endpoints
in the stored entry traversal. An absent endpoint is a
valid reason to reject the test, since every admissible
pair was visited. No numerical approximation replaces a
strict comparison.

Over all phases and passes there are $\Ot(U)$ array
positions, counting the bounded number of levels per
projection for each lift and the polylogarithmic number of
source scans per phase. A position needs a bounded number
of value queries and clip tests per descriptor or source.
The number of descriptors per phase is polylogarithmic,
since each source adds at most one per pass and retaining
an old descriptor does not copy it. Scanning as many as
$\Ot(U)$ cells per query and using the short LP routine
on a clip of $O_d(V)$ generators costs $\Ot(U^2)$
before charging comparison lists.

In decreasing slack order, build the entry spanner once
when a new anchor is chosen. Compare other centres with
its stored coordinate box by a fixed-dimensional solve.
This costs only polylogarithmic work per ordered pair.
There are at most $\Ot(U^2)$ such pairs. The spanner
requires scans of the anchor's parent cell-vertex list and the
clip, not of its parent's list of all active options, and
not one such scan for every pair. The former list has
$\Ot(M_{\rm parent})$ entries; this distinction is needed
for the quadratic charge. Its two precisions are
chosen in the order of Lemmas~\ref{le:post} and~\ref{le:entry}.

Finally, an implicit singleton needs neither a copy in
each child nor a scan at a reset. Keep its aggregate
column and cost by subtracting the active and frozen
contributions from the complete pivot total. Its current
choice is the entry choice throughout that phase, so its
entry displacement, root reduced cost and departure label
are zero. A newly fixed singleton on a later pass can be
handled in the same way, retaining explicitly all labels
which were active at the start of the phase. For lift
initialization scan just those lists, shift the new
coordinates to the source pivots and keep the singleton
costs in the aggregate. Thus the traversal need not
materialize the entire kernel at every node.

\subsection{A rollback schedule for child tasks}\label{sec:rollback}
We make explicit the implementation consequence of the local cell,
array and entry guarantees. This is a conditional implication about
geometry, not a proof of those local guarantees.

\begin{lemma}[Composition of the local traversal bounds]\label{lem:rollback}
Suppose that every phase admits the cell enumeration, array bound,
entry list bound, seed and clipping guarantees stated in
Lemmas~\ref{lem:charge} and~\ref{lem:walkproof}, with their stated
local cost tests. Suppose also that the trial and continuation tests
are determined by the current phase and its cells, independently of
any subsequent answer from a child. Then there is a uniform traversal
schedule with $\Ot(U)$ total edits and cost gates, $\Ot(U^2)$ total
local cell, switch and list operations, apart from the stated short
LP, reserve and comparison-list charges. In particular a child can
be initialized without a scan of all the original kernel labels.
\end{lemma}
\begin{proof}
Maintain a persistent binary tree indexed by the original labels.
Its leaves store the current option. A change of one option changes
only logarithmically many tree nodes. Maintain separately one gate
for the total relative cost, with two additions or subtractions per
edit. The coordinates and tag sums of that assignment are short.
A snapshot uses a root identifier and the current gate pointer. At
a basic fractional solution at most $R$ labels differ from an
integral pivot assignment; store their weights in the mixture and
their option identifiers explicitly. A query reads the snapshot
and these boundedly many modifications, without writing a new
complete assignment. Cost evaluation uses the saved gate and the
modified atoms. In particular a read-only cell query is not an edit.

\smallhead{Phase entry}
In the active switch dictionary of the parent there are $O_d(V)$
original nonzero displacement keys. Test the entry span and the
geometric norm once per key. A remaining key can produce a prefix
of its ordered switches under the entry price test. Skip the at most
$R$ split labels. Collect the identifiers of the surviving options
and the corresponding minimizing references, coalescing equal
identifiers. The latter reference is obtained by a point query in
the current snapshot. A label with no surviving nonzero switch
has a fixed reference for the entire new product. There is no need
to list it in the new switch dictionary. By the injectivity of
working images of original differences, every key produced here
is represented by a point in the new phase array in offset coordinates.
At most $O_d(V)$ unedited baseline labels and at most $\Ot(U)$
edited labels contribute a switch to each key, by the kernel
property and the edit bound for the traversal. As a result the
work is $\Ot(V+UM_F)$, including the references on nonsingleton labels.
For this size estimate one may use the planned upper bound on the
number of edits, proved from the cell visits below, rather than an
estimate obtained from the construction of the lists themselves.

\smallhead{Local storage}
Store a separate switch dictionary for the new active product.
Suspend the parent's dictionary. Within a phase, delete a newly
frozen label from its active lists; this does not change the pivot
assignment. Ancestors are never copied. For an auxiliary coordinate
trial construct a temporary dictionary by one scan of the current
active list, using the new coordinates of departures from the
source pivots. Discard it on rejecting the trial. A committed lift
can initialize its dictionary the same way, without scanning
implicit singletons. The number of trials and sources in a phase
is polylogarithmic. An implicit singleton has zero entry displacement
and zero entry reduced cost. For short column aggregates a scan of
active and frozen labels is permitted, but do not form the analogous
active-cost sum. Evaluate the full outside cost from the complete
pivot gate by subtracting only frozen contributions in the specified
snapshot, with bounded fractional corrections. In the rounded
source-relative programs the implicit singleton contributes zero.
Lemma~\ref{lem:outsidegate} gives the versioned cost formula.

\smallhead{Planning followed by replay}
For a fixed regular product and search window, first traverse its
cell adjacency graph, storing the complete canonical identifier,
the vertices, a snapshot and the at most $R$ varying labels of each
visited cell. Complete all read-only planning of query points,
anchor packings, trials and child tasks that use this cell list.
Store child tasks indexed by the identifier of their anchor cell.
There is no need to change the current assignment to do these
queries. For every pass traverse the same graph again, following
the stored adjacency information; execute each child task when
its anchor cell is visited. From the current pivots at most $R$
changes select the required reference in that cell. Execute the
child, undo its edits and restore the anchor pivots before resuming
the traversal. If several tasks have the same cell identifier,
process them in a fixed order. Group lifted tasks by source before
the replay, and apply the same procedure to their lifted search
windows. When a pass changes the frozen set, finish the earlier
replays before preparing the next product. The stated independence
of the local tests from child answers is what permits this order.
This schedule never jumps between arbitrary complete snapshots:
such a jump might otherwise require a linear number of additional
edits for each child task.

\smallhead{Charging}
For one traversal a visited cell and each of its boundedly many
facet attempts use a bounded number of pivot changes, including
undo operations on a failed or already visited attempt. Each child
task needs a bounded number of changes before and after the
child's own traversal. Thus the number of edits in a phase,
excluding descendant traversals but including these entry and exit
changes, is $\Ot(M_F)$ plus $O(R)$ per immediate child. Every child
has array size at least one. Summing over phases, and using the
polylogarithmic replay and source bounds, gives $\Ot(U)$ edits.
Each changes at most $O_d(V)$ switch records. The total switch
work is at most $\Ot(UV)\subseteq\Ot(U^2)$. The total initialization
and active list scans are bounded by
\[
 \Ot\!\left(\sum_F(V+UM_F)\right)=\Ot(U^2),
\]
since $\sum_F M_F\le U$ and $V\le U$ after increasing the root
charge if necessary. Read-only queries of a cell list need at
most $\Ot(U)$ work each and there are $\Ot(U)$ such queries;
a pairwise packing test uses just the stored spanner. Construct
a spanner once per chosen anchor from the corresponding parent
cell-vertex list, not once per pair. Its list sizes sum to at
most $\Ot(U^2)$ over all queries. The short LP and trial charges
are handled separately by Lemma~\ref{lem:heightcomplete}.
These are bounds for every task, including those not containing
the preferred optimum. The implementation therefore does not
need access to the tracked optimum to use the schedule.
\end{proof}

\subsection{No numerical search over a profit range}

\begin{lemma}[Heights and uniform work]\label{lem:heightcomplete}
On the locally indexed kernel, each profit-dependent operation
of prediction and one-row pricing can be implemented by a gate
or a sign test as in Section~\ref{sec:integer}. After clearing
a positive common denominator separately for each test, the
coefficient norm and absolute offset are bounded by
$2^{\log^{O_{d,\sigma}(1)}(2+W)}$. The bound on comparison
work is uniform over all integer cost vectors.
\end{lemma}
\begin{proof}
We separate the construction into four kinds of operations.

\smallhead{Purely geometric data}
An old working coordinate is retained literally in a lift.
The rounded shear of Lemma~\ref{lem:rankties} bounds the new
coordinates. Targets arise from sums of at most $O_d(V^2)$
such columns and translations, or from the bounded clips.
The sum of the fractional factors removed at a centre is
integral, since the total and the remaining factors are
integral. Keep equations of a section by a basis of the
surviving integer differences in the original working rows.
This avoids repeated projection of rational section equations.
Similarly keep the original clip generators until a lift.
All these data have $O_{d,\sigma}(\log(2+W))$ bits.

For a prescribed positive record use the two separate
approximations of Section~\ref{sec:geometry}. The section
spanner height is bounded first with $Q=100k$ and integer
equations of the span, for every possible surviving subset.
Source targets use this spanner and fixed rational factors.
Determinants of basic systems then bound the denominators of
source means. Hence the larger entry value of $Q$ uses only
column bounds. In particular no spanner depends on an
estimate of its own eventual precision. For the fibre the
additional row has denominator $1000p'$ and numerator at
most $\lceil2000p'/\tau\rceil$. Support on the difference
body uses two independent copies. A bounded interval is a
two-option simplex and a bounded slack handles an inequality.
All row denominators are common within a row. There are a
fixed number of aggregate rows. Thus the rational product
LP algorithm of Lemma~\ref{lem:shortlp} applies in nearly
linear time in the number of listed columns up to logarithms.
The fixed-rank spanner, normal form and reduced-basis operations
then use short data. Their results are local to the current
test, apart from the bounded sheared row or a stored window.
In particular a basis reduction is never performed on an
input containing an unrounded profit.

\smallhead{Comparisons with costs}
Use $c^g$ for all costs in the geometry. A difference of
adjusted costs involves a single price and two options.
A full-cell price solves a system on at most $R$ ties,
and evaluating a cell at any queried rational target uses
at most $R$ varying factors. In reaching a first cell,
each step uses a quotient by a rational column expression
of known sign, as in Lemma~\ref{lem:walkproof}. In computing
$\mathcal S ^-$, first compare $r_j$ with $2Dg$, then compare
$1000r_j$ with $kg$ for integer $k$ between zero and $2000D$.
In a trial use $1000p'\bar c_i\le k\mathsf B $.
For the original marks compare a root cost with a rational
multiple of $g_0$ separately from the coordinate tests.
Thus maxima defining marks never require comparison of two
quotients with different profit-dependent denominators.
The extra stability marks use only short rational coordinates.
All tests of true windows use sums of two LP values at fixed
rational endpoints. When sorting the trial values, compare
two dyadic multiples directly. The search bisects indices
and never rounds a cost to an absolute precision. In all these
operations a branch-dependent rational is fixed before the
corresponding sign test is formed.

\smallhead{Accumulation over the recursion}
Store pivot and leaf totals as integer gates on unscaled
relative costs with separate sums of tags. A path in the
walk can have many edits, but at every edit the total is a
sum on an actual assignment. The all-path bound on the number
of frozen labels is proved in Lemma~\ref{lem:outsidegate}. Its expanded coefficient norm
is therefore at most twice the number of labels, up to a
constant for the temporary update. In particular no product
of denominators is formed along the walk. A price, an LP
value or a sum of adjusted minima at a minimizing pivot
uses one such total when needed and a bounded number of
local price expressions. Subtracting frozen terms adds
$\Ot(h)$ atoms with integer coefficients. Restricting a price
to a smaller span is a linear map on a bounded number of
rows. Use the inherited price on the ambient rows whenever
possible.

The following list specifies which previous
budget can enter a new one. The initial bound is formed from
one attaining cost. For the real simulation always use
$(p+1)(1+M)$ and treat the unit as the secondary coordinate
$(0,1)$, including when $M$ has vanishing primary coordinate. A root slack subtracts one LP value
from an inherited cap. The descriptor scan chooses either
the root cap or one descriptor allowance plus its plane.
At a reset the maximum chooses one of these caps minus
the new plane. A terminal cap chooses the root cap or one
endpoint mean. A trial endpoint is either the preceding
maximum, one endpoint mean minus the new plane, or one
scaled reduced cost. The lift takes the smaller of two caps.
Consequently after resolving an extremum there is at most
one inherited budget in its value. Full prices are recomputed
from independent ties, so a price does not carry an earlier
budget. The number of successive passes and phases on any
path is polylogarithmic by Lemma~\ref{lem:charge}.
All fixed thresholds can be chosen rational, by taking
smaller positive margins or larger upper bounds where needed.

In particular, if $b_s$ bounds the short heights in one local
operation and $s$ bounds the polylogarithmic number of levels,
each chosen budget is a sum of $O(s)$ local lists, each
with $\Ot(h)$ terms. Each list has a bounded number of
common scales, even for the frozen summands. Taking the
product of the local denominators along this description
uses $O((s+1)^2 b_s)$ bits up to a fixed rank factor, since
a scale may itself pass through at most $O(s)$ linear maps.
The same bound with an extra $O(\log(2+V))$ bits controls
the cleared numerator norm by the triangle inequality.
A comparison combines a bounded number of these descriptions.
Pricing uses at most $q$ leaf totals and switches with a
common integer multiplier. Its lexicographic decisions use
only indices once a tie is detected. This proves the claimed
height bound, including the offset for the unit constant.

\smallhead{Work}
The cell lists have total length $\Ot(U)$, and each required
short support problem on them costs nearly linear work in
its list and the clip size. Testing all pairs for packing
costs $\Ot(U^2)$. The marks and the trial lists scan only
active labels, with total size $\Ot(U^2)$ over all phases
by Lemma~\ref{lem:walkproof}. For each trial, the auxiliary
coordinate construction uses $\Ot(h M_F^2)$ work per
attempt by Lemma~\ref{lem:oursbox}. The short sums being
counted all lie in the phase array in offset coordinates
since $h\nu<1$. There are $\Ot(h)$ generator selections and
tests per trial including restarts, by Lemma~\ref{le:robust}.
A single selection or test uses at most
$\Ot(hM_F^2+p_{\rm act})$ work by direct sum lists and
scans. There are only polylogarithmically many trials per
phase. Using $\sum M_F^2\le U^2$, even the conservative
charge $\Ot(h^4U^2)$ covers the sign lists and these operations.
This exponent on $h$ is independent of the auxiliary rank.
The only effects of that rank elsewhere are constants and
powers of logarithms. By \eqref{eq:U} the work is at most
$\Ot(V^{2+(6d+4)\sigma})$ since $h=O(V^\sigma)$.
All bounds here count short operations or terms of sign lists,
independently of the magnitudes of the integer costs.
\end{proof}

\subsection{The cost ledger for generated products}\label{sec:ledgerclosure}
There is a subtle distinction between a short aggregate of integer
columns and a sum of arbitrary costs. Expanding the latter over
all active labels, or building a new cost gate for every active
label at each child, would not establish the required bounds. We
avoid both operations. The following lemma spells out the cost
representation, including old descriptors and fractional factors.

\begin{lemma}[Versioned outside totals]\label{lem:outsidegate}
For each stored cell, anchor or descriptor, keep its pivot snapshot
and the frozen-set version to which its value refers. All LP
values, supporting planes and individual reduced costs in the
geometric algorithm have representations with one complete pivot
gate per local value, $O_R(1)$ tie or fractional corrections and
$\Ot_{d,\sigma}(h)$ frozen-label atom terms. The geometry never
requires a gate for the cost of the active or implicit-singleton
labels separately. The bound holds on infeasible and rejected
branches as well as on the tracked path.
\end{lemma}
\begin{proof}
First bound the number of transfers on \emph{every} path. The
ordinary contraction and determinant decrease bound every path by
$O_{d,\sigma}(\ell)$ phases. The algorithm imposes $O(\ell^8)$ passes
per phase, with $O(\ell^R)$ sources in a pass and $O(\ell)$ tested
allowances per source. Entry marks, reserve marks, stability marks
and each transfer $X$ have size $O(\mathsf K)$ regardless of any
exception set: the bounds in Lemmas~\ref{le:entry}, \ref{le:robust},
\ref{le:stability} and~\ref{lem:resets} use only the source and
fractional endpoint estimates. In particular the reflection bound
for a set of at most $T$ indices never assumes the existence of
an integral padding. The first-violation count for these marking
bounds works on each actual source. Counting all marks, even with
multiplicity, gives $O_{d,\sigma}(h\ell^{R+18})$ possible transfers
on any path, and the $O(R)$ entry split labels per phase do not
change this bound. This all-path estimate is needed for the work
analysis and is not deduced from the tracking theorem for a feasible
instance.

Let $b^s$ be a complete pivot tuple at a stored snapshot $s$.
Store its gate $C_s=\sum_i c_i(b_i^s)$ on relative, unperturbed
costs, with a separate sum of the common tags. The initial gate
is zero. A pivot edit changes it by two atom operations; an undo
can restore its earlier pointer. If the intended product excludes
$F$, its outside pivot cost is exactly
\[
        C_s-\sum_{i\in F}c_i(b_i^s).
\]
To read the excluded option, query label $i$ in snapshot $s$,
not in the current mutable tuple. The frozen set has size
$\Ot(h)$ by the preceding count. Subtracting these terms is a
comparison-list operation; it need not create any gate. If a
cell vertex or basic fractional solution differs from the pivot
on at most $R$ labels, add only their boundedly many atom terms
with the basic masses. This formula includes the implicit
singletons automatically. It is also valid for an old descriptor
on restricting it to a smaller product: query its original
minimizing choices at the newly frozen labels in the old snapshot.
No iteration over all surviving labels is needed.

For the root supporting plane after freezing, use the stored
entry basic solution and subtract its own frozen contributions
instead. In particular if a label was fractional at entry, its
term is the recorded mean, not the current choice on that label.
At most $R$ factors per entry are fractional. These terms account
for the precise difference between the root-cost restoration
formula and the descriptor-cost subtraction formula. A cell list
used later for an entry-body test retains its original product
version, even after the mutable traversal freezes more labels.
An LP value from this list is evaluated in that version.

For a reduced cost on a label, use
$c_i(a)-c_i(b_i)-\pi(v_i(a)-v_i(b_i))$ at the appropriate
minimizing reference. This contains no aggregate sum. For a
supporting plane at a reference tuple $b$, use the outside gate
and $\pi(y-\sum_i v_i(b_i))$. The column sum is maintained using
short integer or rational arithmetic; short aggregates of active
columns may be formed by a scan of the active list. When lifting,
use source-relative columns, zero on implicit singletons, and
initialize their new short aggregate by a scan of the active
list. Cost gates stay in the original options and costs and are
unchanged by any coordinate transformation.

In the reserve and rounded fibre programs the only costs are
source reduced costs, rounded to the common short mesh. Implicit
singletons have zero departure and zero reduced cost; they are
omitted from these programs. Their absolute cost is never needed
for a separate active-cost aggregate. In the exact LP queries the
complete gate already includes them. Thus no branch of the
algorithm builds a fresh sum of the costs of all active labels.
All the local cost expressions use the claimed number of terms.
\end{proof}

\begin{lemma}[Uniform local list construction]\label{lem:listclosure}
The local geometric queries, comparisons and recursive budget
updates can be performed with the list and height charges of
Lemma~\ref{lem:heightcomplete}. Their total short work and
comparison-list work are $\Ot_{d,\sigma}(h^4 U^2)$, with
$\Ot_{d,\sigma}(U)$ gates and edits, using the cell and array
bounds of Theorem~\ref{th:localclosed}.
\end{lemma}
\begin{proof}
We detail the operations needed for the bound, rather than charge
an arbitrary LP solver on an unrounded profit objective.

\smallhead{Preparation of a product}
Keep switch buckets indexed by the original displacement. The
working displacement is identical for all occurrences of such
an index by the short-relation invariant. In a replay at a parent
anchor the pivot minimizes at its supporting price (up to the
bounded fractional factors, which are removed). A switch test
for the trim first checks the entry coordinate norm once per
bucket. The reduced-cost threshold within that bucket is a prefix
in the cost-difference order; the price times the displacement
is common to the bucket. Skip just the bounded number of split
labels. Take the prefixes using balanced search trees and list
only the output items. The entry reference of each nontrivial
remaining menu is read by one snapshot lookup. All other menus
become implicit singletons. The bound on the number of retrieved
items is $\Ot(U M_F)$: every nonzero surviving difference belongs
to the new array in offset coordinates, and each original bucket
has $O(V)$ labels from the initial baselines plus at most one
item per edited label. The upper bound on the number of edits
follows from cell visits and child tasks without using this
retrieval bound; thus this estimate is not a self-referential
algorithm for producing the list. A new phase initializes only
its retrieved list and $O(V)$ bucket headers. For a pass after
freezing, compute the lattice of the surviving differences by
fixed-rank integer elimination on its active list. The generating
set can be taken from departures at a fixed pivot. Remove frozen
labels from the bucket lists. In a lift construct the cheap new
product by a scan of the current list, shift to the source pivots
and initialize the short new coordinates there. Only when a
trial is committed is its lifted cell list generated. All passes,
sources and trials within a phase are polylogarithmically many.

\smallhead{Planning, replays and queries}
The first traversal of a product stores its cell identifiers,
vertices, price systems and snapshots. Each centre or endpoint
query in its window finds a containing cell by short coordinate
arithmetic on this list. Its value uses the formula of
Lemma~\ref{lem:outsidegate}. An absent point in the window is
infeasible, by Lemma~\ref{lem:walkproof}. In packing a set of
records, compute the entry spanner for a selected anchor from
its parent \emph{cell-vertex list and clip}. This does not require
the entire parent option list. Pairwise assignment tests use
only these spanners and short coordinates. The section calculation
requires the post-trim span; compute it at the selected anchor
using the prefix retrieval just described, then solve the short
section problems in the parent cell-vertex list. The denominator
choices are in the order of Lemma~\ref{le:post}; no forward
knowledge of the selected span is required for the uniform
height bound.

A source can read its reference tuple and its bounded number of
witnesses by point lookups while scanning its current active
list. The coordinates and costs of all relevant choices follow
from the saved snapshots. Its reserve and width trials use the
rounded data only; the true cost tests use the gate lists. Thus
planning does not require moving the full pivot tuple to each
queried source or future anchor. After recording the child tasks,
execute them during a replay of the cell traversal, at their
specified anchor or source cell. A bounded number of changes
within the cell suffices to realize the specified minimizing
pivot. Restore it after each child. Complete the replays for the
current product before changing the frozen set of its next pass.
For a lift first attach the lifted traversal at a source cell,
then replay its own cells to attach its packed children. These
orders are possible because all tests and choices of children
depend only on the current product, not on any optimization
answer returned by a descendant. This is exactly the schedule
of Lemma~\ref{lem:rollback}, with the local window and array
hypotheses established in Theorem~\ref{th:localclosed}.

There are $\Ot(U)$ total visited cells, array positions, child
tasks and geometric LP value queries before scans of their cell lists,
including replays, failed adjacency attempts, multiple descriptors
and unsuccessful trials. A query costing a whole cell list has
cost $\Ot(U)$ before charging list lengths. Pairwise packing
tests use fixed-dimensional coordinates. Each anchor support
problem scans a parent cell list and its inherited clip of
$O_d(V)$ generators, not an active-option list. Short LP support
therefore costs $\Ot(U^2)$ over all these tasks. The retrieval
and active list scans total $\Ot(\sum_F(V+UM_F))=\Ot(U^2)$.
Each pivot update affects at most $O_d(V)$ switch entries and
there are $\Ot(U)$ such updates. Include the $O(V^2)$ initial
options, which is within $O(U^2)$. No traversal gate is created
for a read-only query.

\smallhead{Reserve and trial work}
For each trial the entire set of $h$-fold signed departures
lies in the phase array in offset coordinates ($h\nu<1$).
Consequently the shortest-sum dictionaries and the auxiliary
coordinate construction of Lemma~\ref{lem:oursbox} cost
$\Ot(hM_F^2)$ for each attempted construction. A test and choice
of a generator set in Lemma~\ref{le:robust} costs at most
$\Ot(hM_F^2+p_{\rm act})$, grouping equal departures in the active
list first. There are $\Ot(h)$ such tests and choices including
all restarts of that trial. Marking and generating the dyadic
trial list scan the current active options, with only
polylogarithmically many entries per option. The stability and
width support problems have a fixed number of aggregate rows
and short rounded coefficients, so Lemma~\ref{lem:shortlp}
charges them nearly linearly in the active list up to logarithms.
Including all sources and trials, the purely short operations
in this paragraph are $\Ot(h^2U^2)$ by summing $M_F^2$ and
$p_{\rm act}$ over phases. This includes preparations for
uncommitted outcomes. It does not construct an actual reserve
for every exceptional set; the reserve is only an existence
argument, and only its common designated sets are constructed.

\smallhead{Comparison heights and list lengths}
The only long input numbers enter via original cost atoms.
All full prices solve independent systems of at most $R$ tie
rows, whose right sides are differences of two atoms. Their
inverse matrices are functions of short working columns. A price
at an intermediate facet uses a finite number of rational
updates of such expressions and is recomputed at the next full
cell; it does not accumulate a denominator per cell visit.
All basic masses and section coordinates are short by the
geometric height argument of Lemma~\ref{lem:heightcomplete}.
The width price is computed in the short rounded fibre LP,
not at the original profits. In computing the inner and fibre
rows every ratio with a profit-dependent denominator is replaced
by its indicated binary search of linear inequalities. In
particular neither the original marking nor the comparison of
trial endpoints ever multiplies two long cost expressions.

Every local value uses the versioned cost expression of
Lemma~\ref{lem:outsidegate}. Its frozen terms have common
short scales; fractional factors use at most $R$ additional
short masses for each entry along a path. Resolving a minimum
or maximum keeps a pointer to a single attaining expression.
For a root cap, $g_0=A_0-f(y_0)$ contains just one inherited
cap; for a descriptor cap or its reset there is similarly at
most one inherited allowance. The terminal mean and the
rounded trial breakpoints introduce only local values. Thus
an expression chosen by a cap or allowance update has a chain
of at most polylogarithmically many inherited budgets, each
adding a bounded number of local lists. Each local list uses
$\Ot(h)$ atoms/gates and a bounded number of common scales,
plus the bounded number of fractional masses per level. Each
scale can undergo only polylogarithmically many rational
transformations along the chain. Consequently the product of
all different local scale denominators has polylogarithmic
bit length, even though it scales $\Ot(h)$ entries at once.
One can retain this list and explicitly form the common
positive denominator for each comparison. Multiplying the
short coefficients and accumulating the cleared offset costs
$\Ot(h)$ short operations per test. No denominator is formed
by multiplying a distinct factor once for each active label.
The expanded coefficient norm is bounded by the cleared scale
bound times a polynomial in $W$ and the list length, since
each complete pivot gate is the relative cost of one actual
assignment. The secondary tag sum also has polylogarithmic
length, independently of the depth of its gate tree.

This proves the list and height assertions uniformly, not just
for comparisons on the selected optimum's path. Combining the
$\Ot(U^2)$ local query charges, $\Ot(h^2U^2)$ short reserve work
and the comparison-list charges gives the conservative bound
$\Ot(h^4U^2)$. The gate count is $\Ot(U)$ from the replay
schedule and the fact that outside-cost evaluation does not
construct new gates. The exponent on $h$ is absolute; the rank
and number of aggregate rows affect only constants and powers
of logarithms in short arithmetic.
\end{proof}

\section{Proof of the class-dependent bounds}\label{sec:old}
This appendix gives a proof of the one-capacity results used in
Section~\ref{sec:combine}. Corollary~\ref{co:jpterms} gives both estimates needed in the small-class regime of Conditional Theorem~\ref{th:envelope}. We follow the grouping and regrouping
ideas of Jansen and Pirotton~\cite{jp}, using the signing lemma
already proved in Section~\ref{sec:split}. The earlier paper is cited for attribution. No step relies on an unpublished manuscript of the group.

\smallhead{Scope of this supplementary proof}
We give the necessary core proof for $m\le2W$ (or $m\le2P$ after
exchanging the ranges). For larger class counts the relevant
class-dependent term is no smaller than the proposed $R^2$ term in
the combined minimum. The full expander proof establishing the
previous algorithm independently in that regime is separated into the
supporting technical note. No step of the conditional envelope proof
requires it. Throughout this appendix logarithms are binary, and $\Ot$
hides powers of $\log(2W)$ in the one-capacity application.

\begin{theorem}[Dependence on the class count]\label{th:jpbound}
Let the weights be integral, $W\ge1$, $m\le2W$ and $k=m$.
Suppose that two nondecreasing arrays on integer intervals of
length at most $N$ admit deterministic witnessed max-plus
convolution in $O(N^\rho V^\phi)$ operations for $1\le\rho\le2$
and $\phi\ge0$. In the integral case $V\ge1$ bounds the span
of each array, meaning its largest value minus its smallest.
In the real case assume $\phi=0$ and omit all span factors.
For every fixed $a>0$, one capacity can be solved with a witness in
\[
 O_a(n)+\widetilde O_a(k^{1+a+\lambda}W^\rho P^\phi),
 \qquad \lambda=\max\{0,\rho/2+\phi-1\}.
\]
Here the integral case assumes $P\ge1$. Constants may depend on
the fixed oracle exponents. The input scan is linear.
\end{theorem}

We first prove the two operations behind this theorem. One controls
signed sums and the other controls the number of changed classes.
The order matters. A bound on the number of changes alone would
allow all positive changes to occur in the same subtree.

\subsection{Regrouping by the indices of optimal splits}
For an array $f$ supported on an integer interval $I$ we use
$-\infty$ off $I$. A missing entry is represented by a flag.
The convolution of two such arrays has support $I+J$ if their
supports are $I,J$. If both are nondecreasing, so is the result.
Indeed, in an attaining pair below the last possible total, one
index can still be increased. Restricting to an interval preserves
this property. We represent an empty support separately.

\begin{lemma}[A window of a convolution]\label{lem:jpwindow}
Let $z$ arrays be supported in $[-U,U]$, $U\ge1$, and let
$0\le D\le U$. Under the oracle hypothesis of
Theorem~\ref{th:jpbound}, assume that the arrays are nondecreasing
on their interval supports. In the integral case assume that
their finite entries lie in $[-V_0,V_0]$, $V_0\ge1$.
For any fixed $a>0$ the convolution on $[-D,D]$, with witnesses,
takes
\[
 \widetilde O_a(z^{1+\lambda+a}U^\rho V_0^\phi)
\]
operations, hiding powers of $\log(2zU)$. For $\rho=2,\phi=0$
the same statement holds on arbitrary sparse supports by
direct pair enumeration, with no monotonicity assumption.
\end{lemma}
\begin{proof}
Pad to the next power of two by arrays supported only at zero
with value zero. This increases $z$ by less than a factor two
unless it was already a power of two. Handle $z=1$ directly.
Choose a fixed rational $0<\alpha\le\min\{1,a\}$ and put
$q=2^{\lceil\alpha\log z\rceil}$. Thus $2\le q\le z$.

\smallhead{What a stored array certifies}
A unit represents a disjoint group of original arrays. Its index
is a sum of their indices. Every finite entry stores a value and
a witness attaining that value. Initially each unit is one array.
For each target $t\in[-D,D]$ of finite optimum we maintain
the existence of one entry per unit whose indices sum to $t$
and whose values sum to that optimum. Different targets may
use different witnesses. We need no knowledge of these witnesses
to construct the next partition.

\smallhead{An exact split of the number of units}
Suppose $p>q$ units are in a node, $p$ a power of two, with
indices in $[-r,r]$. Divide them arbitrarily into blocks of $q$.
Within each block compute the full convolution by a balanced
binary tree. For each finite total $t$ recover one maximizing
tuple $(i_1(t),\ldots,i_q(t))$ by following the split pointers.
Pair consecutive units and form one row per total,
\[
       (i_1-i_2,i_3-i_4,\ldots,i_{q-1}-i_q).
\]
Its norm is at most $r\sqrt{2q}$. Apply Lemma~\ref{le:sparse}
to these at most $2qr+1$ rows, using the row normalization
given there. In a pair send the first unit left for a positive
sign and right for a negative sign. Send its partner to the
other child. For every stored tuple the two child sums in this
block differ by at most
\[
         E=C r\lceil\sqrt q\rceil\lceil\log(2qr+2)\rceil
\]
for a sufficiently large absolute integer $C$. Alternatively
take the maximum attained absolute discrepancy over the blocks,
which is computable from their rows and satisfies this bound.

Consider any maintained optimum. Within each block replace its
entries by the stored tuple for their sum. This preserves that
sum and cannot decrease the value. Every tuple expands to
original entries, so a strict increase would contradict
optimality. Thus, for a node whose total has magnitude at most
$A$, each child has $p/2$ units and a total of magnitude at most
\[
                     \tfrac12(A+(p/q)E).
\]
These replacements preserve the totals of all ancestors. They
are an existence argument, so the same split serves all targets.

\smallhead{One round}
Let $p_0$ be the current number of units. Starting with $A=D$,
repeat the split separately in the two children until each
node has $q$ units. The block convolutions used to choose the
splits are temporary. At depth $j$, the bound on a node is
$D/2^j+j p_0 E/(2^j q)$. This follows by inserting the preceding depth's
bound in the recurrence. At depth $\beta=\log(p_0/q)$
we therefore compute the convolution of each final block and
keep the interval of radius $\min\{qr,D+\beta E\}$, rounded
outward to integers. This gives one new unit per block.
The replacements just proved ensure that no requested optimum
is lost. When at most $q$ units remain, take their full product
and read the requested entries.

\smallhead{Costs of all rounds}
At the beginning of a round each unit represents $\nu$ original
arrays, initially $\nu=1$. Each completed regrouping multiplies
$\nu$ by $q$. There are at most $\lceil1/\alpha\rceil$ rounds.
Keep the radius bound at least $U$. Since it never exceeds
$\nu U$, the logarithms in $E$ are $O(\log(2zU))$.
The next radius is at most $O(r\sqrt q\log^2(2zU))$.
Induction over the bounded number of rounds gives
$r=\widetilde O_a(U\sqrt\nu)$.

For a block of $s\le q$ units, each merging level with groups
of size $b=2,4,\ldots,s$ uses $s/b$ products of length
$O(br)$ and span $O(b\nu V_0)$. Thus the total per block is
$\widetilde O(s^{\rho+\phi}r^\rho(\nu V_0)^\phi)$,
since $\rho+\phi\ge1$. With $z/(s\nu)$ blocks on a level
of the splitting procedure this is at most
\[
 \widetilde O_a\left(
 z U^\rho V_0^\phi s^{\rho/2}
 (s\nu)^{\rho/2+\phi-1}\right)
 \le \widetilde O_a(z^{1+a+\lambda}U^\rho V_0^\phi).
\]
Here $s^{\rho/2}\le q\le 2z^\alpha$ and $s\nu\le z$.
Recovering the tuples and signing their rows costs
$\widetilde O(q^2r)$ per temporary block, hence
$\widetilde O_a(zqU/\sqrt\nu)$ per level.
There are at most $\log z$ levels per round. Expanding one
final witness per requested finite entry takes $O(zU)$ time
over all outputs. This proves the claimed bound.
\end{proof}

\subsection{A reference selection and small changes}
Subtract class weight minima and adjust the capacity $c$.
Check feasibility and discard dominated items by weight sorting
and a scan, keeping identifiers. If the most profitable choices
fit, return them. Otherwise use the upper hulls of
Section~\ref{sec:linear} without slack classes. Stop immediately
before the first edge which would exceed the capacity, in
decreasing slope order. The threshold selection of that section
suffices, since only the tied edges need a fixed scan order.
If capacity is filled exactly the supported selection is optimal.
Otherwise the resulting selection $g$ and residual $D=c-w(g)$
satisfy
\[
 0\le D<W,\qquad
 p(x)-p(g)\le\mu(w(x)-w(g))\quad\text{for every selection }x,
\]
where $\mu>0$ is the skipped slope. Indeed the skipped length
exceeds $D$ and each chosen option maximizes $p-\mu w$ on its
class. The scan takes $O(n+W)$ operations.

A change replaces one item of $g$. Write $d$ for its signed
weight difference and $v$ for its profit difference.
A change set uses at most one change per class. Its total
weight and profit differences are denoted by $d(Y)$ and $v(Y)$.
Choose an optimum with the fewest changes. It has
$0\le d(Y)\le D$, since $g$ is feasible and $\mu>0$.
A nonempty zero-weight subset would have nonpositive profit
by the supporting inequality. Reverting that subset contradicts
optimality or minimality. The prefix argument in
Section~\ref{sec:linear} gives $|Y|\le k$.

For each nonzero displacement keep the $k$ changes of highest
profit or all if fewer exist. There is only one candidate per
class at that displacement. If an optimal change is discarded,
at most $k-1$ of the kept candidates use another changed class.
Use a free one instead, restoring the discarded class to $g$.
Iteration yields an optimum with at most $k$ retained changes.
Selection in each displacement list costs $O(n+W)$ in total.
There are now at most $2Wk$ changes and at most that many active
classes. Give these classes consecutive identifiers. All later
logarithms therefore involve $W$, even if the original input
contained many more classes.

\subsection{One pool per class}\label{sec:jppool}
We need only $m\le2W$ here. Make each active class a pool with at most
one change. For each integer budget $t\in[-W,W]$, take the maximum gain
of the reference (if feasible at this budget) and all retained changes
of that class whose displacement is at most $t$. A prefix maximum on
the displacement-sorted options computes this nondecreasing array,
with one witness per finite entry, in $O(W)$ work per class. Its finite
values lie in $[-P,P]$ when the profits are integral. No expander,
randomness or change-count table is required. There are at most $m$
arrays and their total size is $O(mW)$.

\begin{proof}[Proof of Theorem~\ref{th:jpbound} for $m\le2W$]
Use the reference selection $g$ and its signed changes above. If there
are no retained changes, return $g$. Otherwise the full convolution
of the active class arrays at budget $D$ gives the optimum gain.
Indeed, each tuple of array budgets summing to $D$ gives a feasible
selection by the stored witnesses. Conversely the retained optimum
has signed displacements in $[-W,W]$ on all active classes, of sum
at most $D$. Enlarge its budgets to sum $D$ without exceeding the
upper bounds. If there is at least one active class, the sum of those
upper bounds is at least $W>D$. If there are no active classes the
already returned $g$ is optimal. Enlarging budgets cannot decrease gain.

Apply Lemma~\ref{lem:jpwindow} with $V_0=P$ for integral profits, or
without a span factor for real profits. With $k=m$, the resulting
cost is $O(n)+\Ot(k^{1+\lambda}W^\rho P^\phi)$, including array and
witness construction. This implies the displayed small-exponent
version. The counting argument uses $\rho\ge1$ and nonnegative
$\phi$; the work to form all arrays is $O(mW)$. The proof is independent
of the near-quadratic target.
\end{proof}

\subsection{Witnesses with a small integral span}
The input to the next lemma consists of \emph{values} on finite
intervals. A tie may occur at many indices. Encoding the index
as a large additive tie breaker would increase the span.
We instead add one bit to one input and recover the index
through several queries.

\begin{lemma}[Recovering witnesses without enlarging the span by $N$]
\label{lem:jpint}
For every fixed $\delta>0$, two nondecreasing integer arrays
of length at most $N$ and span at most $V\ge1$ admit deterministic
witnessed max-plus convolution in $O_\delta(N^{1+\delta}\sqrt V)$
operations.
\end{lemma}
\begin{proof}
We use the published bounded monotone convolution theorem of
Jin, Park, Saha and Xu~\cite[Theorem 3 and the following
discussion]{jpsx}, with the reduction of
Bringmann, D\"urr and Polak~\cite[Theorem 8]{bdp}.
For fixed $\eta\ge0$ and $\gamma>0$, the min-plus values for
two length-$N$ arrays in $[1,\lfloor N^\eta\rfloor]$, at least
one nondecreasing, take $O_{\eta,\gamma}(N^{1+\eta/2+\gamma})$
deterministic time. We give the remaining steps including
the construction of the isolation masks.

Handle empty arrays and $N=1$ directly. If $V\ge N^2$, try all
pairs in $O(N^2)\le O(N\sqrt V)$ time. Otherwise translate
the supports to start at zero and subtract each array's minimum.
Add $V+1$ to the remaining entries and prepend enough zeros
to reach length $N$. Call the arrays $A,B$. Shift the desired
output indices by the total number of prepended entries.
A pair of genuine entries has sum at least $2V+2$, whereas
a pair using padding has sum at most $2V+1$. Thus every desired
witness survives the removal of padding.

\smallhead{One mask query}
Let $C(t)$ be the maximum at $t$ and $I_t$ the set of maximizing
first indices. For a mask $H\subseteq\{0,\ldots,N-1\}$ compute
\[
 ((2A+{\bf1}_H)\mathbin\oplus(2B))(t)-2C(t)
     ={\bf1}\{I_t\cap H\ne\varnothing\},
\]
where $\oplus$ is max-plus convolution. A losing pair has a
deficit of at least two after doubling. The empty mask first
gives $2C$. The second array remains nondecreasing. To use
min-plus values, reverse both arrays and replace each entry
$x$ by $4V+4-x$. The second array is again nondecreasing
and all entries lie in $[1,4V+4]$. Reverse the output indices
and subtract from $2(4V+4)$ to recover the maxima.

For each mask also query its intersections with the sets
defined by each bit of the first index being one. If exactly
one witness lies in the mask, the answers recover that index.
Always check membership, the two index ranges and equality of
the original sum to $C(t)$. A false candidate is never used.

\smallhead{Constructing the masks}
Let $s=4\lceil\log(2N)\rceil$, $c=\lceil\log(128s)\rceil$,
and $\xi=2^{-c-2}$. We construct a polylogarithmic list of
masks such that on any $j\le c$ distinct positions the fraction
giving any prescribed bit pattern differs from $2^{-j}$ by at
most $\xi$. This is the small-bias form of the isolation
method of Alon and Naor~\cite{an}.

Choose a binary field of size $2^d$ with $d=\lceil\log(2N)\rceil$
and distinct elements $x_i$ for the indices. Write
$(1,x_i,\ldots,x_i^{c-1})$ in binary coordinates as a column
$v_i$ of length $D=dc$. Any at most $c$ such columns are
independent over the binary field of two elements by the
Vandermonde determinant over the larger field. Regard the
bits of $v_i$ as coefficients of a polynomial $p_i$ of degree
less than $D$ over a second binary extension field $F$, of
size the smallest power of two at least $D/\xi$. For every
$u,v\in F$ include the mask whose $i$th bit is one fixed
nonzero binary linear functional applied to $v p_i(u)$.

For any nonempty subset of at most $c$ positions the sum
of its polynomials is nonzero. Its probability of vanishing
at a uniform $u$ is at most $D/|F|\le\xi$. Otherwise uniform
$v$ makes the parity unbiased. Consequently the absolute
expectation of $(-1)^{\text{parity}}$ is at most $\xi$.
Expanding the indicator of a prescribed pattern as the product
of $j$ factors $(1\pm(-1)^{\text{bit}})/2$ shows that its
probability differs from $2^{-j}$ by at most
$(2^j-1)2^{-j}\xi$. In particular every pattern occurs.
Uniform choices here only count the enumerated masks.

For completeness, construct a degree-$d$ binary field by
enumerating monic degree-$d$ polynomials until an irreducible
one is found. Test a candidate $f$ by requiring
$\gcd(f,X^{2^i}-X)=1$ for every $1\le i\le\lfloor d/2\rfloor$,
using repeated squaring modulo $f$. Every reducible candidate
has an irreducible factor of degree at most $d/2$, and a
degree-$i$ irreducible divides $X^{2^i}-X$. An irreducible
of degree $d$ divides none of the tested polynomials.
Existence of finite fields guarantees termination. This costs
$O(2^d\operatorname{poly}(d))$. The second field is constructed
in the same way. Since $|F|$ is polylogarithmic in $N$, both
construction and enumeration cost $N\log^{O(1)}(2N)$.

\smallhead{Recovering every witness}
Begin a pass with all indices in a set $S$ and all unsolved
outputs active. Every active output has a witness in $S$.
Try the bit queries for $S\cap H$ over all masks, keeping
verified answers. Every output with at most $c$ witnesses in
$S$ is solved because a pattern selecting precisely one occurs.
If the remaining set $K$ is nonempty, choose a mask satisfying
\[
 |S\cap H|\le 3|S|/4,\qquad
 |\{t\in K:I_t\cap S\cap H=\varnothing\}|\le |K|/(2s).
\]
Indeed the expected size of the intersection is at most
$(1/2+\xi)|S|$. For each remaining output, fix $c$ witnesses
in $S$. The probability of missing them all is at most
$2^{-c}+\xi$. Markov's inequality bounds the fraction of bad
masks by
$\tfrac43(1/2+\xi)+2s(2^{-c}+\xi)<1$.
Enumeration and the intersection queries find a suitable mask.
Defer missed outputs to the next pass and replace $S$ by
$S\cap H$. After at most $s$ shrinkages $N(3/4)^s<1$.
Hence at most half the initial outputs were deferred. Repeating
for $O(\log(2N))$ passes solves all of them.

\smallhead{Uniformity in the span}
Choose a fixed reciprocal integer $h\le\min\{1,\delta/2\}$.
Take the smallest positive multiple $\eta$ of $h$ with
$N^\eta\ge4V+4$. Since $V<N^2$ there are only constantly many
choices, and $N^\eta\le(4V+4)N^h$. Comparing integer powers
suffices. With $\gamma=\delta/4$ each query costs
$O_\delta(N^{1+\delta/2}\sqrt V)$. The number of queries
is polylogarithmic and all normalized data have logarithmic
bit length. Absorbing the logarithms and undoing the shifts
proves the lemma.
\end{proof}

\subsection{Consequences and the two orientations}
\begin{corollary}[The class-dependent terms]\label{co:jpterms}
For integral weights with $m\le2W$, arbitrary real profits and a witnessed
real oracle with $1\le\rho\le2$, one capacity takes
$O_\eps(n+k_W W^{\rho+\eps})$ deterministic operations.
In particular $\rho=2$ uses direct enumeration of pairs.
For integral weights and profits with $m\le2R$, we also have
\[
 O_\eps(n+k_W W^{1+\eps}\sqrt P),\qquad
 O_\eps(n+k_R R^{1+\eps}\sqrt S)
\]
for positive ranges $R=\min\{W,P\}$, $S=\max\{W,P\}$ and
$k_x=\min\{m,2x\}$. Every bound includes witness recovery.
\end{corollary}
\begin{proof}
In the real case $\phi=0$ gives $\lambda=0$.
Take $a=\eps/4$ in Theorem~\ref{th:jpbound}, use $k_W\le2W$
and absorb powers of $\log(2W)$ into the remaining allowance.
For integral profits take $0<\delta\le\min\{1,\eps/4\}$
in Lemma~\ref{lem:jpint}. Now $\rho=1+\delta$,
$\phi=1/2$, and $\lambda=\delta/2$. For $a=\eps/4$,
\[
  k_W^{a+\lambda}W^\delta
  \le 2^{a+\lambda}W^{a+3\delta/2}
  \le 2^{a+\lambda}W^{5\eps/8}.
\]
This proves the first integral bound including logarithmic
factors. In particular $P=O(W)$ gives $O_\eps(n+W^{5/2+\eps})$.

If $W\le P$ the second integral estimate is the first.
Otherwise use only the preprocessing and threshold equivalence
of Section~\ref{sec:exchange}. These precede its invocation
of the main algorithm. After a single $O(n+P)$ scan there
are $O(Pk_P)$ options. Each threshold instance has at most
$m$ classes, weight range at most $P$ and integral profit
range at most $W$. Apply the first integral estimate with
$\eps/2$ at each threshold. The total additional cost is
\[
 O_\eps\big((Pk_P+k_P P^{1+\eps/2}\sqrt W)\log(2+P)\big)
      = O_\eps(k_P P^{1+\eps}\sqrt W).
\]
This gives the second bound. Applying the real oracle
bound to those same instances instead gives
$O_\eps(n+k_P P^{\rho+\eps})$, and hence
$O_\eps(n+P^{1+\rho+\eps})$. For $W\le P$ this last estimate
already follows from the real bound in the original orientation.
In particular the elementary choice gives the cubic profit
bound. A zero range is handled by a scan.
\end{proof}

\smallhead{The matrix-product substitution}
For completeness, suppose a square min-plus product of order
$s$ takes $O(s^\tau)$ operations with $\tau\ge2$.
Negation gives a max-plus product. For real arrays $A,B$
of length at most $N$, shift their indices to start at zero
and subtract their respective minima. If $M$ is the largest
shifted value, use $-2M-1$ for out-of-range entries. For
$s=\lceil\sqrt N\rceil$ and each $h=0,\ldots,s$ form
\[
 D_h(i,r)=\max_{0\le j<s}\{A(is+j)+B(hs+r-j)\},
 \qquad 0\le i,r<s .
\]
This is one square product per $h$. A pair $(is+j,v)$
contributes to total $(i+h)s+r$ by division of $j+v$ by $s$.
Every valid pair is included, and padded pairs have negative
value. Keep a maximizing block for each valid total and scan
its $s$ indices to recover a witness. The work is
$O(s^{1+\tau}+s^3)=O(N^{(1+\tau)/2})$.
This proves the conversion used in Table~\ref{tab:prior}.
For the first substitution use the real shortest-path bound
of Chan et al.~\cite[Corollary 4.9]{cimy}. A three-layer directed
acyclic graph with one layer of $s$ vertices per index set
has first-to-second edge lengths given by the first matrix
and second-to-third lengths given by the second. Its distances
from the first to the last layer are exactly the min-plus
product. For the other substitution use the real matrix
product of Essayag and Zabokritskiy~\cite[Theorem 1.1]{ez}.
The exponents in the comparison refer to those external
algorithms in their respective models.

\smallhead{Disclosure of AI assistance}
ChatGPT assisted in developing arguments, drafting the text,
checking examples and reviewing proofs. These checks do not
constitute independent verification by the authors.

\clearpage
\phantomsection
\end{document}